\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array,booktabs,enumitem,longtable}
\usepackage{placeins}
\usepackage{tcolorbox}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,decorations.pathreplacing,shapes.geometric}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepgfplotslibrary{groupplots}
\usepackage{url}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage[capitalize,noabbrev,nameinlink]{cleveref}
\hypersetup{pdftitle={Optimal polynomial approximation of OR by rounding Chebyshev extrema},pdfauthor={Troy Lee}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{fact}[theorem]{Fact}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{plain}
\crefname{claim}{Claim}{Claims}
\crefname{fact}{Fact}{Facts}
\crefname{mainthm}{Theorem}{Theorems}
\tcbset{mainbox/.style={colback=black!8,colframe=black!8,boxrule=0pt,sharp corners,
  boxsep=0pt,left=8pt,right=8pt,top=6pt,bottom=6pt,before skip=10pt,after skip=10pt}}
\newtheorem{mainthm}[theorem]{Theorem}
\tcolorboxenvironment{mainthm}{mainbox}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/proposition/begin}{\crefalias{theorem}{proposition}}
\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\AddToHook{env/claim/begin}{\crefalias{theorem}{claim}}
\AddToHook{env/fact/begin}{\crefalias{theorem}{fact}}
\AddToHook{env/definition/begin}{\crefalias{theorem}{definition}}
\AddToHook{env/remark/begin}{\crefalias{theorem}{remark}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\eps}{\varepsilon}
\newcommand{\OR}{\mathrm{OR}}
\newcommand{\avg}{\operatorname{avg}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\artanh}{\operatorname{artanh}}
\newcommand{\norminf}[1]{\lVert #1\rVert_\infty}
\newcommand{\normone}[1]{\lVert #1\rVert_1}
\newcommand{\braket}[2]{\langle #1,#2\rangle}
\newcommand{\round}[1]{\lfloor #1\rceil}
\newcommand{\lean}[1]{\nolinkurl{#1}}

\title{Optimal polynomial approximation of OR\\
by rounding Chebyshev extrema}
\author{Troy Lee\thanks{Centre for Quantum Software and Information, University of
Technology Sydney.  \url{troyjlee@gmail.com}}}
\date{}

\begin{document}
\pagenumbering{roman}
\maketitle
\thispagestyle{empty}

\begin{abstract}
\normalsize
It is well known that a suitably scaled and translated Chebyshev polynomial in the Hamming
weight approximates OR on $n$ bits nearly optimally for degrees $d$ below $\sqrt n$.  Linial and
Nisan showed that its error is optimal up to a constant factor for $d\le\gamma\sqrt n$, for
every constant $\gamma<1$.

We prove that rounding the extrema of this Chebyshev polynomial to integers gives the
\emph{exact} optimum.  Whenever consecutive extrema are at least one unit apart---which holds
for all $d\le\sqrt{n-1}$ and asymptotically up to $d=(\pi/2-o(1))\sqrt n$---each extremum can
be rounded up or down so that the degree-$d$ polynomial alternating between $-1$ and $+1$ on
the rounded points, suitably scaled and translated, is an optimal uniform approximation of OR.
Interestingly, the right rounding is not always the nearest integer: at $n=90$ and $d=5$ the
first interior extremum is $8.4987\ldots$, yet every optimal rounding rounds it up to $9$.

Building on this structural characterization, we give an exact algorithm for every
$d\le\sqrt{n-1}$ that finds an optimal rounding, and with it the unique best univariate
approximation and its exact error.  Starting from nearest rounding, an explicit rational
overshoot score identifies a node that is forced to flip to its other rounding; after at most
$d-1$ flips, the algorithm terminates at an optimal rounding.  Given the initial roundings, the
algorithm takes $O(d^2)$ rational arithmetic operations; from $n$ and $d$ alone, it takes
$O(d^2\log(n+1))$ arithmetic operations on numbers of bit length polynomial in $d$ and
$\log(n+1)$.

Finally, we show that nearest rounding loses very little in error: for
$d^2\le(n-1)/2$, the optimal error is at least $1-d^6/(4n^3)$ times the error of the unrounded
Chebyshev approximation.  In particular, with OR taking values $\pm1$, every polynomial of
degree at most $\sqrt{n/2}-1$ incurs error greater than $0.61$.
\end{abstract}

\clearpage
\pagenumbering{arabic}

\section{Introduction}\label{sec:introduction}

How well can a real polynomial of low degree approximate the OR function on $n$ bits?  Let
$\OR_n:\{0,1\}^n\to\{-1,+1\}$ take the value $-1$ (for \emph{true}) unless every input bit is
$0$, where it takes $+1$.  For a degree $d$, write $\alpha_d(\OR_n)$ for the least $\eps$ such
that some real polynomial $p(x_1,\ldots,x_n)$ of degree at most $d$ satisfies
$|p(x)-\OR_n(x)|\le\eps$ for every $x\in\{0,1\}^n$.  This is the approximate degree of OR
viewed from the error side: with target values $\{-1,+1\}$, the zero polynomial has error $1$,
and for a $T$-query quantum algorithm (whose acceptance probability is a polynomial of degree
$d\le 2T$) uniform error $\eps$ corresponds to worst-case failure probability $\eps/2$.

Approximate degree is a fundamental complexity measure of Boolean functions: it lower-bounds
quantum query complexity~\cite{BBCMW01}, drives lower bounds in communication and circuit
complexity, and yields upper bounds in learning theory~\cite{BT22}.  OR is the canonical
example.  Nisan and Szegedy~\cite{NS94} proved that degree $\Theta(\sqrt n)$ is necessary and
sufficient for constant error $1/3$, using Chebyshev polynomials for the upper bound, and
Paturi~\cite{Pat92} extended this characterization up to constant factors to all symmetric
Boolean functions.  Via the polynomial method of Beals, Buhrman, Cleve, Mosca, and de
Wolf~\cite{BBCMW01}, the $\Omega(\sqrt n)$ degree bound for OR establishes that Grover's
quantum search algorithm~\cite{Gro96} is optimal up to a constant factor, matching the earlier
hybrid argument of Bennett, Bernstein, Brassard, and Vazirani~\cite{BBBV97}.  In the
small-error regime, the $\eps$-approximate degree of $\OR_n$ is
$\Theta(\sqrt{n\log(1/\eps)})$ for $2^{-n}\le\eps\le 1/3$~\cite{BCWZ99,Wol08}, and
Zalka~\cite{Zal99} determined the exact optimal success probability of quantum search for a
given number of queries.  Classical degree lower bounds rely on Markov-type inequalities for
polynomials bounded at integer points~\cite{EZ64,RC66}: a good approximation to OR stays
nearly flat across $n$ consecutive Hamming weights and then jumps by $2$ in a single step,
forcing a large derivative and hence large degree.  Such derivative bounds capture the right
asymptotic scaling $\Theta(\sqrt n)$, but lose constant factors.  This paper studies the
\emph{exact} optimal polynomial and sharp constants in the regime $d=O(\sqrt n)$.

By Minsky and Papert's symmetrization argument~\cite{MP69}, the multivariate problem reduces
without loss to a univariate one: averaging $p(x_1,\ldots,x_n)$ over all permutations of the
$n$ variables produces a univariate polynomial of degree at most $d$ in the Hamming weight
with no larger worst-case error, and conversely any univariate polynomial $q$ lifts to
$q(n-x_1-\cdots-x_n)$ on $\{0,1\}^n$ (\cref{prop:cube}).  Setting $N=n-1$ and
$[n]=\{0,1,\ldots,n\}$ (including $0$), we parameterize inputs by the number of \emph{zero}
bits $z=n-x_1-\cdots-x_n$ and define $f:[n]\to\{-1,+1\}$ by
\[
f(z)=-1 \quad (0\le z\le N),\qquad f(n)=+1.
\]
Counting zeros places the $n$ ``true'' Hamming weights on the contiguous interval $[0,N]$ at
level $-1$ and isolates the all-zero input at the right endpoint $z=n$ at level $+1$.  Then
\[
\alpha_d(\OR_n)\;=\;\min_{\deg p\le d}\ \max_{z\in[n]}\,|p(z)-f(z)| .
\]

\paragraph{The Chebyshev approximation and rounding its extrema.}
To approximate $f$ well on $[n]$, a degree-$d$ polynomial must stay close to $-1$ across
$[0,N]$ and then climb as steeply as possible from $N$ to $n=N+1$.  Over the continuous
interval $[0,N]$, the polynomial of degree $d$ bounded by $1$ that grows fastest to the right
of $N$ is the rescaled Chebyshev polynomial $T(x)=T_d(2x/N-1)$.  Its $d+1$ extrema on $[0,N]$
are
\[
s_k \;=\; N\sin^2\frac{k\pi}{2d} \;=\; \frac N2\Bigl(1-\cos\frac{k\pi}{d}\Bigr)
\qquad(0\le k\le d),
\]
at which $T(s_k)=(-1)^{d+k}$, while $|T(x)|\le 1$ throughout $[0,N]$.  At $x=n$, it reaches
\[
a\;=\;T(n)\;=\;\cosh\Bigl(d\ln\frac{\sqrt n+1}{\sqrt n-1}\Bigr).
\]
Scaling and shifting $T$ to balance its error on $[0,N]$ against its error at $n$ yields the
polynomial $\frac{2}{1+a}T-1$, which achieves uniform error $\eps=2/(1+a)$ across
$[0,N]\cup\{n\}$ and attains $\pm\eps$ with alternating signs at the $d+2$ points
$s_0,\ldots,s_d,n$ (\cref{fig:glance}).  This is the Chebyshev construction underlying Nisan
and Szegedy's upper bound~\cite{NS94}, put into exact balanced form by Linial and
Nisan~\cite[Lemma~7]{LN90}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[declare function={T7(\u)=\u*(-7+\u*\u*(56+\u*\u*(-112+64*\u*\u)));}]
\begin{axis}[
    width=\textwidth, height=0.34\textwidth,
    xmin=-0.8, xmax=31.2, ymin=-1.62, ymax=1.45,
    xtick={0,5,10,15,20,25,30}, ytick={-1,0,1},
    xlabel={$z$}, axis lines=box, tick label style={font=\small}, label style={font=\small},
]
\fill[black!10] (axis cs:0,-1.260774) rectangle (axis cs:29,-0.739226);
\fill[black!10] (axis cs:29.65,0.739226) rectangle (axis cs:30.35,1.260774);
\addplot[black, thick, domain=0:30, samples=721] {0.260774*T7(2*x/29-1)-1};
\addplot[only marks, mark=*, mark size=1.1pt, black!55, samples at={0,1,...,29}] {-1};
\addplot[only marks, mark=*, mark size=1.4pt, black] coordinates {(30,1)};
\addplot[only marks, mark=o, mark size=2.1pt, black, thick] coordinates {
  (0,-1.260774) (1.4360,-0.739226) (5.4594,-1.260774) (11.2734,-0.739226)
  (17.7266,-1.260774) (23.5406,-0.739226) (27.5640,-1.260774) (29,-0.739226) (30,0.739226)};
\node[font=\small, below] at (axis cs:0,-1.28) {$s_0$};
\node[font=\small, above] at (axis cs:1.4360,-0.72) {$s_1$};
\node[font=\small, below] at (axis cs:5.4594,-1.28) {$s_2$};
\node[font=\small, above] at (axis cs:11.2734,-0.72) {$s_3$};
\node[font=\small, below] at (axis cs:17.7266,-1.28) {$s_4$};
\node[font=\small, above] at (axis cs:23.5406,-0.72) {$s_5$};
\node[font=\small, below] at (axis cs:27.5640,-1.28) {$s_6$};
\node[font=\small, above left] at (axis cs:29.1,-0.72) {$s_7$};
\node[font=\small, left] at (axis cs:29.5,0.739226) {$n$};
\node[font=\small, left] at (axis cs:29.5,1.12) {$f(n)=+1$};
\node[font=\small, anchor=west, align=left] at (axis cs:3,0.55) {$f=-1$ at the integers $0,\ldots,N$ (gray dots)\\
gray band: $f\pm\eps$, with $\eps=2/(1+a)\approx0.26$\\
curve: $\eps T-1$, the balanced Chebyshev approximation};
\end{axis}
\end{tikzpicture}
\caption{The problem at a glance, for $(n,d)=(30,7)$.  An approximation of $f$ with error
$\eps$ must stay within $\eps$ of $-1$ at the $30$ integers of $[0,N]$ and then jump to within
$\eps$ of $+1$ at $n$, one unit later.  The balanced Chebyshev approximation $\eps T-1$
(curve) has error exactly $\pm\eps$, with alternating signs, at the $d+2=9$ open circles: the
extrema $s_0,\ldots,s_7$ of $T$ and the point $n$.  Its error is never larger, so it stays in
the gray band.  However, only the values at integers count, and the interior extrema
$s_1,\ldots,s_6$ are not integers.  Here $s_1>1$ while $d^2>n-1$, illustrating the wider
degree range of our structural existence theorem (\cref{thm:main}).}
\label{fig:glance}
\end{figure}

If every extremum $s_k$ happened to be an integer, equioscillation at the $d+2$ integer points
$s_0,\ldots,s_d,n$ would immediately make $\frac{2}{1+a}T-1$ the unique best degree-$d$
approximation on $[n]$.  In reality, the interior extrema $s_1,\ldots,s_{d-1}$ are almost
never integers (only the endpoints $s_0=0$ and $s_d=N$ always are; by Niven's theorem at most
three interior extrema can ever be integral).  Because only errors on the integer grid $[n]$
count, we are free to let the polynomial dip slightly outside the band $[-1-\eps,-1+\eps]$
between integers in exchange for climbing slightly higher at $n$.  The natural way to adapt
the Chebyshev polynomial to the grid is to \emph{round} its extrema: we call a set of integers
$P=\{t_0,\ldots,t_d\}$ a \emph{rounding} if $t_k\in\{\lfloor s_k\rfloor,\lceil s_k\rceil\}$
for every $0\le k\le d$.

\paragraph{Alternation sets, certifying roundings, and prior work.}
More generally, any candidate alternation set $P=\{t_0<t_1<\cdots<t_d\}\subseteq\{0,\ldots,N\}$
of $d+1$ integers yields both a candidate approximation and a rigorous lower bound on
$\alpha_d(\OR_n)$.  Let $D_P$ be the unique polynomial of degree at most $d$ satisfying
\[
D_P(t_k)=(-1)^{d+k}\qquad(0\le k\le d),
\]
so $D_P$ alternates between $\pm1$ on $P$ and equals $+1$ at $t_d$, and put $B_P=D_P(n)$.  The
rescaled polynomial $g_P=\frac{2}{1+B_P}D_P-1$ has error of magnitude exactly
$\eps_P=2/(1+B_P)$, with alternating signs, on the $d+2$ points of $P\cup\{n\}$.  By de la
Vall\'ee Poussin's theorem~\cite{Che66}, \cite[Theorem~2.2]{SV13}, no polynomial of degree at
most $d$ can have uniform error smaller than $\eps_P$ on $P\cup\{n\}$, so
$\alpha_d(\OR_n)\ge 2/(1+B_P)$ for \emph{every} $(d+1)$-subset $P$.  From the dual viewpoint,
this lower bound is witnessed by an explicit \emph{dual polynomial}---a feasible solution to
the dual linear program for $\alpha_d(\OR_n)$---supported on $P\cup\{n\}$, and minimizing
$B_P$ over all $P$ recovers $\alpha_d(\OR_n)$ without loss (\cref{sec:preliminaries}).  In
particular, a concrete grid check certifies when a candidate set $P$ achieves the exact
optimum: if
\begin{equation}\label{eq:certifying}
|D_P(z)|\le 1\qquad\text{for every integer } z\in[0,N],
\end{equation}
then the error of $g_P$ is at most $\eps_P$ on all of $[n]$, matching the lower bound on
$P\cup\{n\}$; hence $g_P$ is the unique best univariate approximation and
$\alpha_d(\OR_n)=2/(1+B_P)$.  We call such a set $P$ \emph{certifying}.

Dual polynomials supported on well-chosen subsets of $[n]$ have long been a workhorse for
approximate-degree lower bounds~\cite{Spa08,She08,BT15,BT22}.  Linial and Nisan~\cite{LN90},
who encountered the same extremal problem in approximate inclusion--exclusion, introduced
\emph{nearest rounding}---rounding each $s_k$ to the nearest integer---and used a first-order
Markov derivative estimate at each rounded node to prove that for $d^2<n-1$,
\begin{equation}\label{eq:ln-sandwich}
\frac{2}{1+\lambda a}\;\le\;\alpha_d(\OR_n)\;\le\;\frac{2}{1+a},\qquad
\lambda=\frac{n-1}{n-1-d^2}.
\end{equation}
This pins down $\alpha_d(\OR_n)$ up to a constant factor whenever $d\le\gamma\sqrt n$ for fixed
$\gamma<1$, but the factor $\lambda$ blows up as $d^2$ approaches $n-1$.  For degrees
$d\gg\sqrt n$, Kahn, Linial, and Samorodnitsky~\cite{KLS96} constructed a dual certificate on
nodes at distances $1,\ldots,R$ and $\lfloor j^2/R\rfloor$ ($R=\lfloor d^2/n\rfloor$) from
$n$, certifying error $e^{-\tilde O(d^2/n)}$ (see Sherstov~\cite{She09} for general symmetric
functions), though near $d\approx\sqrt n$ their estimate yields only an inverse-polynomial
bound.  \v{S}palek~\cite{Spa08} placed dual support at distances given by the perfect squares
together with $2$ to prove $\alpha_d(\OR_n)>1/14$ for all $d<\sqrt n$ (and Bun and
Thaler~\cite{BT15} constructed explicit dual witnesses matching Paturi's bound for all
symmetric functions).  Recently, Frongillo, Monroe, Neyman, and Waggoner~\cite{FMNW25} met the
same extremal problem in robust forecast aggregation, rederived~\eqref{eq:ln-sandwich}, and
proved that the unrounded upper bound $2/(1+a)$ is exact if and only if every $s_k$ is an
integer (namely $d=1$, $d=2$ for odd $n$, and $d=3$ for $n\equiv 1\pmod 4$).

When the $s_k$ are not integers, nearest rounding is the obvious guess for an optimal
alternation set---yet it is \emph{not} always certifying.  Already at $(n,d)=(90,5)$, the
first interior extremum is $s_1=8.4987\ldots<8.5$, so nearest rounding chooses $8$ (and at its
mirror image $s_4=80.5012\ldots$, chooses $81$).  The resulting interpolant $D_P$ overshoots
$1$ at the adjacent integers $9$ and $80$, so nearest rounding fails to give the optimal
polynomial; rounding $s_1$ \emph{up} to $9$ and $s_4$ \emph{down} to $80$ fixes both
overshoots and yields a certifying set.  Similarly, at $(n,d)=(30,7)$, $s_2=5.4594\ldots$ must
be rounded up to $6$ rather than $5$.  In every such example, however, \emph{some} choice of
floor or ceiling at each Chebyshev extremum gives the exact optimum.

\paragraph{Existence of an optimal rounding.}
Our first and central result proves that this phenomenon holds in full generality whenever
consecutive Chebyshev extrema are at least one unit apart.  Because the gaps $s_{k+1}-s_k$
grow toward the middle of $[0,N]$, the shortest gaps are the two end gaps of length $s_1$; we
call the extrema \emph{separated} when $s_1\ge 1$.  Using $(2/\pi)x\le\sin x\le x$ on
$[0,\pi/2]$, we have $N/d^2\le s_1\le\pi^2 N/(4d^2)$, so separation holds for all
$d\le\sqrt N$ and persists up to
$d\le\pi/(2\arcsin(1/\sqrt N))=(\pi/2-o(1))\sqrt N$ (for instance, up to $d=22$ at $n=200$).

\begin{mainthm}[Existence of an optimal rounding]\label{thm:main}
Let $1\le d<n$, $N=n-1$, and $s_k=N\sin^2(k\pi/(2d))$ for $0\le k\le d$.  If $s_1\ge1$,
equivalently $N(1-\cos(\pi/d))\ge2$, then there are integers
\[
0=t_0<t_1<\cdots<t_d=N\qquad\text{with}\qquad |t_k-s_k|\le 0.94\quad(0\le k\le d)
\]
such that $P=\{t_0,\ldots,t_d\}$ satisfies $|D_P(z)|\le1$ at every integer $z\in[0,N]$.  In
particular $P$ is a rounding.  Consequently:
\begin{enumerate}[label=(\alph*),nosep]
\item $g_P=\frac{2}{1+B_P}D_P-1$ is the unique best univariate degree-$d$ approximation of $f$, and
its error equioscillates on $P\cup\{n\}$;
\item $\alpha_d(\OR_n)=\dfrac{2}{1+B_P}=\dfrac{2}{1+\min_{P'} B_{P'}}$, where the minimum runs over
the strictly increasing roundings $P'$ of $s_0,\ldots,s_d$, of which there are at most
$2^{d-1}$; the same minimum is attained over all $(d+1)$-subsets $P'$ of $\{0,\ldots,N\}$.
\end{enumerate}
\end{mainthm}

\Cref{thm:main} pins down the exact structure of the extremal polynomial and its dual
certificate across the entire separated range: the unique optimal univariate approximation
equioscillates on $n$ together with $d+1$ integers each lying within $0.94$ of its Chebyshev
extremum, and the optimal dual polynomial is supported on those exact points.  While the
defining linear program has constraints at all $n+1$ Hamming weights (and $\binom{n}{d+1}$
candidate alternation sets), \cref{thm:main} shows that only the two neighboring integers
$\lfloor s_k\rfloor,\lceil s_k\rceil$ around each extremum ever need to be considered.  The
bound $0.94$ equals $\frac12$ plus the largest box radius in our construction; it cannot be
tightened to $\frac12$, because only nearest roundings stay within $\frac12$ of every $s_k$,
and nearest rounding can fail.

Prior to this work, exact optimality of a rounding across all $n$ was known only in the
rare cases where every $s_k$ is already an integer ($d\le 3$ for specific residue classes of
$n$~\cite[Proposition~7]{FMNW25}).  In \cref{prop:smalld} we give closed forms showing that
nearest rounding is optimal for $d\le 2$ and every $n>d$.  Degree-specific arguments
formalized in Lean (\cref{app:lean}, not reproduced here) further show that some rounding is
certifying for all $d\le 6$ and $n>d$, even without separation.  For general $d$, however,
some upper bound on $d$ is unavoidable: once $s_2<1$ (that is, $d>(\pi-o(1))\sqrt n$), any
rounding places $t_0,t_1,t_2$ inside $\{0,1\}$, so no rounding can contain $d+1$ distinct
nodes.  Whether some rounding remains optimal in the intermediate window $s_1<1\le s_2$ for
$d\ge 7$ is left open.

\paragraph{Finding an optimal rounding efficiently.}
\Cref{thm:main} shrinks the search for an optimal alternation set from $\binom{n}{d+1}$
subsets to at most $2^{d-1}$ roundings, and shows why nearest rounding fails when it does: the
interpolant $D_P$ overshoots $\pm 1$ at the \emph{other} rounding $u_k$ of some extremum $s_k$.
Can we use these overshoots to find an optimal rounding directly, without searching $2^{d-1}$
combinations or solving an $(n+1)$-constraint linear program?

Our second main result shows that for all $1\le d\le\sqrt{n-1}$ (where $s_1\ge N/d^2\ge 1$), a
simple greedy exchange starting from nearest rounding finds an optimal rounding in at most
$d-1$ steps, with no backtracking.  At each step, we evaluate a weighted overshoot score at
the alternative rounding $u_k$ of every unflipped non-integral extremum; if all scores are
nonpositive, the current rounding is certifying, and otherwise the node with the largest
positive score is \emph{provably forced} to take its other rounding in every certifying
rounding, so we flip it permanently and update the remaining scores in $O(1)$ arithmetic
operations apiece.

\begin{mainthm}[Computing the optimal polynomial]\label{thm:algorithm}
Let $1\le d\le\sqrt{n-1}$, and let $s_k=(n-1)\sin^2(k\pi/(2d))$ for $0\le k\le d$.
Starting at the nearest integers to the $s_k$, the algorithm in \cref{sec:algorithm} returns
nodes $0=t_0<\cdots<t_d=n-1$ after at most $d-1$ changes.  Let $D$ be the polynomial of degree
at most $d$ with $D(t_k)=(-1)^{d+k}$.  The unique best univariate approximation and its error
are
\[
g_*(z)=\frac{2D(z)}{1+D(n)}-1,\qquad \alpha_d(\OR_n)=\frac{2}{1+D(n)}.
\]
At each index the algorithm changes, only the replacement integer attains the prescribed
level of $D$ among the two roundings of $s_k$.  Given the floor, ceiling and nearest integer
for each $s_k$, the algorithm uses $O(d^2)$ rational operations.  From $n,d$ alone it uses
$O(d^2\log(n+1))$ arithmetic operations on numbers of polynomial bit length in $d$ and
$\log(n+1)$.
\end{mainthm}

Lifting back to the hypercube, $g_*(n-\sum_{i=1}^n x_i)$ is an exact optimal degree-$d$
approximation to $\OR_n$ on $\{0,1\}^n$ (for $d=0$, the optimal constant is $0$ with error
$1$).  At $(n,d)=(90,5)$, for example, the algorithm makes two forced moves ($8\to 9$ and
$81\to 80$) and terminates with $\alpha_5(\OR_{90})=2\,015\,761/2\,635\,825$
(\cref{rem:counterexample}).  Notably, the algorithm's complexity depends only
polylogarithmically on $n$: locating each extremum on the half-integer grid uses $O(\log n)$
steps of an exact integer Chebyshev recurrence, and the exchange phase touches only $O(d)$
points rather than all $n+1$ Hamming weights.

\paragraph{Sharp closed-form error bounds.}
While \cref{thm:algorithm} computes $\alpha_d(\OR_n)$ exactly for any given $(n,d)$, we also
want explicit analytical formulas showing how closely $\alpha_d(\OR_n)$ tracks the unrounded
Chebyshev benchmark $2/(1+a)$.  Our third result shows that even nearest rounding loses
remarkably little: whereas Linial and Nisan's bound~\eqref{eq:ln-sandwich} is within a
first-order factor $1-\Theta(d^2/n)$ of $2/(1+a)$, the true gap is of order at most $d^6/n^3$.

\begin{mainthm}[Explicit error bounds]\label{thm:explicit}
Let $n\ge2$ and $d\ge0$, and let $a=\cosh\bigl(d\ln\frac{\sqrt n+1}{\sqrt n-1}\bigr)$.  Then
$\alpha_d(\OR_n)\le2/(1+a)$.  If $d\ge1$ and $d^2\le(n-1)/2$, then
\[
\alpha_d(\OR_n)\;\ge\;\Bigl(1-\frac{d^6}{4n^3}\Bigr)\frac{2}{1+a}.
\]
If $n\ge8$ and $d\le\sqrt{n/2}-1$, then $\alpha_d(\OR_n)\ge44/(21+23\cosh\sqrt2)>0.61$.
\end{mainthm}

The key improvement over~\eqref{eq:ln-sandwich} comes from bounding the amplitude loss of $T$
at each rounded node to \emph{second order} in its displacement from $s_k$ (where $T'(s_k)=0$).
More generally, for every $d\ge 2$ with $d^2<n-1$ we prove in \cref{sec:bounds} that
\begin{equation}\label{eq:sharp-intro}
\alpha_d(\OR_n)\;\ge\;\frac{2(1-\eta^*)}{1+a-2\eta^*},\qquad
\eta^*=\frac{d^2/8}{\Gamma_1^2-n/2},\quad\Gamma_1=\frac N2\sin\frac\pi d,
\end{equation}
which remains bounded away from zero for $d=\gamma\sqrt n$ at any fixed $\gamma<1$.  At
$n=200$ and $d=14$ (where $d^2=196$ is right next to $n-1=199$), \eqref{eq:sharp-intro} gives
$0.410$, compared with the exact optimum $0.421$, Linial and Nisan's $0.008$, and \v{S}palek's
$1/14$ (\cref{fig:curve}).

Substituting $a\le\cosh\sqrt 2$ and $\eta^*\le 1/23$ into~\eqref{eq:sharp-intro} for
$d\le\sqrt{n/2}-1$ yields the explicit constant $44/(21+23\cosh\sqrt 2)=0.6188\ldots>0.61$
(for $n<8$ that degree bound permits only $d=0$, where $\alpha_0(\OR_n)=1$).  This constant is
nearly tight: for large $n$, the exact error at $d=\lfloor\sqrt{n/2}\rfloor-1$ lies between
$0.62$ and $0.63$.  Consequently, every quantum algorithm for $\OR_n$ making at most
$\frac12(\sqrt{n/2}-1)$ queries errs with probability greater than $0.3$ (\cref{cor:quantum}),
and lifting our dual certificate to $\{0,1\}^n$ supplies explicit hypercube dual witnesses of
correlation exceeding $1-O(d^2/n)$ for lifting theorems such as the pattern matrix
method~\cite{She08} (\cref{cor:cube-dual}).  Asymptotically, as $n\to\infty$ with
$d/\sqrt n\to\gamma\in(0,1)$,~\eqref{eq:sharp-intro} gives
\[
\bigl(1-O(\gamma^6)-o(1)\bigr)\sech^2(\gamma)\;\le\;\alpha_d(\OR_n)\;\le\;
\bigl(1+o(1)\bigr)\sech^2(\gamma)
\]
(\cref{rem:sech}), with explicit prefactor $1-\gamma^6/4$ for $\gamma<1/\sqrt 2$.
\Cref{tab:regimes} summarizes what is known across all degree regimes, and \cref{fig:curve}
illustrates the exact error and bounds at $n=200$.

\begin{table}[t]
\centering
\small
\begin{tabular}{@{}ll@{}}
\toprule
Degree regime & What is known about $\alpha_d(\OR_n)$\\
\midrule
$d\le2$, every $n>d$ & nearest rounding is optimal, with closed forms (\cref{prop:smalld})\\
$d\le6$, every $n>d$ & some rounding is optimal (formalized in Lean; \cref{app:lean})\\
$d^2\le(n-1)/2$ & within $1-d^6/(4n^3)$ of $2/(1+a)$; $>0.61$ for $d\le\sqrt{n/2}-1$ (\cref{thm:explicit})\\
$d^2<n-1$ & first-order bound~\eqref{eq:ln-sandwich}~\cite{LN90}; second-order bound~\eqref{eq:sharp-intro} (\cref{thm:sharp})\\
$d<\sqrt n$ & error greater than $1/14$~\cite{Spa08}\\
$1\le d\le\sqrt{n-1}$ & exact optimal polynomial in $O(d^2\log(n+1))$ operations (\cref{thm:algorithm})\\
$s_1\ge1$, i.e., $d\le(\pi/2-o(1))\sqrt n$ & some rounding is optimal (\cref{thm:main})\\
$s_1<1\le s_2$, $d\ge7$ & open whether some rounding is optimal\\
$s_2<1$, i.e., $d>(\pi-o(1))\sqrt n$ & no rounding has $d+1$ distinct points\\
$d\gg\sqrt n$ & error $e^{-\tilde\Theta(d^2/n)}$~\cite{KLS96}\\
\bottomrule
\end{tabular}
\caption{Summary of results on the optimal uniform error $\alpha_d(\OR_n)$ ordered by degree
regime.  Here $s_k=N\sin^2(k\pi/(2d))$ are the rescaled Chebyshev extrema,
$a=\cosh(d\ln\frac{\sqrt n+1}{\sqrt n-1})=T(n)$, and ``optimal'' means exactly optimal for
every $n$ in the stated range.}
\label{tab:regimes}
\end{table}

\pgfplotstableread{
d opt upper sharp analytic gopt gsharp gln gthm
1 0.995000 0.995000 0.995000 0.992481 nan nan 2.5315e-03 nan
2 0.980198 0.980199 0.980198 0.970052 5.0004e-07 1.0103e-06 1.0351e-02 2.0000e-06
3 0.956174 0.956175 0.956168 0.933106 9.8537e-07 6.7317e-06 2.4126e-02 2.2781e-05
4 0.923837 0.923840 0.923811 0.882331 3.2047e-06 3.1417e-05 4.4931e-02 1.2800e-04
5 0.884367 0.884369 0.884272 0.818749 1.8073e-06 1.0892e-04 7.4199e-02 4.8828e-04
6 0.839055 0.839109 0.838853 0.743762 6.5076e-05 3.0532e-04 1.1363e-01 1.4580e-03
7 0.789448 0.789494 0.788915 0.659166 5.8231e-05 7.3303e-04 1.6508e-01 3.6765e-03
8 0.736618 0.736953 0.735799 0.567154 4.5507e-04 1.5658e-03 2.3041e-01 8.1920e-03
9 0.682813 0.682842 0.680756 0.470253 4.3471e-05 3.0548e-03 3.1133e-01 1.6608e-02
10 0.628290 0.628385 0.624899 0.371224 1.5093e-04 5.5463e-03 4.0924e-01 nan
11 0.574571 0.574635 0.569175 0.272912 1.1242e-04 9.5014e-03 5.2507e-01 nan
12 0.520545 0.522462 0.514352 0.178057 3.6677e-03 1.5522e-02 6.5920e-01 nan
13 0.472137 0.472540 0.461020 0.089119 8.5420e-04 2.4381e-02 8.1140e-01 nan
14 0.421021 0.425367 0.409599 0.008112 1.0218e-02 3.7069e-02 9.8093e-01 nan
15 0.380204 0.381271 nan nan 2.7970e-03 nan nan nan
16 0.339676 0.340440 nan nan 2.2464e-03 nan nan nan
17 0.299847 0.302945 nan nan 1.0225e-02 nan nan nan
18 0.260911 0.268760 nan nan 2.9207e-02 nan nan nan
19 0.230038 0.237790 nan nan 3.2600e-02 nan nan nan
20 0.206922 0.209887 nan nan 1.4129e-02 nan nan nan
21 0.183048 0.184868 nan nan 9.8492e-03 nan nan nan
22 0.162421 0.162530 nan nan 6.6707e-04 nan nan nan
23 0.141385 0.142657 nan nan 8.9160e-03 nan nan nan
24 0.121993 0.125035 nan nan 2.4324e-02 nan nan nan
25 0.106605 0.109452 nan nan 2.6015e-02 nan nan nan
26 0.090953 0.095706 nan nan 4.9660e-02 nan nan nan
}\orcurvedata
\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{groupplot}[
    group style={group size=2 by 1, horizontal sep=1.65cm},
    width=0.50\textwidth, height=0.42\textwidth,
    xlabel={degree $d$}, xmin=0, xmax=27, xtick={0,5,10,15,20,25},
    grid=major, grid style={black!10},
    every axis plot/.append style={thick},
    tick label style={font=\small}, label style={font=\small},
]
\nextgroupplot[
    ylabel={approximation error}, ymin=0, ymax=1.05,
    title={(a) approximation error}, title style={font=\small},
    legend to name=curvelegend, legend columns=2,
    legend style={font=\small, draw=none, /tikz/every even column/.append style={column sep=1.2em}},
    legend cell align=left,
]
\addplot[black, mark=o, mark size=1.3pt] table[x=d, y=opt] {\orcurvedata};
\addlegendentry{$\alpha_d(\OR_{200})$ (exact)}
\addplot[black!55, dashed, mark=none] table[x=d, y=upper] {\orcurvedata};
\addlegendentry{Chebyshev upper bound $2/(1+a)$}
\addplot[black, dashdotted, mark=none] table[x=d, y=sharp] {\orcurvedata};
\addlegendentry{second-order lower bound~\eqref{eq:sharp-intro}}
\addplot[black, dotted, mark=none] table[x=d, y=analytic] {\orcurvedata};
\addlegendentry{first-order lower bound of~\cite{LN90}}
\draw[black!40, densely dotted, thin] (axis cs:9.975,0) -- (axis cs:9.975,1.05);
\draw[black!40, densely dotted, thin] (axis cs:14.107,0) -- (axis cs:14.107,1.05);
\draw[black!40, densely dotted, thin] (axis cs:22.14,0) -- (axis cs:22.14,1.05);
\nextgroupplot[
    ymode=log, ymin=1e-7, ymax=2,
    ytick={1e-7,1e-6,1e-5,1e-4,1e-3,1e-2,1e-1,1},
    ylabel={relative loss $1-\text{value}/[2/(1+a)]$},
    title={(b) relative rounding loss (log scale)}, title style={font=\small},
]
\addplot[black, mark=o, mark size=1.3pt, thin] table[x=d, y=gopt] {\orcurvedata};
\addplot[black, dashdotted, mark=none] table[x=d, y=gsharp] {\orcurvedata};
\addplot[black, dotted, mark=none] table[x=d, y=gln] {\orcurvedata};
\addplot[black!55, solid, mark=none] table[x=d, y=gthm] {\orcurvedata};
\draw[black!40, densely dotted, thin] (axis cs:9.975,1e-7) -- (axis cs:9.975,2);
\draw[black!40, densely dotted, thin] (axis cs:14.107,1e-7) -- (axis cs:14.107,2);
\draw[black!40, densely dotted, thin] (axis cs:22.14,1e-7) -- (axis cs:22.14,2);
\node[rotate=90, anchor=north west, font=\scriptsize, inner sep=2pt] at (axis cs:9.975,1.3e-7) {$d^2=(n-1)/2$};
\node[rotate=90, anchor=north west, font=\scriptsize, inner sep=2pt] at (axis cs:14.107,1.3e-7) {$d^2=n-1$};
\node[rotate=90, anchor=north west, font=\scriptsize, inner sep=2pt] at (axis cs:22.14,1.3e-7) {$s_1=1$};
\node[font=\scriptsize, anchor=west, inner sep=1.5pt] at (axis cs:14.35,0.92) {\cite{LN90} bound};
\node[font=\scriptsize, black!75, align=right, anchor=south east, inner sep=1pt] at (axis cs:9.8,1.9e-2) {\hyperref[thm:explicit]{Thm.~3}\\[-1.5pt] $d^6/(4n^3)$};
\node[font=\scriptsize, anchor=south west, inner sep=1.5pt] at (axis cs:14.25,4.6e-2) {bound~\eqref{eq:sharp-intro}};
\draw[black!45, very thin] (axis cs:14.3,4.8e-2) -- (axis cs:14,3.71e-2);
\node[font=\scriptsize, anchor=west, inner sep=1.5pt] at (axis cs:14.4,2.2e-4) {exact loss};
\draw[black!45, very thin] (axis cs:16.0,3.8e-4) -- (axis cs:16,2.0e-3);
\end{groupplot}
\end{tikzpicture}

\smallskip
\pgfplotslegendfromname{curvelegend}
\caption{The error--degree tradeoff for $n=200$, with vertical lines marking $d^2=(n-1)/2$,
$d^2=n-1$, and $s_1=1$.  (a) Approximation error: the exact optimum $\alpha_d(\OR_{200})$, the
unrounded Chebyshev upper bound $2/(1+a)$, and the second-order lower
bound~\eqref{eq:sharp-intro} are visually almost indistinguishable on a linear scale.
(b) Zooming in via the relative rounding loss $1-\text{value}/\frac{2}{1+a}$ on a logarithmic
scale (smaller means closer to $2/(1+a)$).  The circles show the true relative loss
$1-\alpha_d(\OR_{200})/\frac{2}{1+a}$, which fluctuates depending on how close the extrema
$s_k$ land to integers (vanishing at $d=1$) and stays below $5\%$ up to $d=26$.  Each lower
bound on $\alpha_d(\OR_{200})$ gives an \emph{upper} bound on this loss, shown by the three
smooth envelopes above the circles:~\cite{LN90} degrades to $1$ as $d^2\to n-1$, whereas
\cref{thm:explicit} bounds the relative loss by $d^6/(4n^3)$ for $d^2\le(n-1)/2$ and~\eqref{eq:sharp-intro}
stays below $4\%$ up to $d=14$.  \Cref{thm:main} guarantees an optimal rounding up to $d=22$,
and \cref{thm:algorithm} computes it directly up to $d=14$ (exact values across $d\le 26$ were
computed by discrete exchange and certified in exact rational arithmetic
via~\eqref{eq:certifying}; see \texttt{or\_approx\_numerics.py} and \texttt{figure\_data.py} in
the companion GitHub repository).}
\label{fig:curve}
\end{figure}

\paragraph{Lean formalization and code.}
Our main results have been formally verified in Lean~4~\cite{dMU21} building on
Mathlib~\cite{mathlib20} (both at version \lean{v4.32.0}) and a formalization of Brouwer's
fixed point theorem~\cite{FPT}; the Lean project and companion Python scripts are available in
our GitHub repository, whose version~0.2.0~\cite{LeeLean} accompanies this paper.  The
development verifies \cref{thm:main} across all degrees (including the uniform estimates for
$d\ge 7$, the exact rational enclosures for $3\le d\le 6$, and the discrete alternation
theorem with uniqueness), an executable version of the algorithm in \cref{thm:algorithm}
together with its forced-move invariant and operation/bit-complexity bounds, and both the
univariate and Boolean-hypercube forms of \cref{thm:explicit}.  \Cref{app:lean} details the
correspondence between each numbered statement in the paper and its Lean declarations.

\paragraph{Organization.}
To keep the high-level picture clear before entering technical estimates, \cref{sec:overview}
presents an informal overview of all three proofs, illustrated on concrete examples.  The
formal development begins in \cref{sec:preliminaries} with linear programming duality,
divided-difference certificates, discrete alternation, and the reduction from $\{0,1\}^n$.
\Cref{sec:construction,sec:moments,sec:high,sec:low} prove the existence of an optimal
rounding (\cref{thm:main}) by splitting the double roots of $T\mp 1$.  Using \cref{thm:main},
\cref{sec:algorithm} presents the exact greedy rounding algorithm and proves
\cref{thm:algorithm}.  Finally, \cref{sec:bounds,sec:smalld} establish the second-order error
bounds (\cref{thm:explicit}) and the exact closed forms for $d\le 2$.

\section{Overview of the proofs}\label{sec:overview}

All three main results share a common foundation: any set $P$ of $d+1$ integer nodes in $[0,N]$
defines both a primal interpolant $g_P$ and a matching dual lower bound $2/(1+B_P)$, which is
tight whenever $|D_P|\le 1$ across all integers in $[0,N]$ (\cref{sec:overview-dual}).
Starting from that foundation:
\begin{itemize}[leftmargin=*,nosep]
\item \emph{Existence (\cref{thm:main}):} Choosing integer nodes directly gives poor control
over whether $D_P$ overshoots $\pm 1$ at neighboring integers.  Instead, we construct the
level-set polynomials $D_P-1$ and $D_P+1$ directly by splitting each double root of $T\mp 1$
into an adjacent root pair containing no interior integers, and solve for the pair centers via
the Poincar\'e--Miranda theorem (\cref{sec:overview-paired,sec:overview-moments}).
\item \emph{Algorithm (\cref{thm:algorithm}):} Once \cref{thm:main} guarantees that a
certifying rounding $D_*$ exists, comparing the current interpolant $D_P$ against $D_*$ shows
that whenever $D_P$ overshoots $\pm 1$ at alternative roundings, the node with the largest
weighted overshoot cannot belong to $D_*$ and is permanently forced to flip
(\cref{sec:overview-algorithm}).
\item \emph{Explicit bounds (\cref{thm:explicit}):} An exact interpolation identity expresses
$B_P-a$ as a positively weighted sum of the amplitude losses $1-|T(t_k)|$ at the rounded
nodes; because $T'(s_k)=0$ at each Chebyshev extremum, these losses are of second order
$O(d^4/n^2)$ rather than $O(d^2/n)$ (\cref{sec:overview-bounds}).
\end{itemize}

\subsection{From a primal guess to a dual certificate}\label{sec:overview-dual}

For fixed $d$, $\alpha_d(\OR_n)$ is the value of a linear program: minimize $\eps$ subject to
$|f(z)-p(z)|\le\eps$ for all $z\in[n]$, over the $d+1$ coefficients of $p$.  The dual linear
program maximizes the correlation $\sum_{z\in[n]} f(z)\psi(z)$ over functions $\psi:[n]\to\R$
with $\sum_z|\psi(z)|\le 1$ that are orthogonal to every polynomial of degree at most $d$.
Weak duality takes a single line: for any dual-feasible $\psi$ and any polynomial $p$ of degree
at most $d$,
\[
\sum_{z=0}^n f(z)\psi(z)
\;=\;\sum_{z=0}^n\bigl(f(z)-p(z)\bigr)\psi(z)
\;\le\;\max_{z\in[n]}|f(z)-p(z)| .
\]
Equality holds if and only if $\sum_z|\psi(z)|=1$ and $\psi$ is supported entirely on points
where $|f-p|$ attains its maximum, with $\sgn\psi(z)=\sgn(f(z)-p(z))$ there (complementary
slackness).  Thus a good primal guess immediately suggests where an optimal dual certificate
should live and with what signs.

Over the continuum $[0,N]\cup\{n\}$, the balanced Chebyshev approximation $\frac{2}{1+a}T-1$
attains its maximum error $2/(1+a)$ with alternating signs at $s_0,\ldots,s_d,n$.  Rounding
the extrema suggests supporting $\psi$ on $S=P\cup\{n\}$ for a set $P=\{t_0<\cdots<t_d\}$ of
$d+1$ integers in $[0,N]$.  Orthogonality to the $d+1$ monomials $1,z,\ldots,z^d$ on a
$(d+2)$-point support $S$ determines $\psi$ uniquely up to scale: it is the \emph{divided
difference} functional $\psi(z)\propto 1/\prod_{j\in S,\,j\ne z}(z-j)$, whose signs alternate
along $S$, and normalizing to $\|\psi\|_1=1$ yields correlation $\sum_z f(z)\psi(z)=2/(1+B_P)$.

A complementary primal view clarifies the meaning of $B_P=D_P(n)$.  Writing $\ell_k$ for the
Lagrange basis on $P$, every polynomial $q$ of degree at most $d$ satisfies
$q(n)=\sum_{k=0}^d q(t_k)\ell_k(n)$.  Because $n>t_d>\cdots>t_0$, the sign of $\ell_k(n)$ is
$(-1)^{d-k}=(-1)^{d+k}$, so whenever $|q|\le 1$ on $P$ we have
\[
q(n)\;\le\;\sum_{k=0}^d|\ell_k(n)|\;=\;\sum_{k=0}^d(-1)^{d+k}\ell_k(n)\;=\;D_P(n)\;=\;B_P,
\]
with equality for $q=D_P$.  Thus $B_P$ is the sharpest possible cap on how high a degree-$d$
polynomial bounded by $1$ on $P$ can climb at $n$.  Any approximation $p$ to $f$ with error
$\eps$ gives a rescaled polynomial $q=(p+1)/\eps$ satisfying $|q|\le 1$ on all of $\{0,\ldots,N\}$
(and hence on $P$) while climbing to $q(n)\ge(2-\eps)/\eps$; comparing with the cap gives
$(2-\eps)/\eps\le B_P$, or $\eps\ge 2/(1+B_P)$.  Smaller $B_P$ yields a stronger lower bound;
minimizing $B_P$ over all $(d+1)$-subsets $P$ is completely lossless, and any set $P$ for
which $|D_P(z)|\le 1$ at every integer $z\in[0,N]$ achieves the minimum.  Formal proofs appear
in \cref{sec:preliminaries}.

\subsection{Why nearest rounding overshoots, and passing to level sets}\label{sec:overview-paired}

To prove \cref{thm:main}, we must find a rounding $P$ of $s_0,\ldots,s_d$ satisfying the
certifying condition $|D_P(z)|\le 1$ at all $N+1$ integers of $[0,N]$---not merely at the
$d+1$ chosen nodes where $D_P(t_k)=\pm 1$ by construction.  Between consecutive nodes $D_P$
travels from one level to the other, and near each interior node $t_j$ it inevitably
overshoots $\pm 1$ slightly over the reals, because $t_j$ is displaced from a true smooth
extremum (so $D_P'(t_j)\ne 0$).  Such an overshoot is completely harmless on the discrete grid
\emph{provided it occurs strictly between two consecutive integers}.  (Bounding how far a
polynomial bounded by $1$ on the integer grid can overshoot between grid points is a classical
problem~\cite{EZ64,RC66,CR92}; here we need the converse control.)

\Cref{fig:overshoot} illustrates how nearest rounding fails this requirement at $(n,d)=(30,7)$
near the extremum $s_2=5.4594\ldots$, where $T(s_2)=-1$.  Nearest rounding places the node at
$t_2=5$.  Because $5$ lies to the left of the natural minimum, $D_P$ continues downward past
$5$ and does not climb back to $-1$ until $6.0658$---past the integer $6$, causing the
violation $D_P(6)=-7811/7714<-1$.  Rounding $s_2$ up to $t_2=6$ instead (and symmetrically
$s_5=23.5406\ldots$ down to $t_5=23$) makes $D_P+1$ vanish at $6$ and at $5.0648$, confining
the entire overshoot $D_P<-1$ to the open interval $(5.0648,6)$, which contains no integers.

\begin{figure}[t]
\centering
\pgfplotstableread{
x T near cert
4.600 -0.85340 -0.87772 -0.86468
4.625 -0.86188 -0.88739 -0.87432
4.650 -0.87011 -0.89678 -0.88369
4.675 -0.87809 -0.90591 -0.89280
4.700 -0.88582 -0.91477 -0.90164
4.725 -0.89329 -0.92336 -0.91021
4.750 -0.90051 -0.93168 -0.91851
4.775 -0.90747 -0.93973 -0.92654
4.800 -0.91418 -0.94751 -0.93430
4.825 -0.92063 -0.95502 -0.94180
4.850 -0.92683 -0.96225 -0.94902
4.875 -0.93277 -0.96922 -0.95598
4.900 -0.93846 -0.97592 -0.96266
4.925 -0.94390 -0.98234 -0.96908
4.950 -0.94908 -0.98850 -0.97523
4.975 -0.95400 -0.99439 -0.98110
5.000 -0.95868 -1.00000 -0.98671
5.025 -0.96309 -1.00535 -0.99205
5.050 -0.96726 -1.01042 -0.99713
5.075 -0.97117 -1.01523 -1.00193
5.100 -0.97483 -1.01977 -1.00647
5.125 -0.97824 -1.02404 -1.01074
5.150 -0.98140 -1.02804 -1.01474
5.175 -0.98430 -1.03177 -1.01848
5.200 -0.98696 -1.03524 -1.02195
5.225 -0.98937 -1.03845 -1.02516
5.250 -0.99153 -1.04139 -1.02811
5.275 -0.99344 -1.04406 -1.03079
5.300 -0.99510 -1.04648 -1.03322
5.325 -0.99653 -1.04863 -1.03538
5.350 -0.99770 -1.05052 -1.03728
5.375 -0.99863 -1.05215 -1.03892
5.400 -0.99932 -1.05353 -1.04031
5.425 -0.99977 -1.05464 -1.04144
5.450 -0.99998 -1.05550 -1.04232
5.475 -0.99995 -1.05611 -1.04294
5.500 -0.99969 -1.05646 -1.04331
5.525 -0.99918 -1.05656 -1.04342
5.550 -0.99845 -1.05640 -1.04329
5.575 -0.99747 -1.05600 -1.04291
5.600 -0.99627 -1.05535 -1.04228
5.625 -0.99484 -1.05446 -1.04141
5.650 -0.99317 -1.05332 -1.04029
5.675 -0.99128 -1.05193 -1.03894
5.700 -0.98917 -1.05031 -1.03734
5.725 -0.98682 -1.04844 -1.03550
5.750 -0.98426 -1.04634 -1.03342
5.775 -0.98147 -1.04399 -1.03111
5.800 -0.97847 -1.04142 -1.02856
5.825 -0.97525 -1.03861 -1.02579
5.850 -0.97181 -1.03557 -1.02278
5.875 -0.96816 -1.03230 -1.01954
5.900 -0.96429 -1.02880 -1.01608
5.925 -0.96022 -1.02508 -1.01239
5.950 -0.95594 -1.02113 -1.00848
5.975 -0.95145 -1.01696 -1.00435
6.000 -0.94675 -1.01257 -1.00000
6.025 -0.94185 -1.00797 -0.99543
6.050 -0.93676 -1.00315 -0.99065
6.075 -0.93146 -0.99811 -0.98566
6.100 -0.92597 -0.99287 -0.98046
6.125 -0.92028 -0.98741 -0.97504
6.150 -0.91440 -0.98175 -0.96943
6.175 -0.90833 -0.97589 -0.96360
6.200 -0.90207 -0.96982 -0.95758
6.225 -0.89562 -0.96355 -0.95136
6.250 -0.88899 -0.95708 -0.94494
6.275 -0.88218 -0.95042 -0.93832
6.300 -0.87519 -0.94356 -0.93152
6.325 -0.86802 -0.93652 -0.92452
6.350 -0.86068 -0.92928 -0.91733
6.375 -0.85316 -0.92186 -0.90996
6.400 -0.84548 -0.91425 -0.90241
6.425 -0.83762 -0.90647 -0.89468
6.450 -0.82960 -0.89850 -0.88676
6.475 -0.82142 -0.89036 -0.87868
6.500 -0.81308 -0.88204 -0.87041
6.525 -0.80457 -0.87356 -0.86198
6.550 -0.79591 -0.86490 -0.85338
6.575 -0.78710 -0.85608 -0.84461
6.600 -0.77814 -0.84709 -0.83568
}\overshootdata
\begin{tikzpicture}
\begin{axis}[
    width=0.82\textwidth, height=0.42\textwidth,
    xmin=4.6, xmax=6.6, ymin=-1.07, ymax=-0.86,
    xtick={5,6}, xticklabels={$5$,$6$},
    extra x ticks={5.4594}, extra x tick labels={$s_2$},
    extra x tick style={tick label style={yshift=-1pt}},
    ytick={-1}, yticklabels={$-1$},
    xlabel={$z$},
    grid=none, axis lines=box,
    legend style={at={(0.5,1.03)}, anchor=south, font=\small, draw=none, fill=none}, legend columns=3,
    every axis plot/.append style={line width=0.9pt},
]
\addplot[black!40, line width=0.5pt, forget plot] coordinates {(4.6,-1) (6.6,-1)};
\addplot[black!25, line width=0.4pt, forget plot] coordinates {(5,-1.07) (5,-0.86)};
\addplot[black!25, line width=0.4pt, forget plot] coordinates {(6,-1.07) (6,-0.86)};
\addplot[black, dotted] table[x=x, y=T] {\overshootdata};
\addlegendentry{$T$ (Chebyshev)}
\addplot[black!60, dashed] table[x=x, y=near] {\overshootdata};
\addlegendentry{$D_P$, nearest rounding}
\addplot[black, solid] table[x=x, y=cert] {\overshootdata};
\addlegendentry{$D_P$, certifying rounding}
\addplot[only marks, mark=*, mark size=1.6pt, black] coordinates {(6,-1)};
\addplot[only marks, mark=o, mark size=1.8pt, black] coordinates {(5.0648,-1)};
\addplot[only marks, mark=x, mark size=2.4pt, black!60] coordinates {(6,-1.01257)};
\addplot[only marks, mark=*, mark size=1.6pt, black!55] coordinates {(5,-1)};
\addplot[only marks, mark=o, mark size=1.8pt, black!55, thick] coordinates {(6.0658,-1)};
\end{axis}
\end{tikzpicture}
\caption{Why nearest rounding can fail, shown near $s_2=5.4594\ldots$ at $(n,d)=(30,7)$.
Dotted: the rescaled Chebyshev polynomial $T$, which has a smooth local minimum $T(s_2)=-1$.
Dashed: nearest rounding $P=\{0,1,5,11,18,24,28,29\}$; $D_P+1$ vanishes at the chosen node
$5$ (gray dot) and again at $6.0658$ (gray circle), dipping below $-1$ across the integer $6$
in between ($D_P(6)=-7811/7714\approx-1.0126$, cross; symmetrically $D_P(23)=+7811/7714$).
Solid: the certifying rounding $P=\{0,1,6,11,18,23,28,29\}$; $D_P+1$ vanishes at the node $6$
(filled dot) and at $5.0648$ (open dot), trapping the overshoot strictly inside $(5.0648,6)$
where no integer lies.}
\label{fig:overshoot}
\end{figure}

Because the second root of $D_P\mp 1$ near $s_j$ depends on \emph{all} $d+1$ nodes at once,
guessing discrete roundings directly makes it difficult to control overshoots across all $j$
simultaneously.  We invert the problem: instead of choosing the integer nodes and hoping the
companion roots of $D_P\mp 1$ miss every integer, we \emph{prescribe the root pairs of the two
level sets directly} and recover the integer nodes from them.

Specifically, suppose $A_+$ and $A_-$ are monic polynomials of degree $d$ whose difference
$A_--A_+=C$ is a positive constant and which satisfy
\begin{equation}\label{eq:overview-signs}
A_+(z)\le 0\le A_-(z)\qquad\text{for every integer } z\in[0,N].
\end{equation}
Then $D=(A_-+A_+)/C$ automatically satisfies $|D(z)|\le 1$ at every integer $z\in[0,N]$, takes
the value $+1$ at every root of $A_+$, and takes the value $-1$ at every root of $A_-$.  If
$A_+$ and $A_-$ together possess $d+1$ integer roots $0=t_0<t_1<\cdots<t_d=N$ at alternating
levels, then $D=D_P$ for $P=\{t_0,\ldots,t_d\}$, and $P$ is certifying.

Over the reals, the Chebyshev polynomial $T$ provides the prototype: dividing $T-1$ and $T+1$
by their common leading coefficient gives monic degree-$d$ polynomials $A_+^\circ$ and
$A_-^\circ$ differing by a positive constant.  Their roots are simple at the endpoints $0,N$
and \emph{double} at each interior extremum $s_j$ (since $T'(s_j)=0$).  Each squared factor
$(z-s_j)^2$ is nonnegative everywhere, which is why $|T|\le 1$ on $[0,N]$.

To move to the integer grid, we split each interior double root $(z-s_j)^2$ continuously
around a center $c_j$ near $s_j$.  Given $c_j$, let $w_j=\dist(c_j,\Z)\le\frac12$ and replace
$(z-s_j)^2$ by $(z-c_j^-)(z-c_j^+)$, where
\[
c_j^-=c_j-w_j,\qquad c_j^+=c_j+w_j.
\]
By definition of $w_j$, one of $c_j^-,c_j^+$ is the integer nearest to $c_j$, and the open
interval $(c_j^-,c_j^+)$ of length $2w_j\le 1$ contains \emph{no} integer.  Consequently, the
quadratic factor $(z-c_j^-)(z-c_j^+)$ is negative only strictly between $c_j^-$ and $c_j^+$,
and is nonnegative at every integer $z$.  Together with the fixed endpoint factors $z$ and
$z-N$, this guarantees the grid sign condition~\eqref{eq:overview-signs} \emph{automatically}
for every choice of centers $c=(c_1,\ldots,c_{d-1})$, while the integer endpoint of the $j$th
pair furnishes the node $t_j$ within distance $\frac12+|c_j-s_j|$ of $s_j$.  \Cref{fig:levels}
shows the global root pattern before and after splitting at $(n,d)=(30,7)$, and \cref{fig:pair}
zooms in on the split pair near $s_2$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.448cm, y=1cm, declare function={T7(\u)=\u*(-7+\u*\u*(56+\u*\u*(-112+64*\u*\u)));}]
  \draw[black!25] (0,0.8) -- (29,0.8) (0,-0.8) -- (29,-0.8);
  \draw[thick, domain=0:29, samples=240, smooth, variable=\x] plot ({\x},{0.8*T7(2*\x/29-1)});
  \draw[black!30, densely dotted] (0.0000,-0.80) -- (0.0000,-1.75);
  \fill (0.0000,-0.80) circle (1.3pt);
  \draw[black!30, densely dotted] (1.4360,0.80) -- (1.4360,1.75);
  \fill (1.4360,0.80) circle (1.3pt);
  \draw[black!30, densely dotted] (5.4594,-0.80) -- (5.4594,-1.75);
  \fill (5.4594,-0.80) circle (1.3pt);
  \draw[black!30, densely dotted] (11.2734,0.80) -- (11.2734,1.75);
  \fill (11.2734,0.80) circle (1.3pt);
  \draw[black!30, densely dotted] (17.7266,-0.80) -- (17.7266,-1.75);
  \fill (17.7266,-0.80) circle (1.3pt);
  \draw[black!30, densely dotted] (23.5406,0.80) -- (23.5406,1.75);
  \fill (23.5406,0.80) circle (1.3pt);
  \draw[black!30, densely dotted] (27.5640,-0.80) -- (27.5640,-1.75);
  \fill (27.5640,-0.80) circle (1.3pt);
  \draw[black!30, densely dotted] (29.0000,0.80) -- (29.0000,1.75);
  \fill (29.0000,0.80) circle (1.3pt);
  \draw[black!55] (-0.4,1.75) -- (29.4,1.75);
  \foreach \z in {0,...,29} \draw[black!55] (\z,1.68) -- (\z,1.82);
  \draw[black!55] (-0.4,-1.75) -- (29.4,-1.75);
  \foreach \z in {0,...,29} \draw[black!55] (\z,-1.82) -- (\z,-1.68);
  \draw[line width=2.2pt] (1.0000,1.75) -- (1.9527,1.75);
  \draw[black!45, line width=1.3pt] (1.4360,1.61) -- (1.4360,1.89);
  \fill (1.0000,1.75) circle (2.1pt);
  \draw[fill=white, line width=0.6pt] (1.9527,1.75) circle (2.1pt);
  \node[above=5pt, font=\scriptsize, inner sep=1pt] at (1.0000,1.75) {$1$};
  \draw[line width=2.2pt] (5.0648,-1.75) -- (6.0000,-1.75);
  \draw[black!45, line width=1.3pt] (5.4594,-1.89) -- (5.4594,-1.61);
  \fill (6.0000,-1.75) circle (2.1pt);
  \draw[fill=white, line width=0.6pt] (5.0648,-1.75) circle (2.1pt);
  \node[below=5pt, font=\scriptsize, inner sep=1pt] at (6.0000,-1.75) {$6$};
  \draw[line width=2.2pt] (11.0000,1.75) -- (11.6121,1.75);
  \draw[black!45, line width=1.3pt] (11.2734,1.61) -- (11.2734,1.89);
  \fill (11.0000,1.75) circle (2.1pt);
  \draw[fill=white, line width=0.6pt] (11.6121,1.75) circle (2.1pt);
  \node[above=5pt, font=\scriptsize, inner sep=1pt] at (11.0000,1.75) {$11$};
  \draw[line width=2.2pt] (17.3879,-1.75) -- (18.0000,-1.75);
  \draw[black!45, line width=1.3pt] (17.7266,-1.89) -- (17.7266,-1.61);
  \fill (18.0000,-1.75) circle (2.1pt);
  \draw[fill=white, line width=0.6pt] (17.3879,-1.75) circle (2.1pt);
  \node[below=5pt, font=\scriptsize, inner sep=1pt] at (18.0000,-1.75) {$18$};
  \draw[line width=2.2pt] (23.0000,1.75) -- (23.9352,1.75);
  \draw[black!45, line width=1.3pt] (23.5406,1.61) -- (23.5406,1.89);
  \fill (23.0000,1.75) circle (2.1pt);
  \draw[fill=white, line width=0.6pt] (23.9352,1.75) circle (2.1pt);
  \node[above=5pt, font=\scriptsize, inner sep=1pt] at (23.0000,1.75) {$23$};
  \draw[line width=2.2pt] (27.0473,-1.75) -- (28.0000,-1.75);
  \draw[black!45, line width=1.3pt] (27.5640,-1.89) -- (27.5640,-1.61);
  \fill (28.0000,-1.75) circle (2.1pt);
  \draw[fill=white, line width=0.6pt] (27.0473,-1.75) circle (2.1pt);
  \node[below=5pt, font=\scriptsize, inner sep=1pt] at (28.0000,-1.75) {$28$};
  \fill (29,1.75) circle (2.1pt); \node[above=5pt, font=\scriptsize, inner sep=1pt] at (29,1.75) {$29$};
  \fill (0,-1.75) circle (2.1pt); \node[below=5pt, font=\scriptsize, inner sep=1pt] at (0,-1.75) {$0$};
  \node[anchor=east, font=\footnotesize, align=right] at (-0.8,1.75) {level $+1$:\\ $T-1$ and $D_P-1$};
  \node[anchor=east, font=\footnotesize, align=right] at (-0.8,0) {$T$ on $[0,N]$};
  \node[anchor=east, font=\footnotesize, align=right] at (-0.8,-1.75) {level $-1$:\\ $T+1$ and $D_P+1$};
\end{tikzpicture}
\caption{Roots of the two level polynomials for $(n,d)=(30,7)$, before and after splitting.
Middle: the rescaled Chebyshev polynomial $T$ on $[0,N]$, whose extrema $s_0,\ldots,s_7$
(dots) alternate between $-1$ and $+1$.  Top: roots at level $+1$ against the integer ticks.
The polynomial $T-1$ has a simple root at $N=29$ and double roots at $s_1,s_3,s_5$ (gray bars);
in $D_P-1$, each double root splits into a root pair (black segment) having one integer
endpoint---the node $t_j$ (filled dot, labeled)---and no integer strictly between its
endpoints.  Bottom: the analogous split at level $-1$, with simple root $0$ and pairs near
$s_2,s_4,s_6$, recovering the certifying rounding $P=\{0,1,6,11,18,23,28,29\}$ of
\cref{fig:overshoot}.}
\label{fig:levels}
\end{figure}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=5.2cm,y=1cm]
  \fill[black!10] (5.139,-0.15) rectangle (5.779,0.15);
  \draw[|-|,black!55] (5.139,0.62) -- (5.779,0.62);
  \node[above,font=\small,black!70] at (5.459,0.66) {$c_2$ ranges over $[s_2-r_2,\,s_2+r_2]$};
  \draw[-{Stealth[length=2mm]}] (4.65,0) -- (6.45,0) node[right,font=\small] {$z$};
  \foreach \z in {5,6} { \draw (\z,-0.08) -- (\z,0.08); \node[below=3pt,font=\small] at (\z,-0.08) {$\z$}; }
  \draw[dashed] (5.459,0.15) -- (5.459,-0.3);
  \node[below,font=\small] at (5.459,-0.3) {$s_2$};
  \node[draw,diamond,inner sep=1.4pt,fill=white] (c) at (5.532,0) {};
  \node[above=1pt,font=\small] at (5.532,0.15) {$c_2$};
  \node[circle,draw,inner sep=1.6pt,fill=white] at (5.065,0) {};
  \node[circle,draw,inner sep=1.6pt,fill=black] at (6,0) {};
  \node[above,font=\small] at (5.065,0.12) {$c_2^-$};
  \node[above right,font=\small] at (6,0.08) {$c_2^+=t_2$};
  \draw[decorate,decoration={brace,amplitude=4pt,mirror}] (5.56,-0.8) -- (6,-0.8)
    node[midway,below=4pt,font=\small] {$w_2=\dist(c_2,\Z)$};
  \draw[decorate,decoration={brace,amplitude=4pt,mirror}] (5.065,-0.8) -- (5.505,-0.8)
    node[midway,below=4pt,font=\small] {$w_2$};
  \draw[black!40] (4.65,-2.6) -- (6.45,-2.6);
  \node[left,font=\small] at (4.65,-2.6) {$0$};
  \draw[thick,domain=4.75:6.3,smooth,variable=\x] plot ({\x},{3*(\x-5.065)*(\x-6)-2.6});
  \node[right,font=\small] at (6.3,{3*(6.3-5.065)*(6.3-6)-2.6}) {$(z-c_2^-)(z-c_2^+)$};
  \foreach \z in {5,6} { \fill ({\z},{3*(\z-5.065)*(\z-6)-2.6}) circle (1.6pt); }
  \draw[black!25,densely dotted] (5.065,0) -- (5.065,-2.6) (6,0) -- (6,-2.6);
\end{tikzpicture}
\caption{Splitting the double root at $s_2=5.4594\ldots$ for $(n,d)=(30,7)$.  As the center
$c_2$ moves across the search interval $[s_2-r_2,s_2+r_2]$ ($r_2=0.32$), the symmetric pair
$c_2^\pm=c_2\pm w_2$ with $w_2=\dist(c_2,\Z)$ always has one integer endpoint (here $t_2=6$,
filled dot) and no integer strictly between $c_2^-$ and $c_2^+$.  The resulting factor
$(z-c_2^-)(z-c_2^+)$ (bottom) is negative only inside $(c_2^-,c_2^+)$ and nonnegative at every
integer (dots).}
\label{fig:pair}
\end{figure}

\subsection{Solving the moment equations via Poincar\'e--Miranda}\label{sec:overview-moments}

With grid nonnegativity built into the root pairs, the only remaining requirement is that the
split monic polynomials $A_+$ and $A_-$ still differ by a constant.  By Newton's identities,
two monic degree-$d$ polynomials differ by a constant if and only if their roots have equal
$1$st through $(d-1)$st power sums.  Because the unsplit Chebyshev polynomials $A_+^\circ$ and
$A_-^\circ$ already satisfy this, replacing each double root $s_j,s_j$ at level
$\sigma_j=(-1)^{d+j}$ by $c_j^-,c_j^+$ preserves $A_--A_+=\text{const}$ precisely when
\begin{equation}\label{eq:overview-moments}
\sum_{j=1}^{d-1}\sigma_j\bigl((c_j^-)^\ell+(c_j^+)^\ell-2s_j^\ell\bigr)=0
\qquad(1\le\ell\le d-1).
\end{equation}
This gives $d-1$ continuous equations in the $d-1$ centers $c_1,\ldots,c_{d-1}$.

To see why~\eqref{eq:overview-moments} always has a solution near $s=(s_1,\ldots,s_{d-1})$, we
change basis from monomials $x^\ell$ to the Lagrange basis of the interior extrema.  Let
$Q(x)=\prod_{i=1}^{d-1}(x-s_i)$ and let $q_k(x)=Q(x)/((x-s_k)Q'(s_k))$ ($1\le k\le d-1$) be
the degree-$(d-2)$ cardinal polynomials satisfying $q_k(s_j)=\delta_{kj}$.  Writing
$\phi(y)-\phi(s_j)=\int_{s_j}^y\phi'(x)\,dx$ for $\deg\phi\le d-1$ and expanding $\phi'$ in
the basis $\{q_k\}$ transforms~\eqref{eq:overview-moments} into $F(c)=0$, where
\[
F_k(c)=\sum_{j=1}^{d-1}(-1)^{j-k}\,\avg_{y\in\{c_j^-,c_j^+\}}\int_{s_j}^{y}q_k(x)\,dx ,
\]
and $\avg_{y\in\{u,v\}}$ denotes the average over the two endpoints.  Near $x=s_k$ we have
$q_k(x)\approx 1$, so the diagonal ($j=k$) term is approximately
$\avg_{y\in\{c_k^-,c_k^+\}}(y-s_k)=c_k-s_k$.  Near $x=s_j$ ($j\ne k$), $q_k$ vanishes at $s_j$
and stays small, so the cross terms are small perturbations and $F(c)\approx c-s$.

By the Poincar\'e--Miranda theorem (Brouwer's fixed point theorem applied to $c\mapsto c-F(c)$
clipped to a box $\mathcal B=\prod_{k=1}^{d-1}[s_k-r_{(k)},s_k+r_{(k)}]$), $F$ is guaranteed to
have a zero inside $\mathcal B$ whenever $F_k>0$ on the upper face $c_k=s_k+r_{(k)}$ and
$F_k<0$ on the lower face $c_k=s_k-r_{(k)}$ for every $k$.  Choosing radii depending on the
distance $m=\min(j,d-j)$ from the nearer endpoint,
\[
r_1=0.17,\qquad r_2=0.32,\qquad r_3=0.41,\qquad r_m=0.44\ \ (m\ge4),
\]
keeps every $r_m<\frac12$, so every resulting integer node $t_j\in\{c_j^-,c_j^+\}$ lies within
$\frac12+0.44=0.94<1$ of $s_j$ and is therefore $\lfloor s_j\rfloor$ or $\lceil s_j\rceil$.
\Cref{fig:box} depicts a two-dimensional slice of $\mathcal B$ at $(n,d)=(30,7)$: the outward
vector field on the boundary forces a zero $c^*$, and which side of the half-integer line
$c_2=5.5$ that zero falls on determines whether $s_2$ rounds to $5$ or $6$.

\begin{figure}[t]
\centering
\begin{tikzpicture}
  \fill[black!8] (-1.920,-2.460) rectangle (1.920,2.460);
  \draw[densely dashed, black!60] (0.244,-2.460) -- (0.244,2.460);
  \draw[densely dashed, black!60] (-1.920,1.359) -- (1.920,1.359);
  \draw[thick] (-1.920,-2.460) rectangle (1.920,2.460);
  \draw[-{Stealth[length=1.6mm]}] (-1.920,-2.460) -- ++(-0.761,-0.857);
  \draw[-{Stealth[length=1.6mm]}] (-1.920,-1.230) -- ++(-0.777,-0.445);
  \draw[-{Stealth[length=1.6mm]}] (-1.920,0.000) -- ++(-0.774,-0.036);
  \draw[-{Stealth[length=1.6mm]}] (-1.920,1.230) -- ++(-0.755,0.366);
  \draw[-{Stealth[length=1.6mm]}] (-1.920,2.460) -- ++(-0.756,0.775);
  \draw[-{Stealth[length=1.6mm]}] (-0.960,-2.460) -- ++(-0.440,-0.855);
  \draw[-{Stealth[length=1.6mm]}] (-0.960,2.460) -- ++(-0.435,0.776);
  \draw[-{Stealth[length=1.6mm]}] (0.000,-2.460) -- ++(-0.132,-0.881);
  \draw[-{Stealth[length=1.6mm]}] (0.000,2.460) -- ++(-0.127,0.750);
  \draw[-{Stealth[length=1.6mm]}] (0.960,-2.460) -- ++(0.190,-0.871);
  \draw[-{Stealth[length=1.6mm]}] (0.960,2.460) -- ++(0.195,0.760);
  \draw[-{Stealth[length=1.6mm]}] (1.920,-2.460) -- ++(0.512,-0.866);
  \draw[-{Stealth[length=1.6mm]}] (1.920,-1.230) -- ++(0.496,-0.454);
  \draw[-{Stealth[length=1.6mm]}] (1.920,0.000) -- ++(0.499,-0.045);
  \draw[-{Stealth[length=1.6mm]}] (1.920,1.230) -- ++(0.518,0.356);
  \draw[-{Stealth[length=1.6mm]}] (1.920,2.460) -- ++(0.517,0.765);
  \draw[line width=0.8pt] (-0.1,-0.1) -- (0.1,0.1) (-0.1,0.1) -- (0.1,-0.1);
  \node[below=2pt, font=\small, inner sep=1pt] at (0,-0.08) {$s$};
  \fill (0.438,0.196) circle (2.3pt);
  \node[above right, font=\small, inner sep=2pt] at (0.438,0.196) {$c^*$};
  \node[font=\scriptsize, align=center] at (-0.838,-1.250) {$t_2=5$\\ $t_3=11$};
  \node[font=\scriptsize, align=center] at (1.082,-1.250) {$t_2=6$\\ $t_3=11$};
  \node[font=\scriptsize, align=center] at (-0.838,1.910) {$t_2=5$\\ $t_3=12$};
  \node[font=\scriptsize, align=center] at (1.082,1.910) {$t_2=6$\\ $t_3=12$};
  \node[font=\small, anchor=west] at (3.170,0) {$F_2>0$};
  \node[font=\small, anchor=east] at (-3.170,0) {$F_2<0$};
  \node[font=\small, anchor=south] at (0,3.610) {$F_3>0$};
  \node[font=\small, anchor=north] at (0,-3.610) {$F_3<0$};
\end{tikzpicture}
\caption{A two-dimensional slice $(c_2,c_3)\in[s_2-r_2,s_2+r_2]\times[s_3-r_3,s_3+r_3]$ of the
box of centers at $(n,d)=(30,7)$, with the remaining centers fixed at their zero values.
Boundary arrows show $(F_2,F_3)$ (scaled by $1/3$) pointing outward on each face, forcing an
interior zero $c^*$ (dot).  The dashed half-integer lines $c_2=5.5$ and $c_3=11.5$ partition
the slice by which integer endpoint becomes the node $t_j$: the unperturbed Chebyshev extrema
$s$ (cross) sit in the nearest-rounding quadrant $(t_2,t_3)=(5,11)$, whereas $c^*$ crosses into
$(t_2,t_3)=(6,11)$, producing the certifying rounding of \cref{fig:overshoot}.}
\label{fig:box}
\end{figure}

Two structural properties make these outward face signs provable across all $s_1\ge 1$:
\begin{enumerate}[leftmargin=*,nosep]
\item \emph{Definite signs of cross terms:} For $j\ne k$, $q_k$ has a simple root at $s_j$ and
no other root within distance $0.94$ (since interior extrema are at least $2s_1\ge 2$ apart).
Hence $\int_{s_j}^y q_k(x)\,dx$ has the same sign as $q_k'(s_j)$ for \emph{both} endpoints
$y=c_j^\pm$, regardless of whether $y$ lies left or right of $s_j$.  Alternation of $Q'(s_j)$
implies that the $j$th term in $F_k$ always has the sign of $s_j-s_k$: on the upper face
$c_k=s_k+r_{(k)}$ only indices $j<k$ pull $F_k$ downward, and on the lower face
$c_k=s_k-r_{(k)}$ only indices $j>k$ push $F_k$ upward.
\item \emph{Inverse scaling in $s_1$ and endpoint monotonicity:} Because $Q$ is a rescaled
Chebyshev polynomial of the second kind $U_{d-1}$, its differential equation gives exact closed
forms for $\sum_{i\ne j}(s_j-s_i)^{-1}$ and $\sum_{i\ne j}(s_j-s_i)^{-2}$, showing that all
deviations scale as $O(1/s_1)$ and are maximized at the tightest separation $s_1=1$.  At the
most delicate index $k=1$ (where $r_1=0.17$ is small), all roots of $q_1$ lie to the right of
$s_1$, making $q_1$ strictly decreasing near $s_1$ so the diagonal term on the lower face is
at most $-r_1$ without approximation loss.
\end{enumerate}
For $d\ge 7$, uniform trigonometric bounds on the one-sided cross-term sums establish strict
face margins (\cref{sec:high}); for $3\le d\le 6$, the same estimates evaluated directly in
$\cos(j\pi/d)$ at $s_1=1$ verify positive margins in exact rational interval arithmetic
(\cref{sec:low}).

\subsection{Finding the optimal rounding by forced moves}\label{sec:overview-algorithm}

Once \cref{thm:main} establishes that a certifying rounding exists whenever $s_1\ge 1$, how do
we find one algorithmically for $1\le d\le\sqrt{n-1}$?  Let $D_*$ denote the normalized
interpolant of a certifying rounding; by uniqueness of the best approximation $g_*$
(\cref{thm:alternation}), $D_*=(g_*+1)/\alpha_d(\OR_n)$ is unique even if more than one
certifying rounding exists.  In particular, $|D_*(z)|\le 1$ at every integer $z\in[0,N]$, and
for each extremum $s_k$, $D_*$ equals $\sigma_k=(-1)^{d+k}$ at \emph{at least one} of the two
roundings $\{\lfloor s_k\rfloor,\lceil s_k\rceil\}$.

Initialize $P=\{t_0,\ldots,t_d\}$ to the nearest rounding of $s_0,\ldots,s_d$, and let $I$ be
the set of indices $k$ whose extremum $s_k\notin\Z$ has not yet been flipped, with $u_k$
denoting the \emph{other} rounding of $s_k$.  At each $k\in I$, we check whether the current
interpolant $D_P$ overshoots $\pm 1$ at $u_k$ via the weighted overshoot score
\[
b_k \;=\; \frac{\sigma_k D_P(u_k)-1}{\prod_{i\ne k}|u_k-t_i|}.
\]
Suppose $P$ is not yet optimal for $D_*$, and measure how far each current node $t_j$ falls
short of attaining $\sigma_j$ under $D_*$ by the nonnegative weighted deficit
\[
E_j \;=\; \frac{1-\sigma_j D_*(t_j)}{\prod_{i\ne j}|t_j-t_i|} \;\ge\; 0,
\qquad M \;=\; \max_{0\le j\le d} E_j.
\]
Any node $t_j$ already attaining $D_*(t_j)=\sigma_j$ has $E_j=0$.  Conversely, if $E_k>0$, then
$D_*(t_k)\ne\sigma_k$, which \emph{forces} $D_*$ to touch $\sigma_k$ at the alternative
rounding: $D_*(u_k)=\sigma_k$.

Interpolating the degree-$d$ difference $D_P-D_*$ on $P$ and evaluating at $u_k$ expresses the
observable score $b_k$ directly in terms of the unknown deficits $E_j$
(see~\eqref{eq:round-deficit}):
\[
b_k \;=\; \frac{\sigma_k D_*(u_k)-1}{\prod_{i\ne k}|u_k-t_i|}
\;+\; E_k \;+\; (u_k-t_k)\sum_{\substack{j\in I\\ j\ne k}}\frac{E_j}{u_k-t_j}.
\]
When $d\le\sqrt{n-1}$, consecutive extrema are separated by $s_1\ge 9/4$ (for $d\ge 3$), and a
short Chebyshev reciprocal-distance bound (\cref{lem:round-interaction}) shows that the sums of
$|u_k-t_j|^{-1}$ over $j<k$ and over $j>k$ are \emph{each strictly less than $1/2$}.  Because
$u_k-t_j$ has opposite signs for $j<k$ and $j>k$ while $|u_k-t_k|=1$ and $0\le E_j\le M$, the
entire cross-talk sum has magnitude strictly less than $M/2$ whenever $M>0$.  Comparing two
cases reveals why the largest score cannot lie:
\begin{itemize}[leftmargin=*,nosep]
\item At an index achieving the maximum deficit $E_k=M>0$, we have $D_*(u_k)=\sigma_k$, so the
first term vanishes and $b_k > 0 + M - M/2 = M/2$.
\item At any index where $t_k$ is already valid ($E_k=0$), $|D_*(u_k)|\le 1$ makes the first
term $\le 0$, so $b_k < 0 + 0 + M/2 = M/2$.
\end{itemize}
Therefore, whenever $M>0$, the maximum score $\max_{k\in I} b_k$ is strictly positive, and
\emph{every} maximizer $p$ has $E_p>0$---meaning $t_p$ cannot appear in any certifying rounding
and $D_*(u_p)=\sigma_p$ is forced.  We permanently replace $t_p$ by $u_p$ (so now $E_p=0$),
remove $p$ from $I$, and repeat.  Once all scores satisfy $b_k\le 0$, we must have $M=0$, so
$D_P=D_*$.  At $(n,d)=(90,5)$, for example, nearest rounding starts at $(0,8,31,58,81,89)$;
indices $1$ and $4$ tie for the largest positive score, flipping $8\to 9$ and then $81\to 80$,
after which the remaining scores are negative and $(0,9,31,58,80,89)$ is optimal.
\Cref{sec:algorithm} gives the $O(d^2)$ barycentric implementation, rank-one score update, and
exact integer binary-search initialization.

\subsection{What rounding costs: second-order amplitude losses}\label{sec:overview-bounds}

Finally, to obtain the closed-form lower bounds of \cref{thm:explicit}, we evaluate the dual
bound $\alpha_d(\OR_n)\ge 2/(1+\hat B)$ at the nearest rounding $\hat P=\{\hat t_0,\ldots,\hat
t_d\}$ ($\hat t_k=\round{s_k}$, rounding half-integers up), where $\hat B=B_{\hat P}$.  Upper
bounding $\hat B$ relative to $a=T(n)$ rests on a simple exact identity valid for any node set
$P=\{t_0<\cdots<t_d\}\subseteq[0,N]$:
\begin{equation}\label{eq:overview-identity}
B_P \;=\; a + \sum_{k=0}^d \eta_k\,|\ell_k(n)|,
\qquad \eta_k \;=\; 1 - (-1)^{d+k}T(t_k)\in[0,2].
\end{equation}
Indeed, $D_P-T$ has degree at most $d$ and takes values $(-1)^{d+k}\eta_k$ on $P$, while
$(-1)^{d+k}\ell_k(n)=|\ell_k(n)|$.  Thus $B_P\ge a$ for \emph{every} $P$, and the excess
$\hat B-a$ is a positively weighted sum of the amplitude losses $\eta_k$ measuring how far $T$
drops below $\pm 1$ at the rounded nodes.

Plugging Markov's first-order derivative bound $|T'|\le 2d^2/N$ ($\eta_k\le d^2/N$)
into~\eqref{eq:overview-identity} immediately recovers Linial and Nisan's bound
$\hat B\le a+(d^2/N)\hat B$, i.e., $\hat B\le\lambda a$ with $\lambda=N/(N-d^2)$, which blows
up as $d^2\to N$.  Because $T'(s_k)=0$ at every interior extremum, however, the true amplitude
loss within distance $|\delta_k|=|\hat t_k-s_k|\le\frac12$ of $s_k$ is quadratic in $\delta_k$.
In trigonometric coordinates $z=N\sin^2(\varphi/2)$, where $T(z)=(-1)^d\cos(d\varphi)$, an
exact product-to-sum calculation (\cref{lem:phase}) shows that $\eta_0=\eta_d=0$ and
\[
\eta_k \;\le\; \frac{d^2\delta_k^2/2}{\Gamma_k^2-n/2} \;\le\; \eta^*,
\qquad \Gamma_k=\frac N2\sin\frac{k\pi}{d}\qquad(1\le k\le d-1),
\]
which has order $O(d^4/n^2)$ rather than $O(d^2/n)$.  Noting that $\sum_{k=0}^d|\ell_k(n)|=\hat B$
while $\ell_d(n)\ge 1$ carries weight $\eta_d=0$,~\eqref{eq:overview-identity} gives
$\hat B-a\le\eta^*(\hat B-1)$, yielding the general second-order bound~\eqref{eq:sharp-intro}.
Comparing~\eqref{eq:sharp-intro} to $2/(1+a)$ loses at most a relative factor of order
$\eta^*(a-1)/(a+1)=O(d^4/n^2)\cdot O(d^2/n)=O(d^6/n^3)$, which specializes for
$d^2\le(n-1)/2$ to the factor $1-d^6/(4n^3)$ of \cref{thm:explicit}.  Full proofs appear in
\cref{sec:bounds}.

\FloatBarrier
\label{page:overview-end}

\section{Preliminaries}\label{sec:preliminaries}

This section establishes the general framework used throughout the paper: notation and basic
Chebyshev properties (\cref{sec:prelim-notation}), linear programming duality and the explicit
divided-difference certificate (\cref{sec:prelim-lp}), discrete alternation, exactness of
$\min_P B_P$, and certifying sets (\cref{sec:prelim-cert}), and the reduction from the Boolean
hypercube together with the spacing of the Chebyshev extrema (\cref{sec:prelim-cube}).

\subsection{Notation and Chebyshev polynomials}\label{sec:prelim-notation}

Throughout, $1\le d<n$, $N=n-1$, $[n]=\{0,1,\ldots,n\}$, and $f:[n]\to\{-1,+1\}$ is the
univariate OR target defined by $f(z)=-1$ for $0\le z\le N$ and $f(n)=+1$.  We write
$h=\pi/(2d)$,
\[
s_k=N\sin^2(kh)=\tfrac N2\bigl(1-\cos(k\pi/d)\bigr),\qquad \sigma_k=(-1)^{d+k}\qquad
(0\le k\le d),
\]
and $L=s_1$.  The points $s_1,\ldots,s_{d-1}$ are the \emph{interior extrema}, and for
$1\le j\le d-1$ we write $m_j=\min(j,d-j)$ for the index distance of $s_j$ from the nearer
endpoint.  The degree-$d$ Chebyshev polynomial of the first kind is defined by
$T_d(\cos\theta)=\cos(d\theta)$, its rescaling to $[0,N]$ is $T(x)=T_d(2x/N-1)$, and
$a=T(n)$.  We write $\avg_{y\in\{u,v\}}\phi(y)=\frac12(\phi(u)+\phi(v))$ (including when
$u=v$).

For any set $P=\{t_0<\cdots<t_d\}$ of $d+1$ real points in $[0,N]$, its Lagrange basis
polynomials, alternating interpolant, growth value at $n$, associated error, and balanced
approximation are
\begin{gather*}
\ell_k(x)=\prod_{i\ne k}\frac{x-t_i}{t_k-t_i},\qquad
D_P(x)=\sum_{k=0}^d\sigma_k\ell_k(x),\\
B_P=D_P(n),\qquad
\eps_P=\frac{2}{1+B_P},\qquad
g_P(x)=\eps_P D_P(x)-1.
\end{gather*}
A \emph{rounding} is a set of integers $P=\{t_0,\ldots,t_d\}$ with
$t_k\in\{\lfloor s_k\rfloor,\lceil s_k\rceil\}$ for all $0\le k\le d$ (which fixes $t_0=0$ and
$t_d=N$).  An integer $(d+1)$-subset $P\subseteq\{0,\ldots,N\}$ is \emph{certifying} if
$|D_P(z)|\le 1$ for every integer $z\in[0,N]$, as in~\eqref{eq:certifying}.

We use three standard properties of $T_d$~\cite{Riv90}: $|T_d(x)|\le1$ for $|x|\le1$;
$T_d(-\cos(k\pi/d))=\cos(d\pi-k\pi)=(-1)^{d+k}$; and for $x\ge1$,
$T_d(x)=\frac12(w^d+w^{-d})$ with $w=x+\sqrt{x^2-1}$, so $T_d$ is strictly increasing on
$[1,\infty)$.  Consequently $|T|\le1$ on $[0,N]$, $T(s_k)=\sigma_k$, and
$a=T_d\bigl(\frac{n+1}{n-1}\bigr)\ge1$.  Note that $s_k$ can be an integer only when
$\cos(k\pi/d)$ is rational; by Niven's theorem~\cite{Niv56} the only rational values of
$\cos(k\pi/d)$ are $0$, $\pm\frac12$, and $\pm1$, so at most five of the $s_k$ are ever
integers regardless of $d$.

\begin{lemma}\label{lem:bpos}
For every $P=\{t_0<\cdots<t_d\}\subseteq[0,N]$ and every $0\le k\le d$, we have
$\sigma_k\ell_k(n)=|\ell_k(n)|>0$.  Consequently $B_P=\sum_{k=0}^d|\ell_k(n)|\ge1$ and
$\eps_P\in(0,1]$.
\end{lemma}

\begin{proof}
In $\ell_k(n)$, the numerator $\prod_{i\ne k}(n-t_i)$ is positive, while the denominator
$\prod_{i\ne k}(t_k-t_i)$ has $d-k$ negative factors (those with $i>k$), so $\ell_k(n)$ has
sign $(-1)^{d-k}=\sigma_k$.  Since $\sum_{k=0}^d\ell_k\equiv 1$, we have
$\sum_{k=0}^d\ell_k(n)=1$, and therefore
$B_P=\sum_{k=0}^d|\ell_k(n)|\ge\bigl|\sum_{k=0}^d\ell_k(n)\bigr|=1$.
\end{proof}

\subsection{Linear programming duality and the divided-difference certificate}\label{sec:prelim-lp}

For any target $\phi:[n]\to\R$, viewed as a vector in $\R^{n+1}$, its best uniform degree-$d$
approximation error is the value of the primal linear program
\[
\alpha_d(\phi)=\min\ \norminf{r}\quad\text{subject to}\quad Ax+r=\phi,
\]
where $A$ is the $(n+1)\times(d+1)$ Vandermonde matrix $A(i,j)=i^{\,j}$ ($i\in[n]$,
$0\le j\le d$) and $x\in\R^{d+1}$ holds the polynomial's coefficients; in particular
$\alpha_d(f)=\alpha_d(\OR_n)$ (confirmed on $\{0,1\}^n$ in \cref{prop:cube} below).  The dual
linear program is
\[
\beta_d(\phi)=\max\ \braket{\phi}{\psi}\quad\text{subject to}\quad\normone{\psi}\le1,\ \ A^\top\psi=0,
\]
where $A^\top\psi=0$ states that $\psi$ is orthogonal to every polynomial of degree at most
$d$.  For any primal-feasible $(x,r)$ and dual-feasible $\psi$, H\"older's inequality gives
weak duality:
\begin{equation}\label{eq:weak-duality}
\braket{\phi}{\psi}=\braket{Ax+r}{\psi}=\braket{r}{\psi}\le\normone{\psi}\,\norminf{r}\le\norminf{r}.
\end{equation}
When $\norminf{r}>0$, equality holds throughout~\eqref{eq:weak-duality} if and only if
$\normone{\psi}=1$ and $\psi$ is supported on points where $|r|$ is maximal, with
$\sgn\psi(z)=\sgn r(z)$ there.

Now fix a set $P=\{t_0<\cdots<t_d\}$ of $d+1$ integers in $[0,N]$ and put $t_{d+1}=n$.  Because
$\eps_P(1+B_P)=2$, the residual $r=f-g_P$ satisfies $r(z)=-\eps_P D_P(z)$ for $z\in[0,N]$ and
$r(n)=2-\eps_P B_P=\eps_P$, so
\begin{equation}\label{eq:rsigns}
r(t_i)=(-1)^{d+1+i}\,\eps_P\qquad(0\le i\le d+1).
\end{equation}
Thus $g_P$ equioscillates with error $\eps_P$ on $P\cup\{n\}$ (though $|r(z)|$ may exceed
$\eps_P$ at other integers).  Regardless of what happens outside $P\cup\{n\}$, $\eps_P$ is a
valid lower bound on $\alpha_d(\OR_n)$.

\begin{theorem}[de la Vall\'ee Poussin; see {\cite{Che66}}]\label{thm:dual}
For every set $P=\{t_0<\cdots<t_d\}\subseteq\{0,\ldots,N\}$ of $d+1$ integers,
\[
\alpha_d(\OR_n)\;\ge\;\eps_P\;=\;\frac{2}{1+B_P}.
\]
\end{theorem}

On an interval (and by the identical proof on any finite subset of $\R$), de la Vall\'ee
Poussin's theorem states that if the error of a degree-$d$ polynomial alternates in sign on
$d+2$ points with magnitude at least $\delta$ at each, no degree-$d$ polynomial has uniform
error less than $\delta$~\cite[Theorem~2.2]{SV13};~\eqref{eq:rsigns} gives this with
$\delta=\eps_P$.  We prove \cref{thm:dual} by constructing the explicit dual certificate
supported on $S=P\cup\{n\}$ (of the same divided-difference family used for square-spaced nodes
in~\cite{KLS96,Spa08} and general symmetric functions in~\cite{BT15}), using a standard
finite-difference identity.

\begin{fact}\label{fact:findiff}
For every polynomial $p$ of degree less than $n$,
$\displaystyle\sum_{z=0}^n (-1)^z \binom{n}{z} p(z) = 0$.
\end{fact}

\begin{proof}
The forward difference $(\Delta p)(z)=p(z+1)-p(z)$ lowers the degree of any nonconstant
polynomial by $1$ and annihilates constants, so $\Delta^n p=0$ whenever $\deg p<n$.  Writing
$\Delta=\mathrm{E}-1$ with $(\mathrm{E}p)(z)=p(z+1)$, the binomial theorem gives
\[
0=(\Delta^n p)(0)=\sum_{z=0}^n\binom{n}{z}(-1)^{n-z}(\mathrm{E}^zp)(0)
=(-1)^n\sum_{z=0}^n(-1)^z\binom{n}{z}p(z).\qedhere
\]
\end{proof}

\begin{proof}[Proof of \cref{thm:dual}]
Put $S=P\cup\{n\}$ ($|S|=d+2$) and $u(z)=\prod_{j\in[n]\setminus S}(z-j)$, a polynomial of
degree $n-d-1$ vanishing precisely on $[n]\setminus S$.  Define
\[
\psi(z)=c\,(-1)^{n-z}\binom{n}{z}\,u(z)\qquad(z\in[n]),
\]
with normalizing constant $c>0$ chosen so that $\normone{\psi}=1$.

\emph{Feasibility.}  For $0\le m\le d$ the polynomial $z^m u(z)$ has degree at most $n-1$, so
\cref{fact:findiff} gives $\sum_z\psi(z)z^m=(-1)^n c\sum_z(-1)^z\binom nz z^m u(z)=0$, and hence
$A^\top\psi=0$.

\emph{Signs.}  For $0\le i\le d+1$, among the $n-t_i$ elements of $[n]$ strictly greater than
$t_i$, exactly $d+1-i$ belong to $S$, so $u(t_i)$ contains $\tau_i=n-t_i-(d+1-i)$ negative
factors.  Thus $\sgn\psi(t_i)=(-1)^{n-t_i+\tau_i}=(-1)^{d+1+i}$.

\emph{Value.}  With $r=f-g_P$, orthogonality $A^\top\psi=0$ and~\eqref{eq:rsigns} yield
\[
\braket{f}{\psi}=\braket{g_P+r}{\psi}=\braket{r}{\psi}=\sum_{i=0}^{d+1}r(t_i)\,\psi(t_i)
=\eps_P\sum_{i=0}^{d+1}|\psi(t_i)|=\eps_P.
\]
Weak duality~\eqref{eq:weak-duality}, together with the symmetrization of Minsky and
Papert~\cite{MP69}, gives $\alpha_d(\OR_n)=\alpha_d(f)\ge\braket{f}{\psi}=\eps_P$.
\end{proof}

\begin{remark}[The certificate as a divided difference]\label{rem:divdiff}
For $z\in S$, substituting $\prod_{j\in[n],\,j\ne z}(z-j)=(-1)^{n-z}\,z!\,(n-z)!$ simplifies
$\psi$ to
\[
\psi(z)=c\,(-1)^{n-z}\binom nz\,u(z)
=\frac{c\,n!}{\prod_{j\in S,\,j\ne z}(z-j)} .
\]
These are the weights of the \emph{divided difference} $w[S]=\sum_{z\in S}w(z)/\prod_{j\in S,\,j\ne z}(z-j)$,
which annihilates polynomials of degree at most $d$ and satisfies
$w(n)-\sum_{i=0}^d\ell_i(n)w(t_i)=w[S]\prod_{i=0}^d(n-t_i)$ by Newton's interpolation formula.
The binomial representation is the form that lifts cleanly to $\{0,1\}^n$: dividing by
$\binom{n}{|x|}$ gives $c\,(-1)^{|x|}u(n-|x|)$, where \cref{fact:findiff} reflects the
orthogonality of parity to low-degree multilinear polynomials.
\end{remark}

\subsection{Alternation, exactness, and certifying sets}\label{sec:prelim-cert}

Optimality on finite subsets of $\R$ is governed by Chebyshev's alternation theorem.

\begin{theorem}[Alternation theorem; see {\cite{Che66}}]\label{thm:alternation}
Let $X\subset\R$ be finite with $|X|\ge d+2$, and let $\phi:X\to\R$ not be the restriction to
$X$ of a polynomial of degree at most $d$.  A polynomial $q$ of degree at most $d$ is a best
uniform approximation of $\phi$ on $X$ if and only if there are $d+2$ points
$x_0<x_1<\cdots<x_{d+1}$ in $X$ at which $\phi-q$ attains $\pm\max_X|\phi-q|$ with
alternating signs.  Moreover the best approximation is unique.
\end{theorem}

Note that $f$ is never a degree-$d$ polynomial on $[n]$ when $d<n$, because any polynomial of
degree at most $n-1$ equal to $-1$ at the $n$ points $0,\ldots,N$ is identically $-1$.
Optimizing the lower bound of \cref{thm:dual} over all $(d+1)$-subsets $P$ is exact:

\begin{proposition}\label{prop:exact}
For all $d<n$,
\[
\alpha_d(\OR_n)\;=\;\max_P\ \eps_P\;=\;\frac{2}{1+\min_P B_P},
\]
where $P$ ranges over all $(d{+}1)$-subsets of $\{0,\ldots,N\}$.
\end{proposition}

\begin{proof}
By \cref{thm:dual}, $\alpha_d(\OR_n)\ge\max_P\eps_P$; we show equality for some $P$.  By
strong linear programming duality, $\alpha_d(f)=\beta_d(f)$ is attained at an extreme point
$\psi^*$ of the dual polytope $V=\{\psi:A^\top\psi=0,\ \normone{\psi}\le1\}$.  Since
$\beta_d(f)\ge\eps_P>0$, $\psi^*\ne 0$ and hence $\normone{\psi^*}=1$.

We claim the support $S^*$ of $\psi^*$ has size $d+2$.  If $|S^*|\le d+1$, the Vandermonde
system $A^\top\psi^*=0$ forces $\psi^*=0$.  If $|S^*|\ge d+3$, the kernel of $A^\top$
supported on $S^*$ has dimension at least $|S^*|-(d+1)\ge 2$, so it contains a vector $w$
linearly independent of $\psi^*$ satisfying $\sum_{z\in S^*}\sgn(\psi^*(z))w(z)=0$; then
$\psi^*\pm tw\in V$ for small $t>0$, contradicting extremality.

On a $(d+2)$-point support $S^*$, $A^\top\psi=0$ fixes $\psi$ up to a scalar, so $\psi^*$ is
(up to sign) the certificate of \cref{thm:dual} for $S^*$.  We must have $n\in S^*$, for
otherwise $f\equiv -1$ on $S^*$ and $\braket{f}{\psi^*}=-\sum_z\psi^*(z)=0<\eps_P$.  Writing
$S^*=P^*\cup\{n\}$ yields $\alpha_d(\OR_n)=\beta_d(f)=|\braket{f}{\psi^*}|=\eps_{P^*}$.
\end{proof}

\begin{remark}[Exactness without strong duality]\label{rem:altexact}
\Cref{prop:exact} also follows directly from \cref{thm:alternation} without appealing to strong
LP duality (the route taken in our Lean formalization).  Let $q^\star$ be the best degree-$d$
approximation to $f$, with error $\eps^\star>0$ equioscillating on $z_0<\cdots<z_{d+1}$ in
$[n]$.  Necessarily $z_{d+1}=n$, else $q^\star+1$ would change sign $d+1$ times on $[0,N]$ and
have $d+1$ roots.  Setting $P=\{z_0,\ldots,z_d\}$ and $e_0=f(z_0)-q^\star(z_0)=\pm\eps^\star$,
we have $q^\star(z_k)=-1-(-1)^k e_0$ for $k\le d$, so interpolating on $P$ via \cref{lem:bpos}
gives $q^\star(n)=-1-(-1)^d e_0 B_P$.  Combining with $1-q^\star(n)=(-1)^{d+1}e_0$ forces
$(-1)^d e_0(1+B_P)=-2$, whence $\eps^\star=|e_0|=2/(1+B_P)=\eps_P$.
\end{remark}

A certifying set immediately solves the finite search in \cref{prop:exact}:

\begin{lemma}[Certifying sets]\label{lem:cert}
Let $P=\{t_0<\cdots<t_d\}$ be a set of $d+1$ integers in $[0,N]$.
\begin{enumerate}[label=(\alph*),nosep]
\item If $P$ is certifying, then $|g_P(z)-f(z)|\le\eps_P$ for every $z\in[n]$, with equality
and alternating signs on $P\cup\{n\}$; $g_P$ is the unique best univariate approximation of
degree at most $d$; $\alpha_d(\OR_n)=\eps_P$; and $B_P\le B_{P'}$ for every $(d+1)$-subset
$P'\subseteq\{0,\ldots,N\}$.
\item Conversely, if $|D_P(z)|>1$ for some integer $z\in[0,N]$, then $g_P$ is not a best
approximation, although $\eps_P$ remains a valid lower bound on $\alpha_d(\OR_n)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For every integer $z\in[0,N]$, $|f(z)-g_P(z)|=\eps_P|D_P(z)|\le\eps_P$
by~\eqref{eq:certifying}, while~\eqref{eq:rsigns} gives error $\pm\eps_P$ with alternating
signs on $P\cup\{n\}$.  By \cref{thm:dual,thm:alternation}, $g_P$ is the unique best
approximation and $\alpha_d(\OR_n)=\eps_P\ge\eps_{P'}$, i.e., $B_P\le B_{P'}$, for every $P'$.

(b) Suppose $M=\max_{z\in\{0,\ldots,N\}}|D_P(z)|>1$.  The maximum error of $g_P$ on $[n]$ is
$\eps_P M$, attained solely at integers $z\in[0,N]$ with $|D_P(z)|=M$ (and in particular not at
$n$, where the error is $\eps_P<\eps_P M$).  If $g_P$ were optimal, \cref{thm:alternation}
would supply $d+2$ points in $[0,N]$ where $f-g_P=-\eps_P D_P$ alternates in sign, forcing
$D_P$ to have $d+1$ roots---impossible for a nonzero polynomial of degree at most $d$.
\end{proof}

\subsection{Reduction to the Boolean hypercube and geometry of the extrema}\label{sec:prelim-cube}

We record the equivalence between multivariate approximation on $\{0,1\}^n$ and univariate
approximation on $[n]$, writing $|x|=x_1+\cdots+x_n$ for the Hamming weight of $x\in\{0,1\}^n$.

\begin{proposition}[Reduction to the hypercube]\label{prop:cube}
Let $d<n$.
\begin{enumerate}[label=(\alph*),nosep]
\item If a real polynomial $p$ of degree at most $d$ satisfies $|p(x)-\OR_n(x)|\le\eps$ for
every $x\in\{0,1\}^n$, then some univariate polynomial $q$ of degree at most $d$ satisfies
$|q(z)-f(z)|\le\eps$ for every $z\in[n]$, and conversely.  Hence
$\alpha_d(\OR_n)=\min_{\deg q\le d}\max_{z\in[n]}|q(z)-f(z)|$.
\item Let $P$ be a set of $d+1$ integers in $[0,N]$, let $\psi$ be the certificate in the proof
of \cref{thm:dual}, and let $\psi_P(x)=\psi(n-|x|)/\binom{n}{|x|}$ for $x\in\{0,1\}^n$.  Then
$\sum_x\psi_P(x)p(x)=0$ for every polynomial $p$ of degree at most $d$, and
$\sum_x\psi_P(x)\OR_n(x)=\eps_P\normone{\psi_P}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Since $x_i^2=x_i$ on $\{0,1\}^n$, $p$ agrees on $\{0,1\}^n$ with a linear combination of
multilinear monomials $x_S=\prod_{i\in S}x_i$ ($|S|\le d$).  Among the $\binom nk$ inputs of
weight $k$, exactly $\binom{n-|S|}{k-|S|}=\binom nk\binom{k}{|S|}/\binom{n}{|S|}$ satisfy
$x_S=1$, and $\binom{k}{|S|}$ is a degree-$|S|$ polynomial in $k$.  Thus the weight-$k$ average
$\bar p(k)$ of $p$, and hence $q(z)=\bar p(n-z)$, is a univariate polynomial of degree at most
$d$ satisfying $|q(z)-f(z)|\le\eps$.  Conversely, any univariate $q$ of degree at most $d$
lifts to $p(x)=q(n-|x|)$ with the same worst-case error.

(b) Grouping $\{0,1\}^n$ by Hamming weight $k=n-z$ and using $\bar p$ and $q$ from (a),
\[
\sum_{x\in\{0,1\}^n}\psi_P(x)p(x)=\sum_{k=0}^n\psi(n-k)\,\bar p(k)=\sum_{z=0}^n\psi(z)\,q(z)=0,
\]
while $\sum_x\psi_P(x)\OR_n(x)=\braket{f}{\psi}=\eps_P$ and $\normone{\psi_P}=\normone{\psi}=1$.
\end{proof}

Finally, we record the spacing of the Chebyshev extrema $s_k=N\sin^2(kh)$ ($h=\pi/(2d)$,
$L=s_1$).

\begin{lemma}[Geometry of the extrema]\label{lem:geometry}
For $0\le k<d$, $s_{k+1}-s_k=L\,\sin((2k+1)h)/\sin h$.  The gaps increase toward the center:
$s_{k+1}-s_k\ge L$ for every $k$, and if $d\ge3$ then every gap between two interior extrema
is at least $s_2-s_1=L(1+2\cos(\pi/d))\ge2L$.  Moreover $L\ge N/d^2$, the condition $s_1\ge1$
is equivalent to $N(1-\cos(\pi/d))\ge2$, and there are at most $2^{d-1}$ roundings.
\end{lemma}

\begin{proof}
By the product-to-sum formula, $s_{k+1}-s_k=N(\sin^2((k+1)h)-\sin^2(kh))=N\sin((2k+1)h)\sin h$,
with $N=L/\sin^2 h$.  The angles $(2k+1)h\in(0,\pi)$ are symmetric around $\pi/2$ under
$k\mapsto d-1-k$, so $\sin((2k+1)h)$ increases toward the middle and attains its minimum $\sin
h$ at $k=0,d-1$.  For interior extrema ($1\le k\le d-2$), the minimum occurs at $k=1$, where
$\sin(3h)/\sin h=3-4\sin^2 h=1+2\cos(\pi/d)\ge 2$ for $d\ge 3$.  Using $\sin x\ge 2x/\pi$ on
$[0,\pi/2]$ gives $L=N\sin^2 h\ge N/d^2$.  The cosine form is $s_1=\frac N2(1-\cos(\pi/d))$,
and fixing $t_0=0$, $t_d=N$ leaves at most two choices for each of $t_1,\ldots,t_{d-1}$.
\end{proof}

\section{The paired-root construction}\label{sec:construction}

Following the blueprint in \cref{sec:overview-paired,sec:overview-moments}, we now formalize
the split-root level polynomials $A_\pm$, encode the constant-difference requirement
$A_--A_+=C$ via a continuous moment map $F:\mathcal B\to\R^{d-1}$ on a box around the interior
extrema, and apply the Poincar\'e--Miranda theorem to reduce \cref{thm:main} for $d\ge 2$ to
outward sign conditions on the faces of $\mathcal B$ (\cref{prop:reduction}).  Throughout this
section, assume $d\ge 2$ and $L=s_1\ge 1$.

\begin{definition}[Box and pairs]\label{def:box}
Define the radii
\[
r_1=0.17,\qquad r_2=0.32,\qquad r_3=0.41,\qquad r_m=0.44\quad(m\ge 4),
\]
and write $r_{(j)}=r_{m_j}$ ($m_j=\min(j,d-j)$) for the radius assigned to the interior
extremum $s_j$.  The \emph{box of centers} is
$\mathcal B=\prod_{j=1}^{d-1}[s_j-r_{(j)},\,s_j+r_{(j)}]$.  For $c\in\mathcal B$, set
\[
w_j=\dist(c_j,\Z),\qquad c_j^-=c_j-w_j,\qquad c_j^+=c_j+w_j\qquad(1\le j\le d-1).
\]
\end{definition}

\begin{lemma}[Pairs]\label{lem:pairs}
Let $c\in\mathcal B$.  For each $1\le j\le d-1$, at least one of $c_j^-,c_j^+$ is an integer,
no integer lies in the open interval $(c_j^-,c_j^+)$, and
$|c_j^--s_j|,|c_j^+-s_j|\le\frac12+r_{(j)}\le0.94$.  Moreover $0<c_1^-$, $c_{d-1}^+<N$, and
$c_j^+<c_{j+1}^-$ for $1\le j<d-1$.  Consequently $(z-c_j^-)(z-c_j^+)\ge0$ for every integer
$z$, and choosing an integer $t_j\in\{c_j^-,c_j^+\}$ for each $j$, together with $t_0=0$ and
$t_d=N$, produces a strictly increasing rounding with $|t_k-s_k|\le0.94$ for all $k$.
\end{lemma}

\begin{proof}
Let $z_0$ be an integer nearest to $c_j$, so $w_j=|c_j-z_0|\le\frac12$.  If $c_j\ge z_0$, then
$c_j^-=z_0$ and $c_j^+=2c_j-z_0\in[z_0,z_0+1]$; if $c_j<z_0$, then $c_j^+=z_0$ and
$c_j^-\in[z_0-1,z_0]$.  In either case one endpoint is $z_0$, the open interval $(c_j^-,c_j^+)$
contains no integer, and $(z-c_j^-)(z-c_j^+)\ge 0$ at every $z\in\Z$.  Both endpoints lie
within $w_j+|c_j-s_j|\le\frac12+r_{(j)}\le 0.94$ of $s_j$.  Furthermore,
$c_1^-\ge L-r_1-\frac12=L-0.67>0$ and $c_{d-1}^+\le N-L+0.67<N$; for $d\ge 3$ and
$1\le j<d-1$, \cref{lem:geometry} gives $s_{j+1}-s_j\ge 2L\ge 2$, so
$c_{j+1}^--c_j^+\ge 2-(r_{(j)}+r_{(j+1)}+1)\ge 2-1.88>0$.  Hence
$0=t_0<t_1<\cdots<t_d=N$, and any integer within $0.94<1$ of $s_k$ belongs to
$\{\lfloor s_k\rfloor,\lceil s_k\rceil\}$.
\end{proof}

\begin{definition}[Moment map]\label{def:moments}
Let $Q(x)=\prod_{i=1}^{d-1}(x-s_i)$ be the interior nodal polynomial and, for $1\le k\le d-1$,
let $q_k(x)=Q(x)/((x-s_k)Q'(s_k))$ be the degree-$(d-2)$ cardinal polynomials of the interior
extrema ($q_k(s_j)=\delta_{kj}$).  For $c\in\mathcal B$ and $1\le j,k\le d-1$, define
\[
X_{kj}(c)=(-1)^{j-k}\avg_{y\in\{c_j^-,c_j^+\}}\int_{s_j}^{y}q_k(x)\,dx,
\qquad
F_k(c)=\sum_{j=1}^{d-1}X_{kj}(c).
\]
Because $w_j$ and $c_j^\pm$ depend continuously on $c_j$, $F=(F_1,\ldots,F_{d-1})$ is
continuous on $\mathcal B$.  We call $X_{kk}$ the \emph{diagonal term} and $X_{kj}$ ($j\ne k$)
the \emph{cross terms} of $F_k$.
\end{definition}

\begin{lemma}[Moment identity]\label{lem:moment-identity}
If $F(c)=0$, then for every polynomial $\phi$ of degree at most $d-1$,
\[
\sum_{j=1}^{d-1}\sigma_j\bigl(\phi(c_j^-)+\phi(c_j^+)-2\phi(s_j)\bigr)=0 .
\]
\end{lemma}

\begin{proof}
Since $\deg\phi'\le d-2$, Lagrange interpolation on $s_1,\ldots,s_{d-1}$ gives
$\phi'=\sum_{k=1}^{d-1}\phi'(s_k)q_k$.  Multiplying $F_k(c)=0$ by $2\sigma_k\phi'(s_k)$,
summing over $k$, and using $\sigma_k(-1)^{j-k}=\sigma_j$ gives
\[
0=\sum_{j=1}^{d-1}\sigma_j\sum_{y\in\{c_j^-,c_j^+\}}\int_{s_j}^{y}\sum_{k=1}^{d-1}
\phi'(s_k)q_k(x)\,dx
=\sum_{j=1}^{d-1}\sigma_j\sum_{y\in\{c_j^-,c_j^+\}}\bigl(\phi(y)-\phi(s_j)\bigr).\qedhere
\]
\end{proof}

\paragraph{Level polynomials.}
Partition the $2d$ roots across levels $+1$ and $-1$ by assigning $0$ to level $\sigma_0$, $N$
to level $\sigma_d=+1$, and each interior pair $c_j^-,c_j^+$ to level $\sigma_j$.  Let $A_+$
and $A_-$ be the monic polynomials whose roots (with multiplicity) are those assigned to $+1$
and $-1$, respectively, and let $A_+^\circ,A_-^\circ$ be the unsplit counterparts obtained by
replacing each pair $c_j^-,c_j^+$ with the double root $s_j,s_j$.  Because
$\sigma_0,\ldots,\sigma_d$ alternate, each level receives $d$ roots, so $A_\pm$ and
$A_\pm^\circ$ are monic of degree $d$.

\begin{lemma}[Chebyshev level polynomials]\label{lem:cheb-levels}
Let $\kappa>0$ be the leading coefficient of $T$.  Then $T-1=\kappa A_+^\circ$ and
$T+1=\kappa A_-^\circ$.  In particular $A_-^\circ-A_+^\circ=2/\kappa$ is constant, and the
roots of $A_+^\circ$ and of $A_-^\circ$ have identical power sums of orders $1,\ldots,d-1$.
\end{lemma}

\begin{proof}
At each $s_k$, $T(s_k)=\sigma_k$; at each interior $s_j$, $T'(s_j)=0$ makes $s_j$ a root of
$T-\sigma_j$ of multiplicity at least $2$, while $0$ and $N$ are roots of $T-\sigma_0$ and
$T-\sigma_d$.  For each level these account for all $d$ roots of $T\mp 1$, giving
$T\mp 1=\kappa A_\pm^\circ$.  Thus $A_-^\circ-A_+^\circ=2/\kappa$ has vanishing coefficients of
$x^{d-1},\ldots,x^1$, so $A_+^\circ$ and $A_-^\circ$ share the first $d-1$ elementary symmetric
functions of their roots, and by Newton's identities the first $d-1$ power sums.
\end{proof}

\begin{lemma}[Certifying polynomial from a zero]\label{lem:zero-certifies}
Let $c\in\mathcal B$ satisfy $F(c)=0$, and let $P$ be a rounding chosen as in \cref{lem:pairs}.
Then $A_--A_+=C$ for a constant $C>0$, the polynomial $D=(A_-+A_+)/C$ equals $D_P$, and
$|D_P(z)|\le1$ at every integer $z\in[0,N]$.
\end{lemma}

\begin{proof}
Writing $p_\ell(A)$ for the $\ell$th power sum of the roots of $A$, replacing $s_j,s_j$ by
$c_j^-,c_j^+$ at level $\sigma_j$ gives
\[
p_\ell(A_+)-p_\ell(A_-)=p_\ell(A_+^\circ)-p_\ell(A_-^\circ)+\sum_{j=1}^{d-1}\sigma_j
\bigl((c_j^-)^\ell+(c_j^+)^\ell-2s_j^\ell\bigr).
\]
For $1\le\ell\le d-1$, both terms on the right vanish by \cref{lem:cheb-levels} and
\cref{lem:moment-identity} (with $\phi(x)=x^\ell$), so Newton's identities imply that
$C=A_--A_+$ is constant.

At any integer $z\in[0,N]$, every paired factor $(z-c_j^-)(z-c_j^+)$ is nonnegative by
\cref{lem:pairs}.  The polynomial $A_+$ contains the endpoint factor $z-N\le 0$ (and $z\ge 0$
when $\sigma_0=+1$), whereas the only endpoint factor that can appear in $A_-$ is $z\ge 0$
(when $\sigma_0=-1$).  Thus $A_+(z)\le 0\le A_-(z)$ for every integer $z\in[0,N]$.  Evaluating
at $z=N$ gives $C=A_-(N)-A_+(N)=A_-(N)>0$ since $N>c_j^+$ for all $j$.  Hence
$A_+(z)\in[-C,0]$ and $A_-(z)+A_+(z)=2A_+(z)+C\in[-C,C]$, so $|D(z)|\le 1$ on $\{0,\ldots,N\}$.
Finally, $D=+1$ at roots of $A_+$ and $D=-1$ at roots of $A_-$, so $D(t_k)=\sigma_k$ for
$0\le k\le d$, identifying $D=D_P$.
\end{proof}

\begin{lemma}[Poincar\'e--Miranda~\cite{Mir40,Kul97}]\label{lem:brouwer}
Let $\mathcal B=\prod_{k=1}^{d-1}[\beta_k^-,\beta_k^+]$ with $\beta_k^-<\beta_k^+$, and let
$F:\mathcal B\to\R^{d-1}$ be continuous with $F_k(c)<0$ whenever $c_k=\beta_k^-$ and
$F_k(c)>0$ whenever $c_k=\beta_k^+$.  Then $F(c)=0$ for some $c\in\mathcal B$.
\end{lemma}

\begin{proof}
Let $\Pi:\R^{d-1}\to\mathcal B$ clip each coordinate to $[\beta_k^-,\beta_k^+]$.  By Brouwer's
fixed point theorem, the continuous self-map $\Gamma(c)=\Pi(c-F(c))$ of $\mathcal B$ has a
fixed point $c^*$.  If $c^*_k=\beta_k^+$, then $F_k(c^*)>0$ implies
$\Gamma_k(c^*)<\beta_k^+$, a contradiction; similarly $c^*_k\ne\beta_k^-$.  Thus
$\beta_k^-<c^*_k<\beta_k^+$, where $\Pi_k(x)=c^*_k$ forces $x=c^*_k$ and hence $F_k(c^*)=0$.
\end{proof}

\begin{proposition}[Reduction to face signs]\label{prop:reduction}
Let $d\ge2$ and $s_1\ge1$.  Suppose that for every $1\le k\le d-1$ and every $c\in\mathcal B$,
\begin{equation}\label{eq:faces}
F_k(c)>0\ \text{ if } c_k=s_k+r_{(k)},\qquad F_k(c)<0\ \text{ if } c_k=s_k-r_{(k)} .
\end{equation}
Then there exists a strictly increasing certifying rounding $P$ with $|t_k-s_k|\le0.94$ for all
$0\le k\le d$.
\end{proposition}

\begin{proof}
Combine \cref{lem:brouwer}, \cref{lem:pairs}, and \cref{lem:zero-certifies}.
\end{proof}

\section{General properties of the moment map}\label{sec:moments}

Before splitting into $d\ge 7$ (\cref{sec:high}) and $3\le d\le 6$ (\cref{sec:low}), we collect
three exact properties that hold across \emph{all} degrees $d\ge 3$ with $s_1\ge 1$: the
definite signs of the cross terms $X_{kj}$, monotonicity of the diagonal terms at the two end
extrema $k\in\{1,d-1\}$, and closed-form expressions for the reciprocal sums of the interior
Chebyshev extrema (also used later in the algorithm analysis of \cref{sec:algorithm}).

\begin{lemma}[Signs of the cross terms]\label{lem:cross-sign}
Let $d\ge3$, $s_1\ge1$, and $1\le j,k\le d-1$ with $j\ne k$.  For $|t|\le0.94$,
\begin{equation}\label{eq:cross-product}
(-1)^{j-k}q_k(s_j+t)=\frac{|Q'(s_j)|}{|Q'(s_k)|}\cdot\frac{t}{s_j-s_k}
\prod_{i\ne j,k}\Bigl(1+\frac{t}{s_j-s_i}\Bigr),
\end{equation}
and every factor in the product is strictly positive.  Consequently, for every $c\in\mathcal B$,
$X_{kj}(c)$ either vanishes or has the sign of $s_j-s_k$.
\end{lemma}

\begin{proof}
Factoring $q_k$ through its roots $s_i$ ($i\ne k$) gives
$q_k(x)=q_k'(s_j)(x-s_j)\prod_{i\ne j,k}\frac{x-s_i}{s_j-s_i}$ with
$q_k'(s_j)=Q'(s_j)/((s_j-s_k)Q'(s_k))$.  Because $Q$ has simple roots $s_1<\cdots<s_{d-1}$,
$Q'(s_j)$ alternates in sign with $j$, so $(-1)^{j-k}Q'(s_j)/Q'(s_k)=|Q'(s_j)/Q'(s_k)|$,
yielding~\eqref{eq:cross-product}.  By \cref{lem:geometry}, $|s_j-s_i|\ge 2L\ge 2>0.94$ for all
interior $i\ne j$, so every factor $1+t/(s_j-s_i)$ is positive on $[-0.94,0.94]$.  Integrating
$u\mapsto(-1)^{j-k}q_k(s_j+u)$ from $0$ to $t\ne 0$ therefore produces a quantity with the sign
of $s_j-s_k$ regardless of the sign of $t$; averaging over $t\in\{c_j^--s_j,c_j^+-s_j\}$
(both in $[-0.94,0.94]$ by \cref{lem:pairs}) proves the claim.
\end{proof}

By \cref{lem:cross-sign}, only cross terms with $j<k$ oppose $X_{kk}$ on the upper face
$c_k=s_k+r_{(k)}$, and only cross terms with $j>k$ oppose $X_{kk}$ on the lower face
$c_k=s_k-r_{(k)}$.  Thus the face conditions~\eqref{eq:faces} hold at index $k$ as soon as
\begin{equation}\label{eq:face-budget}
X_{kk}(c)>\sum_{j<k}|X_{kj}(c)|\quad\text{if } c_k=s_k+r_{(k)},\qquad
-X_{kk}(c)>\sum_{j>k}|X_{kj}(c)|\quad\text{if } c_k=s_k-r_{(k)} .
\end{equation}

\begin{lemma}[End extrema]\label{lem:end-diagonal}
Let $d\ge3$ and $s_1\ge1$.  On the lower face $c_1=s_1-r_1$, the diagonal term satisfies
$X_{11}(c)\le-r_1$; symmetrically, on the upper face $c_{d-1}=s_{d-1}+r_1$,
$X_{d-1,d-1}(c)\ge r_1$.
\end{lemma}

\begin{proof}
For $x<s_2$, every factor $(x-s_i)/(s_1-s_i)=(s_i-x)/(s_i-s_1)$ ($i\ge 2$) of $q_1$ is positive
and strictly decreasing, so $q_1$ is positive and decreasing on $[s_1-0.94,s_1+0.94]$ (which
lies left of $s_2\ge s_1+2$ by \cref{lem:geometry}).  Since $q_1(s_1)=1$, we have
$q_1(s_1+u)\le 1$ for $u\ge 0$ and $q_1(s_1+u)\ge 1$ for $u\le 0$, whence
$\int_0^t q_1(s_1+u)\,du\le t$ for all $|t|\le 0.94$.  Averaging over
$t\in\{c_1^--s_1,c_1^+-s_1\}$ gives $X_{11}(c)\le c_1-s_1=-r_1$.  The bound for $k=d-1$ follows
analogously because $q_{d-1}$ is positive and increasing on $[s_{d-1}-0.94,s_{d-1}+0.94]$.
\end{proof}

Finally, let $U_{d-1}(\cos\theta)=\sin(d\theta)/\sin\theta$ denote the Chebyshev polynomial of
the second kind, and for $1\le j\le d-1$ define
\[
v_j=s_j(N-s_j),\qquad
u_j=\sum_{i\ne j}\frac1{s_j-s_i},\qquad
V_j=\sum_{i\ne j}\frac1{(s_j-s_i)^2},
\]
with sums running over interior indices $1\le i\le d-1$ (note that $v_j=\Gamma_j^2$ in the
notation of \cref{lem:phase}).

\begin{lemma}[Logarithmic derivatives of the interior nodal polynomial]\label{lem:logs}
For every $d\ge 2$ and every interior index $1\le j\le d-1$,
\[
u_j=-\frac{3(N-2s_j)}{4v_j},\qquad
V_j=\frac{d^2-4}{3v_j}-\frac{11}{16}\,\frac{(N-2s_j)^2}{v_j^2}.
\]
\end{lemma}

\begin{proof}
Because $U_{d-1}(\cos\theta)$ vanishes precisely at $\theta_i=i\pi/d$ ($1\le i\le d-1$) and
$1-2s_i/N=\cos\theta_i$, the polynomial $Q(x)=\prod_{i=1}^{d-1}(x-s_i)$ is a constant multiple
of $U_{d-1}(1-2x/N)$.  Under $t=1-2x/N$ and $v(x)=x(N-x)$, the differential equation
$(1-t^2)y''-3ty'+(d^2-1)y=0$ for $y=U_{d-1}(t)$~\cite{Riv90} transforms into
\[
vQ''+\tfrac32(N-2x)Q'+(d^2-1)Q=0,
\]
and differentiating once more yields $vQ'''+\frac52(N-2x)Q''+(d^2-4)Q'=0$.  Writing
$Q(x)=(x-s_j)Q_j(x)$, we have $Q'(s_j)=Q_j(s_j)$, $Q''(s_j)=2Q_j'(s_j)$,
$Q'''(s_j)=3Q_j''(s_j)$, while $u_j=(Q_j'/Q_j)(s_j)$ and
$V_j=(Q_j'/Q_j)^2(s_j)-(Q_j''/Q_j)(s_j)$.  Evaluating the two differential equations at $x=s_j$
gives $u_j=Q''(s_j)/(2Q'(s_j))=-3(N-2s_j)/(4v_j)$ and
$Q'''(s_j)/Q'(s_j)=-(5(N-2s_j)u_j+d^2-4)/v_j$, so
$V_j=u_j^2+(5(N-2s_j)u_j+d^2-4)/(3v_j)$, which simplifies to the claimed expression.
\end{proof}

\section{Face signs in degrees seven and higher}\label{sec:high}

We now verify the face inequalities~\eqref{eq:face-budget} uniformly for all $d\ge 7$ and
$s_1\ge 1$ (\cref{prop:faces-high}).  The proof proceeds in four short steps: reflection
reduces to $1\le k\le d/2$; \cref{lem:geometry-bounds} converts \cref{lem:logs} into uniform
bounds depending only on $m_j=\min(j,d-j)$; \cref{lem:cross-bound,lem:diag-bound,lem:constants}
bound the individual cross and diagonal integrals; and \cref{lem:one-sided} sums the cross-term
weights to the left and right of $k$.  Throughout this section, $d\ge 7$, $L=s_1\ge 1$,
$\theta_j=j\pi/d$, and $g_j=\min_{1\le i\le d-1,\,i\ne j}|s_j-s_i|$.

\paragraph{Reflection symmetry.}
The reflection $x\mapsto N-x$ maps $s_i$ to $s_{d-i}$ and satisfies $q_{d-k}(N-x)=q_k(x)$.
For $c\in\mathcal B$, reflecting the centers via $c'_j=N-c_{d-j}$ gives $w'_j=w_{d-j}$ (since
$N\in\Z$) and reflected pair endpoints $N-c_{d-j}^+,N-c_{d-j}^-$.  Changing variables
$x\mapsto N-x$ in $\int_{s_j}^{N-y}q_{d-k}(x)\,dx=-\int_{s_{d-j}}^y q_k(x)\,dx$ and noting
$(-1)^{j-(d-k)}=(-1)^{(d-j)-k}$ gives $X_{d-k,j}(c')=-X_{k,d-j}(c)$ and hence
$F_{d-k}(c')=-F_k(c)$.  Because $r_{(d-k)}=r_{(k)}$, reflection exchanges the upper and lower
face conditions at $k$ and $d-k$, so it suffices to verify~\eqref{eq:face-budget} for
$1\le k\le d/2$ (where $m_k=k$).

\begin{lemma}[Geometry bounds]\label{lem:geometry-bounds}
For every interior index $1\le j\le d-1$, with $m=m_j$,
\[
|u_j|\le\frac{3}{4Lm^2}\le\bar u_m:=\frac{3}{4m^2},\qquad g_j\ge G_m,\qquad V_j\le S_m,
\]
where $G_1=G_2=2.79$, $G_m=6m/5$ for $m\ge3$, $S_1=\bar u_1/G_1$, $S_2=(2/G_2+\bar u_2)/G_2$,
and $S_m=2.03/m^2$ for $m\ge3$.
\end{lemma}

\begin{proof}
By reflection assume $j=m\le d/2$, so $\theta_m\in(0,\pi/2]$, $N-2s_m=N\cos\theta_m$,
$v_m=\frac{N^2}4\sin^2\theta_m$, and $1/N=\sin^2 h/L\le h^2/L$.

\emph{Bound on $u_j$.}  On $[0,\pi/2]$ we have $\sin^2 x\ge x^2\cos x$ (squaring
$x(1+\cos x)\le 2\sin x$, i.e., $x/2\le\tan(x/2)$, and using $4\cos x\le(1+\cos x)^2$).
\Cref{lem:logs} gives
$|u_m|=3\cos\theta_m/(N\sin^2\theta_m)\le 3/(N\theta_m^2)=3d^2/(\pi^2 m^2 N)\le 3/(4Lm^2)$.

\emph{Bound on $g_j$.}  For $m\in\{1,2\}$, \cref{lem:geometry} gives
$g_j\ge L(1+2\cos(\pi/d))\ge 1+2\cos(\pi/7)>2.79$.  For $3\le m\le d/2$, the shorter adjacent
gap is $s_m-s_{m-1}=L\sin((2m-1)h)/\sin h$.  The ratio $\sin((2m-1)h)/\sin h$ decreases in $h$
(its logarithmic derivative is $h^{-1}(\psi((2m-1)h)-\psi(h))\le 0$ since $\psi(x)=x\cot x$
decreases), so at $h\le\pi/(4m)$ it is at least $\cot(\pi/(4m))$.  Moreover
$\cot(\pi/(4m))/m=\frac4\pi\psi(\pi/(4m))$ increases with $m$, so for $m\ge 3$ it is at least
$\cot(\pi/12)/3=(2+\sqrt 3)/3>6/5$.

\emph{Bound on $V_j$.}  For $m\ge 3$, \cref{lem:logs} and $\sin\theta_m\ge 2m/d$ give
$V_m\le d^2/(3v_m)\le d^4/(3m^2 N^2)\le\pi^4/(48L^2 m^2)<2.03/m^2$.  For $m\in\{1,2\}$,
$V_j\le g_j^{-1}\sum_{i\ne j}|s_j-s_i|^{-1}$: at $j=1$ all interior $s_i$ lie to the right so
the sum equals $|u_1|$, while at $j=2$ only $s_1$ lies to the left so the sum equals
$\frac{2}{s_2-s_1}-u_2\le 2/G_2+\bar u_2$.
\end{proof}

\begin{lemma}[Cross-term estimate]\label{lem:cross-bound}
For $j\ne k$, set $W_{kj}=v_k/(v_j|s_k-s_j|)$ and $m=m_j$.  With $\omega_1=\bar u_1$,
$\omega_m=\bar u_m+1/G_m$ for $m\ge 2$, and
\[
J_\omega(x)=\int_0^x te^{\omega t}\,dt=\frac{e^{\omega x}(\omega x-1)+1}{\omega^2},\qquad
M_m=\tfrac12\bigl(J_{\omega_m}(\tfrac12+r_m)+J_{\omega_m}(\tfrac12-r_m)\bigr),
\]
we have $|X_{kj}(c)|\le W_{kj}M_m$ for every $c\in\mathcal B$.
\end{lemma}

\begin{proof}
Differentiating $U_{d-1}(\cos\theta)=\sin(d\theta)/\sin\theta$ at $\theta_j$ gives
$U_{d-1}'(\cos\theta_j)=-d(-1)^j/\sin^2\theta_j$, whence
$|Q'(s_j)|/|Q'(s_k)|=\sin^2\theta_k/\sin^2\theta_j=v_k/v_j$.  By~\eqref{eq:cross-product} and
$1+x\le e^x$,
\[
|q_k(s_j+t)|=W_{kj}|t|\prod_{i\ne j,k}\Bigl(1+\frac{t}{s_j-s_i}\Bigr)
\;\le\; W_{kj}|t|\exp\Bigl(t\Bigl(u_j-\frac{1}{s_j-s_k}\Bigr)\Bigr).
\]
For $m\ge 2$, $|u_j-1/(s_j-s_k)|\le\bar u_m+1/g_j\le\omega_m$; for $m=1$, all terms of $u_j$
share the same sign, so omitting one cannot increase $|u_j|$ and $|u_j-1/(s_j-s_k)|\le\bar
u_1=\omega_1$.  Thus $\bigl|\int_0^t q_k(s_j+x)\,dx\bigr|\le W_{kj}J_{\omega_m}(|t|)$.  Since
$t\mapsto J_{\omega_m}(|t|)$ is even and convex, $\frac12(J_{\omega_m}(|b-w|)+J_{\omega_m}(|b+w|))$
is even and convex in $b$ and in $w$, attaining its maximum on $|b|\le r_m$, $0\le w\le\frac12$
at $(b,w)=(r_m,\frac12)$, which equals $M_m$.
\end{proof}

\begin{lemma}[Diagonal-term estimate]\label{lem:diag-bound}
Let $m=m_k$, $r=r_m$, $R=\frac12+r$, and $C_m=(e^{R\bar u_m}-1)/R$.  On either face
$c_k=s_k\pm r$, we have $|X_{kk}(c)-(c_k-s_k)|\le r-\beta_m$, where
\[
\beta_m=r-\frac{C_m}{2}\Bigl(r^2+\frac14\Bigr)
-\frac{S_m\bigl((\frac12+r)^3+(\frac12-r)^3\bigr)}{12(1-R/G_m)} .
\]
\end{lemma}

\begin{proof}
For $|t|\le R$, write $q_k(s_k+t)=\prod_{i\ne k}(1+x_i)$ with $x_i=t/(s_k-s_i)$, so
$\sum_i x_i=u_k t$, $\sum_i x_i^2=V_k t^2\le S_m t^2$, and $|x_i|\le R/G_m<1$.  Using
$x-\frac{x^2}{2(1-|x|)}\le\log(1+x)\le x$ gives
\[
\exp\Bigl(u_kt-\frac{S_mt^2}{2(1-R/G_m)}\Bigr)\;\le\; q_k(s_k+t)\;\le\; e^{u_kt}.
\]
Convexity on $[0,R]$ gives $e^{u_k t}-1\le e^{\bar u_m|t|}-1\le C_m|t|$, while $e^y\ge 1+y$ and
$\bar u_m\le C_m$ give $q_k(s_k+t)-1\ge -C_m|t|-S_m t^2/(2(1-R/G_m))$.  Integrating from $0$
to $t$ gives $\bigl|\int_0^t(q_k(s_k+x)-1)\,dx\bigr|\le\frac{C_m}{2}t^2+\frac{S_m|t|^3}{6(1-R/G_m)}$.
Averaging over $t=(c_k-s_k)\pm w_k$ with $|c_k-s_k|=r$ and $w_k\in[0,\frac12]$ (where the means
of $t$, $t^2$, and $|t|^3$ are $c_k-s_k$, $r^2+w_k^2\le r^2+\frac14$, and at most
$\frac12((\frac12+r)^3+(\frac12-r)^3)$) yields $|X_{kk}(c)-(c_k-s_k)|\le r-\beta_m$.
\end{proof}

\begin{lemma}[Numerical constants]\label{lem:constants}
The quantities in \cref{lem:cross-bound,lem:diag-bound} satisfy:
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
$m$ & $1$ & $2$ & $3$ & $m\ge 4$ \\
\midrule
$r_m$ & $0.17$ & $0.32$ & $0.41$ & $0.44$ \\
$M_m\le$ & $0.191$ & $0.237$ & $0.261$ & $0.261$ \\
$\beta_m\ge$ & $0.024$ & $0.262$ & $0.372$ & $0.418$ \\
\bottomrule
\end{tabular}
\end{center}
\end{lemma}

\begin{proof}
For $m\ge 4$, $r_m=0.44$ is constant while $\bar u_m$, $1/G_m$, and $S_m$ decrease in $m$, so
$M_m$ decreases and $\beta_m$ increases, making $m=4$ the worst case.  The four columns
$m=1,2,3,4$ are verified in exact rational arithmetic (bounding $e^z\le\sum_{\ell=0}^8
z^\ell/\ell!+\frac{10}{9}z^9/9!$ on $[0,1]$) by the script
\texttt{face\_signs\_high\_degree.py} in the companion GitHub repository.
\end{proof}

\begin{lemma}[One-sided cross-term sums]\label{lem:one-sided}
For every $1\le k\le d/2$,
\[
\sum_{j>k}W_{kj}M_{m_j}\le
\begin{cases}0.156&k=1,\\0.260&k=2,\\0.358&k=3,\\0.411&k\ge4,\end{cases}
\qquad\text{and}\qquad
\sum_{j<k}W_{kj}M_{m_j}\le
\begin{cases}0&k=1,\\0.255&k=2,\\0.363&k=3,\\0.414&k\ge4.\end{cases}
\]
\end{lemma}

\begin{proof}
Set $p=s_k/N=\sin^2(kh)$.  For $j>k$, partial fractions in $s_j$ decompose $W_{kj}$ as
\begin{equation}\label{eq:partial}
W_{kj}=\frac1{s_j-s_k}-\frac{1-p}{s_j}+\frac p{N-s_j}.
\end{equation}

\emph{Right sums ($j>k$).}  Writing $s_j-s_k=N\sin((j-k)h)\sin((j+k)h)$ with $i=j-k\ge 1$, we
have $2+i\le 2k+i\le 2d-2-i$, so $\sin((2k+i)h)\ge\sin((2+i)h)$ and hence
$\sum_{j>k}(s_j-s_k)^{-1}\le\sum_{j\ge 2}(s_j-s_1)^{-1}=-u_1\le\frac{3}{4L}$ by
\cref{lem:geometry-bounds}.  Next,
$\sum_{j=1}^{d-1}(N-s_j)^{-1}=\sum_{j=1}^{d-1}s_j^{-1}=-Q'(0)/Q(0)=2(d^2-1)/(3N)\le\pi^2/(6L)$
by evaluating the differential equation of \cref{lem:logs} at $x=0$.  Retaining the negative
middle term of~\eqref{eq:partial} only at $j=k+1$ (where $s_{k+1}\le L(k+1)^2$) and using
$M_m\le 0.261$ and $L\ge 1$ gives
\[
\sum_{j>k}W_{kj}M_{m_j}\le0.261\Bigl(\frac34+\frac{\pi^2}6p-\frac{1-p}{(k+1)^2}\Bigr).
\]
Since $d\ge 7$, for $k=1,2,3$ we have $p\le 0.051,\,0.202,\,0.4$ (using $\sin x\le x$ for
$k=1,2$, and $\sin^2(3\pi/14)=(1-\sin(\pi/14))/2<0.4$ via
$\sin(\pi/14)\ge\pi/14-(\pi/14)^3/6>0.2$ for $k=3$); for $k\ge 4$ we drop the negative term and
use $p\le\frac12$.

\emph{Left sums ($j<k$).}  For $j<k$ the signs in~\eqref{eq:partial} reverse; dropping
$-p/(N-s_j)$ and using $L\ge 1$ leaves
\[
W_{kj}\le\frac1{j^2}+\frac{\pi/2}{k^2-j^2}.
\]
Indeed, $(1-p)/s_j\le 1/(Lj^2)$ follows from $\sin(jh)\ge jh\cos(jh)$, $\cos(jh)\ge\cos(kh)$,
and $\sin h\le h$, while with $\psi_1(x)=x/\sin x$,
\[
\frac1{s_k-s_j}\le\frac{\psi_1((k-j)h)\,\psi_1((k+j)h)}{L(k^2-j^2)}
\le\frac{\psi_1(2kh)}{L(k^2-j^2)}\le\frac{\pi/2}{L(k^2-j^2)},
\]
since $\psi_1(a)\psi_1(b)\le\psi_1(a+b)$ for $a,b>0$ with $a+b\le\pi/2$ (equivalent to
$ab(\cot a+\cot b)\le a+b$, which holds by $x\cot x\le 1$).  For $k=2$, the exact weight
$W_{21}=4x^2/(L(1+2x))\le 4/3$ ($x=\cos(\pi/d)$) gives $\frac43\cdot 0.191<0.255$.  For $k=3$,
\cref{lem:constants} gives $(1+\frac\mu 8)0.191+(\frac14+\frac\mu 5)0.237<0.363$ ($\mu=\pi/2$).
For $k\ge 4$, writing $H_t=\sum_{i=1}^t 1/i$,
\[
\sum_{j<k}\Bigl(\frac1{j^2}+\frac\mu{k^2-j^2}\Bigr)\le\frac{\pi^2}6-\frac1k
+\mu\frac{H_{2k-1}-1/k}{2k},
\]
which evaluates to $1.8550\ldots$ at $k=4$, $1.8579\ldots$ at $k=5$, and for $k\ge 6$ is at
most $\frac{\pi^2}{6}+\frac{\mu H_{11}/2-1}{6}<1.875$ (as $(H_{2k-1}-2/\mu)/k$ decreases for
$k\ge 6$).  Accounting for the smaller multipliers $M_1\le 0.191$ and $M_2\le 0.237$ at
$j=1,2$ saves at least $0.070+0.024/4$, giving
$0.261\cdot 1.875-0.070-0.024/4<0.414$ (checked in exact arithmetic by
\texttt{face\_signs\_high\_degree.py}).
\end{proof}

\begin{proposition}[Face signs for $d\ge7$]\label{prop:faces-high}
If $d\ge7$ and $s_1\ge1$, the face conditions~\eqref{eq:faces} hold.
\end{proposition}

\begin{proof}
By reflection assume $1\le k\le d/2$.  By \cref{lem:diag-bound,lem:end-diagonal}, $X_{kk}\ge
\beta_k$ on the upper face and $-X_{kk}\ge\beta_k$ (improved to $r_1=0.170$ at $k=1$) on the
lower face, while \cref{lem:cross-bound,lem:one-sided} bound the opposing cross sums
in~\eqref{eq:face-budget}:
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
& \multicolumn{2}{c}{Upper face $c_k=s_k+r_k$} & \multicolumn{2}{c}{Lower face $c_k=s_k-r_k$} \\
\cmidrule(lr){2-3}\cmidrule(l){4-5}
$k$ & $X_{kk}\ge$ & $\sum_{j<k}|X_{kj}|\le$ & $-X_{kk}\ge$ & $\sum_{j>k}|X_{kj}|\le$ \\
\midrule
$1$ & $0.024$ & $0$ & $0.170$ & $0.156$ \\
$2$ & $0.262$ & $0.255$ & $0.262$ & $0.260$ \\
$3$ & $0.372$ & $0.363$ & $0.372$ & $0.358$ \\
$k\ge 4$ & $0.418$ & $0.414$ & $0.418$ & $0.411$ \\
\bottomrule
\end{tabular}
\end{center}
Every diagonal lower bound strictly exceeds its opposing cross-term upper bound.
\end{proof}

\section{Face signs in degrees three to six and proof of \texorpdfstring{\cref{thm:main}}{Theorem 1}}\label{sec:low}

Only the uniform numerical constants in \cref{sec:high} (such as $1+2\cos(\pi/d)>2.79$ and
$s_k/N\le\sin^2(k\pi/14)$) used the hypothesis $d\ge 7$; the integral bounds of
\cref{lem:cross-bound,lem:diag-bound} apply verbatim for every $d\ge 3$.  For $d\in\{3,4,5,6\}$,
we simply evaluate the exact cosine expressions from \cref{lem:logs} at the worst-case
separation $s_1=1$ and check the resulting finite table of margins in exact arithmetic, after
which we complete the proof of \cref{thm:main}.

Write $\zeta_j=\cos(j\pi/d)$ and $e=1-\zeta_1=2s_1/N$, so that $s_1\ge 1$ reads $1/N\le e/2$.
Using the degree-$4$ polynomial upper bound $\exp(z)\le E(z):=1+z+\frac{z^2}{2}+\frac{z^3}{6}
+\frac{5z^4}{96}$ valid on $[0,1]$ (since $\sum_{\ell\ge 4}z^\ell/\ell!\le(\exp(1)-\frac83)z^4
<\frac{5}{96}z^4$), define
\[
P_\omega(x)=\int_0^x tE(\omega t)\,dt,\qquad
M(\omega,r)=\tfrac12\bigl(P_\omega(\tfrac12+r)+P_\omega(\tfrac12-r)\bigr),
\]
and, with $R=\frac12+r$,
\[
\Delta(U,S,r)=\frac{E(RU)-1}{2R}\Bigl(r^2+\frac14\Bigr)
+\frac{S\bigl((\frac12+r)^3+(\frac12-r)^3\bigr)}{12(1-R/2)} .
\]

\begin{lemma}[General pair estimates]\label{lem:general}
Let $d\ge3$, $s_1\ge1$, and $c\in\mathcal B$.  If $j\ne k$, $W\ge W_{kj}$,
$\omega\ge|u_j-1/(s_j-s_k)|$, and $\omega(\frac12+r_{(j)})\le1$, then
$|X_{kj}(c)|\le W\,M(\omega,r_{(j)})$.  If $U\ge|u_k|$, $S\ge V_k$, and
$(\frac12+r_{(k)})U\le1$, then on either face $c_k=s_k\pm r_{(k)}$,
$|X_{kk}(c)-(c_k-s_k)|\le\Delta(U,S,r_{(k)})$.
\end{lemma}

\begin{proof}
The proofs of \cref{lem:cross-bound,lem:diag-bound} go through unchanged with $E$ in place of
$\exp$, $(W,\omega,U,S)$ in place of $(W_{kj},\omega_m,\bar u_m,S_m)$, and the universal
interior gap $|s_j-s_i|\ge 2$ of \cref{lem:geometry} in place of $G_m$.
\end{proof}

\begin{lemma}[Cosine closed forms at $s_1\ge 1$]\label{lem:low-closed}
Let $d\ge3$ and $s_1\ge1$.  For interior indices $j\ne k$,
\[
W_{kj}\le\frac{e(1-\zeta_k^2)}{(1-\zeta_j^2)|\zeta_k-\zeta_j|},\qquad
\Bigl|u_j-\frac1{s_j-s_k}\Bigr|\le\frac e2\,\Bigl|\frac{3\zeta_j}{1-\zeta_j^2}+\frac2{\zeta_k-\zeta_j}\Bigr|,
\]
\[
|u_k|\le\frac e2\cdot\frac{3|\zeta_k|}{1-\zeta_k^2},\qquad
V_k\le\frac{e^2\bigl(12(d^2-4)(1-\zeta_k^2)-99\zeta_k^2\bigr)}{36(1-\zeta_k^2)^2} .
\]
\end{lemma}

\begin{proof}
Substituting $v_j=\frac{N^2}{4}(1-\zeta_j^2)$, $N-2s_j=N\zeta_j$, and
$s_j-s_k=\frac N2(\zeta_k-\zeta_j)$ into $W_{kj}$ and \cref{lem:logs} expresses $W_{kj}$,
$u_j$, and $V_k$ as $1/N$ or $1/N^2$ times non-negative functions of the cosines (noting
$V_k\ge 0$); applying $1/N\le e/2$ yields the four bounds.
\end{proof}

\begin{proposition}[Face signs for $3\le d\le6$]\label{prop:faces-low}
If $3\le d\le6$ and $s_1\ge1$, the face conditions~\eqref{eq:faces} hold.
\end{proposition}

\begin{proof}
Let $W^*_{kj},\omega^*_{kj},U^*_k,S^*_k$ be the upper bounds of \cref{lem:low-closed} rounded
up to a multiple of $10^{-4}$ plus $10^{-4}$, and set $\Delta_k=\Delta(U^*_k,S^*_k,r_{(k)})$.
By \cref{lem:cross-sign,lem:end-diagonal,lem:general},~\eqref{eq:face-budget} holds once
$\omega^*_{kj}(\frac12+r_{(j)})\le 1$, $(\frac12+r_{(k)})U^*_k\le 1$, and both face margins
\[
r_{(k)}-\Delta_k^{\mathrm{up}}-\sum_{j<k}W^*_{kj}M(\omega^*_{kj},r_{(j)})>0,\qquad
r_{(k)}-\Delta_k^{\mathrm{lo}}-\sum_{j>k}W^*_{kj}M(\omega^*_{kj},r_{(j)})>0
\]
are strictly positive, where $\Delta_k^{\mathrm{up}}=\Delta_k$ except
$\Delta_{d-1}^{\mathrm{up}}=0$, and $\Delta_k^{\mathrm{lo}}=\Delta_k$ except
$\Delta_1^{\mathrm{lo}}=0$.  For $d=3,4,5,6$, the cosines $\zeta_j$ lie in
$\Q,\Q(\sqrt 2),\Q(\sqrt 5),\Q(\sqrt 3)$ (for $d=3$, $\zeta_1=-\zeta_2=\frac12$ and $e=\frac12$
even allow hand verification: $W_{12},W_{21},|u_k|\le\frac12$, $V_k\le\frac14$, $\omega=0$,
each cross term is at most $\frac18(0.67^2+0.33^2)<0.070$, and
$\Delta(\frac12,\frac14,0.17)<0.094$).  The script
\texttt{face\_signs\_small\_degree.py} in the companion GitHub repository encloses
$\sqrt 2,\sqrt 3,\sqrt 5$ in rational intervals of width $2^{-200}$ and verifies all side
conditions and positive margins in exact rational arithmetic (as does Lean; see
\cref{app:lean}):
\begin{center}
\begin{tabular}{@{}ccrrrrrr@{}}
\toprule
$d$ & $k$ & $r_{(k)}$ & $\Delta_k\le$ & left $\le$ & right $\le$ & upper margin $\ge$ & lower margin $\ge$ \\
\midrule
$3$ & $1$ & $0.17$ & $0.094$ & $0$     & $0.070$ & $0.076$ & $0.100$ \\
$4$ & $1$ & $0.17$ & $0.117$ & $0$     & $0.080$ & $0.053$ & $0.090$ \\
$4$ & $2$ & $0.32$ & $0.028$ & $0.126$ & $0.126$ & $0.167$ & $0.167$ \\
$5$ & $1$ & $0.17$ & $0.127$ & $0$     & $0.066$ & $0.043$ & $0.104$ \\
$5$ & $2$ & $0.32$ & $0.040$ & $0.157$ & $0.138$ & $0.123$ & $0.143$ \\
$6$ & $1$ & $0.17$ & $0.132$ & $0$     & $0.057$ & $0.038$ & $0.113$ \\
$6$ & $2$ & $0.32$ & $0.044$ & $0.176$ & $0.126$ & $0.101$ & $0.151$ \\
$6$ & $3$ & $0.41$ & $0.023$ & $0.176$ & $0.176$ & $0.212$ & $0.212$ \\
\bottomrule
\end{tabular}
\end{center}
Rows with $k>d/2$ are mirror images with upper and lower margins swapped, and are verified by
the script and Lean as well.
\end{proof}

\subsection{Completion of the proof of \texorpdfstring{\cref{thm:main}}{Theorem 1}}\label{sec:proof}

\begin{proof}[Proof of \cref{thm:main}]
We first construct a strictly increasing certifying rounding $P=\{t_0<\cdots<t_d\}$ satisfying
$|t_k-s_k|\le 0.94$:
\begin{itemize}[leftmargin=*,nosep]
\item \emph{$d=1$:} $s_0=0$ and $s_1=N$ are already integers, and $D_{\{0,N\}}(z)=2z/N-1\in[-1,1]$
on $[0,N]$.
\item \emph{$d=2$:} There is a single interior extremum $s_1=N/2\ge 1$ with $Q(x)=x-s_1$ and
$q_1\equiv 1$, so $F_1(c)=\avg_{y\in\{c_1^-,c_1^+\}}(y-s_1)=c_1-s_1=\pm r_1$ on the two faces,
and \cref{prop:reduction} applies.
\item \emph{$3\le d\le 6$ and $d\ge 7$:} Apply \cref{prop:reduction} together with
\cref{prop:faces-low} and \cref{prop:faces-high}, respectively.
\end{itemize}
Because $P$ is certifying, \cref{lem:cert}(a) gives (a) and establishes
$\alpha_d(\OR_n)=2/(1+B_P)$ with $B_P\le B_{P'}$ for every $(d+1)$-subset
$P'\subseteq\{0,\ldots,N\}$---in particular for every strictly increasing rounding $P'$.  Since
$P$ itself is a strictly increasing rounding, $B_P$ attains the minimum over both families, and
\cref{lem:geometry} bounds the number of roundings by $2^{d-1}$, giving (b).
\end{proof}

\section{Computing the optimal polynomial}\label{sec:algorithm}

With the existence of a certifying rounding established (\cref{thm:main}), we now present the
exact greedy algorithm and prove \cref{thm:algorithm}.  Throughout this section we assume
$1\le d\le\sqrt{n-1}$ (so $N=n-1\ge d^2$ and $s_1\ge N/d^2\ge 1$), and write
$s_k=N\sin^2(k\pi/(2d))$ and $\sigma_k=(-1)^{d+k}$.

\subsection{Barycentric scores, rank-one updates, and the algorithm}

Recall from \cref{sec:overview-algorithm} that for a current set of nodes
$P=\{t_0<\cdots<t_d\}$ and an index $k$ whose extremum $s_k\notin\Z$ has alternative rounding
$u_k\in\{\lfloor s_k\rfloor,\lceil s_k\rceil\}\setminus\{t_k\}$, we want to measure how far
$D_P$ overshoots $\sigma_k$ at $u_k$, weighted by $\omega_k=1/\prod_{i\ne k}|u_k-t_i|$:
\begin{equation}\label{eq:round-residual}
b_k \;=\; \omega_k\bigl(\sigma_k D_P(u_k)-1\bigr).
\end{equation}
Let us express $b_k$ and its update under a single-node flip directly in terms of the node
weights $w_j=1/\prod_{i\ne j}|t_j-t_i|$.  Both roundings $t_k,u_k$ of $s_k$ lie strictly on the
same side of every other node $t_i$ ($i\ne k$): for $d\le 2$ there is at most one interior
node, while for $d\ge 3$ the minimum gap between extrema is $s_1\ge d^2\sin^2(\pi/(2d))\ge
9\sin^2(\pi/6)=9/4$ (see \cref{lem:round-interaction} below).  Consequently
$\prod_{i\ne k}(u_k-t_i)$ has sign $(-1)^{d-k}=\sigma_k$, and cancelling common factors in the
$j$th Lagrange basis polynomial $\ell_j$ on $P$ gives
\[
\omega_k\sigma_k\ell_j(u_k)=\sigma_j w_j\frac{u_k-t_k}{u_k-t_j}.
\]
Expanding $\sigma_k D_P(u_k)-1=\sum_{j=0}^d(\sigma_k\sigma_j-1)\ell_j(u_k)$ (using $\sum_j\ell_j\equiv 1$), the terms with $j-k$ even vanish and those with $j-k$ odd have $\sigma_k\sigma_j-1=-2$ and $\sigma_k\sigma_j=-1$, yielding the barycentric score formula~\eqref{eq:round-score} below.  Furthermore, replacing $t_p$ by $u_p$ changes the interpolant by a multiple of $\prod_{i\ne p}(z-t_i)$; matching the value $\sigma_p$ at $u_p$ via~\eqref{eq:round-residual} gives
\[
D_{P'}(z)=D_P(z)-b_p\prod_{i\ne p}(z-t_i),
\]
while for $k\ne p$ the new weight at $u_k$ becomes $\omega'_k=\omega_k(u_k-t_p)/(u_k-u_p)$.  Substituting both into~\eqref{eq:round-residual} updates each remaining score $b_k$ in $O(1)$ operations.  This yields the complete procedure:

\begin{enumerate}[leftmargin=*,itemsep=4pt]
\item \textbf{Initialize:} Set $t_k=\round{s_k}$ (rounding half-integers up) for $0\le k\le d$.
Let $I=\{k\in\{1,\ldots,d-1\}:s_k\notin\Z\}$, and for each $k\in I$ let $u_k$ be the other
element of $\{\lfloor s_k\rfloor,\lceil s_k\rceil\}$.  Keep $t_0=0$, $t_d=N$, and any integral
interior extrema fixed.
\item \textbf{Initial scores:} Compute the node weights and overshoot scores
\begin{equation}\label{eq:round-score}
w_j=\frac{1}{\prod_{i\ne j}|t_j-t_i|}\quad(0\le j\le d),\qquad
b_k=2(u_k-t_k)\sum_{\substack{0\le j\le d\\ j-k\ \mathrm{odd}}}\frac{w_j}{u_k-t_j}
\quad(k\in I).
\end{equation}
\item \textbf{Forced flips:} If $I$ is empty or $b_k\le 0$ for all $k\in I$, stop.  Otherwise
choose $p\in I$ maximizing $b_p$ (breaking ties by smallest index), remove $p$ from $I$, and
with $t_p$ still denoting the old node at $p$, update every remaining $k\in I$ by
\begin{equation}\label{eq:round-update}
b_k\ \longleftarrow\
\frac{(u_k-t_p)b_k-(u_k-t_k)b_p}{u_k-u_p}.
\end{equation}
Then set $t_p\leftarrow u_p$ and repeat Step~3.
\end{enumerate}

Upon termination, recompute $w_j=1/\prod_{i\ne j}|t_j-t_i|$ on the final set
$P=\{t_0,\ldots,t_d\}$, so that $D_P(t_j)=\sigma_j$ is given by
\begin{equation}\label{eq:algorithm-output}
D_P(z)=\sum_{j=0}^d w_j\prod_{i\ne j}(z-t_i),\qquad
\eps_P=\frac{2}{1+D_P(n)},\qquad g_P(z)=\eps_P D_P(z)-1 ,
\end{equation}
and return $g_P$ and $\eps_P$.

\begin{remark}[Worked example: two forced flips at $(n,d)=(90,5)$]\label{rem:counterexample}
At $n=90$ and $d=5$ ($N=89$), we have $s_1=8.4987\ldots$ and $s_4=89-s_1=80.5012\ldots$, so
nearest rounding initializes $P=(0,8,31,58,81,89)$ with alternatives $u_1=9$ and $u_4=80$.
Indices $1$ and $4$ tie for the largest positive initial score,
$b_1=b_4=1/247\,113\,446\,976$.  Step~3 first flips $t_1:8\to 9$; the rank-one
update~\eqref{eq:round-update} increases $b_4$ to $1/240\,343\,215\,552>0$, so the second
iteration flips $t_4:81\to 80$.  Both remaining scores ($k=2,3$) are now negative, so the
algorithm stops at the certifying rounding $(0,9,31,58,80,89)$.  In $y=2z-89$, the unique
optimal univariate polynomial and exact error are
\[
g_*(z)=\frac{y(5y^4-49\,498y^2+97\,931\,189)}{2\,277\,352\,800}-1,
\qquad \alpha_5(\OR_{90})=\frac{2\,015\,761}{2\,635\,825}.
\]
\end{remark}

\subsection{Proof that every change is forced}

\begin{lemma}\label{lem:round-interaction}
At every iteration of the algorithm and for every $k\in I$, both one-sided reciprocal sums
$\sum_{j\in I,\,j<k}|u_k-t_j|^{-1}$ and $\sum_{j\in I,\,j>k}|u_k-t_j|^{-1}$ are strictly less
than $1/2$.
\end{lemma}

\begin{proof}
For $d\le 2$, $|I|\le 1$ and both sums are empty.  For $d\ge 3$, put $h=\pi/(2d)$ and
$L=s_1=N\sin^2 h$.  Because $\sin h/h$ decreases on $(0,\pi/2]$ and $N\ge d^2$, we have
$L\ge d^2\sin^2 h\ge 9\sin^2(\pi/6)=9/4$.  For $k,i\ge 1$ with $k+i\le d-1$, we have
$2+i\le 2k+i\le 2d-2-i$, so the sine product formula gives
\[
s_{k+i}-s_k=N\sin(ih)\sin((2k+i)h)\;\ge\; N\sin(ih)\sin((2+i)h)=s_{1+i}-s_1.
\]
Thus the sum of $(s_j-s_k)^{-1}$ over interior $j>k$ is at most the corresponding sum at $k=1$,
which by \cref{lem:logs} equals
\[
\sum_{j=2}^{d-1}\frac1{s_j-L}
=-u_1
=\frac{3(N-2L)}{4L(N-L)}<\frac{3}{4L},
\]
and reflection $s_j\mapsto N-s_{d-j}$ gives the same bound for $1\le j<k$.  For $j,k\in I$ with
$j\ne k$, $t_j$ is still at its initial nearest rounding ($|t_j-s_j|\le\frac12$) while
$|u_k-s_k|<1$, and $|s_k-s_j|\ge 2L$ by \cref{lem:geometry}; hence
\[
|u_k-t_j|\;\ge\;|s_k-s_j|-\tfrac32
\;\ge\;\Bigl(1-\frac{3}{4L}\Bigr)|s_k-s_j|.
\]
Dividing by $1-\frac{3}{4L}$ shows that each one-sided sum is strictly less than
$\frac{3/4L}{1-3/4L}=\frac{3}{4L-3}\le\frac{3}{9-3}=\frac12$.
\end{proof}

We can now prove correctness in \cref{thm:algorithm}.  Since $s_1\ge N/d^2\ge 1$,
\cref{thm:main} guarantees a certifying rounding, whose unique normalized interpolant we denote
by $D_*=(g_*+1)/\alpha_d(\OR_n)$.  Because $|D_*(z)|\le 1$ on $\{0,\ldots,N\}$ and $D_*$ equals
$\sigma_k$ on a rounding of $s_0,\ldots,s_d$, at least one of the two roundings of each $s_k$
satisfies $D_*(z)=\sigma_k$.

Maintain the invariant that every node outside $I$ (initially $t_0,t_d$ and any integral $s_k$,
and subsequently every flipped node) satisfies $D_*(t_j)=\sigma_j$.  With $w_j$ on the current
set $P$, set
\[
E_j=w_j\bigl(1-\sigma_j D_*(t_j)\bigr)\ge 0,\qquad M=\max_{0\le j\le d} E_j.
\]
By the invariant, $E_j=0$ for all $j\notin I$.  Whenever $E_k>0$ ($k\in I$), $t_k$ fails to
attain $\sigma_k$ under $D_*$, so the other rounding $u_k$ must satisfy $D_*(u_k)=\sigma_k$.
Lagrange interpolation of $D_P-D_*=\sum_{j\in I}\sigma_j(1-\sigma_j D_*(t_j))\ell_j$ evaluated
at $u_k$, combined with~\eqref{eq:round-residual} and
$\omega_k\sigma_k\ell_j(u_k)=\sigma_j w_j(u_k-t_k)/(u_k-t_j)$, gives
\begin{equation}\label{eq:round-deficit}
b_k=\omega_k\bigl(\sigma_k D_*(u_k)-1\bigr)+E_k+
(u_k-t_k)\sum_{\substack{j\in I\\ j\ne k}}\frac{E_j}{u_k-t_j}.
\end{equation}
Suppose $M>0$.  Because $|u_k-t_k|=1$, every $E_j\in[0,M]$, and the terms $E_j/(u_k-t_j)$ are
positive for $j<k$ and negative for $j>k$, \cref{lem:round-interaction} implies that the sum in
the last term of~\eqref{eq:round-deficit} lies strictly between $-M/2$ and $+M/2$.
Consequently:
\begin{itemize}[leftmargin=*,nosep]
\item If $E_k=M>0$, then $D_*(u_k)=\sigma_k$, so the first term of~\eqref{eq:round-deficit} is
$0$ and $b_k>M-M/2=M/2>0$.
\item If $E_k=0$, then $|D_*(u_k)|\le 1$ makes the first term $\le 0$, so $b_k<0+M/2=M/2$.
\end{itemize}
Thus $\max_{k\in I}b_k>M/2>0$, and \emph{every} maximizer $p\in I$ must satisfy $E_p>0$, which
forces $D_*(u_p)=\sigma_p$ (and shows that $t_p$ cannot occur in any certifying rounding).
Flipping $t_p\to u_p$ and removing $p$ from $I$ therefore preserves the invariant.  Conversely,
when $M=0$ we have $D_P=D_*$ on $P$ (hence everywhere), and $|D_*(u_k)|\le 1$ gives $b_k\le 0$
for all $k\in I$ by~\eqref{eq:round-residual}, validating the stopping rule.  Since $|I|\le
d-1$ initially and shrinks by $1$ per flip, the algorithm terminates in at most $d-1$ changes
with $D_P=D_*$, yielding $g_*$ and $\alpha_d(\OR_n)$ via~\eqref{eq:algorithm-output}.

\subsection{Exact initialization via Chebyshev sign changes and bit complexity}

Given the initial roundings, computing $w_j$ and $b_k$ in~\eqref{eq:round-score} uses $O(d^2)$
rational operations, each of the at most $d-1$ iterations uses $O(d)$ operations, and expanding
$D_P$ in powers of $z$ via Newton interpolation uses $O(d^2)$ operations.

To determine the initial roundings from $(n,d)$ alone in exact arithmetic---without
floating-point evaluation of $\sin^2(k\pi/(2d))$, which could require root-separation bounds
when $s_k$ falls extremely close to a half-integer---we binary-search on $m\in\{0,\ldots,2N\}$
to locate each interior extremum $s_k$ relative to the half-integer grid $m/2$.  Put
$x=1-m/N=\cos\theta$ ($\theta\in(0,\pi)$ for $0<m<2N$).  Because
$U_r(\cos\theta)=\sin((r+1)\theta)/\sin\theta$~\cite{Riv90}, each multiple $j\pi$ strictly
between $\theta$ and $d\theta$ produces one sign change in the sequence
$\sin\theta,\sin(2\theta),\ldots,\sin(d\theta)$, and these indices $1\le j\le d-1$ are
precisely the interior extrema with $s_j<m/2$.  Thus the number of interior extrema strictly
below $m/2$ equals the number of sign changes (ignoring zeros) along
$U_0(x),U_1(x),\ldots,U_{d-1}(x)$, while $U_{d-1}(x)=0$ detects the exact coincidence
$s_j=m/2$ (identifying both integral extrema and exact half-integer ties).  Clearing
denominators via $C_r=N^r U_r(1-m/N)$ turns each comparison into $O(d)$ integer operations
using the three-term recurrence
\[
C_{-1}=0,\quad C_0=1,\qquad C_{r+1}=2(N-m)C_r-N^2 C_{r-1}.
\]
Running binary search for $k=1,\ldots,d-1$ takes $O(d^2\log(n+1))$ integer operations.

Finally, all intermediate integers and reduced rationals have bit length polynomial in $d$ and
$\log(n+1)$: $|U_r(x)|\le r+1$ gives $|C_r|\le(r+1)N^r$; on any node set $P$,
$\prod_{i<j}(t_j-t_i)$ clears the denominators of every $w_j$ (and of all Newton divided
differences on subsets of $P$), and multiplying further by $\prod_{j\ne k}|u_k-t_j|$ clears the
denominator of $b_k$ in~\eqref{eq:round-score} (including after each update~\eqref{eq:round-update},
which equals the score of the updated node set), bounding every reduced score and output
coefficient by $O(d^2\log(n+1))$ bits.  This completes the proof of \cref{thm:algorithm}.  The
script \texttt{optimal\_or.py} in the companion GitHub repository implements the full exact
procedure.

\section{Explicit error bounds}\label{sec:bounds}

This section proves \cref{thm:explicit} together with the general second-order lower
bound~\eqref{eq:sharp-intro} and its consequences for asymptotics, quantum query complexity,
and Boolean-hypercube dual witnesses.  Throughout, $\round{y}$ denotes the integer nearest to
$y$ (rounding half-integers up), $\hat P=\{\hat t_0,\ldots,\hat t_d\}$ with
$\hat t_k=\round{s_k}$ is the \emph{nearest rounding}, and $\hat D=D_{\hat P}$,
$\hat B=B_{\hat P}$.

\subsection{The Chebyshev upper bound and first-order rounding}

\begin{theorem}[Linial and Nisan~{\cite[Lemma~7]{LN90}}]\label{thm:upper}
For all $n\ge2$ and $d\ge0$, $\alpha_d(\OR_n)\le\dfrac{2}{1+a}$.
\end{theorem}

\begin{proof}
Set $\eps=2/(1+a)$ and $g_T=\eps T-1$.  On $[0,N]$ we have $|g_T(z)-f(z)|=\eps|T(z)|\le\eps$,
and at $z=n$ we have $g_T(n)=\eps a-1=1-\eps$, so $|f(n)-g_T(n)|=\eps$ as well.
\end{proof}

\begin{lemma}\label{lem:distinct}
If $d^2<n-1$, then $0=\hat t_0<\hat t_1<\cdots<\hat t_d=N$.
\end{lemma}

\begin{proof}
By \cref{lem:geometry}, every gap satisfies $s_{k+1}-s_k\ge L\ge N/d^2>1$, and nearest rounding
moves each point by at most $\frac12$, so $\hat t_{k+1}-\hat t_k\ge s_{k+1}-s_k-1>0$.
\end{proof}

\begin{corollary}\label{cor:main_lb}
If $d^2<n-1$, then $\alpha_d(\OR_n)\ge2/(1+\hat B)$.
\end{corollary}

\begin{proof}
Apply \cref{lem:distinct} and \cref{thm:dual} with $P=\hat P$.
\end{proof}

Comparing $\hat B$ with $a=T(n)$ to first order via root counting and Markov's inequality
recovers Linial and Nisan's sandwich~\eqref{eq:ln-sandwich}:

\begin{lemma}\label{lem:compare}
Let $P=\{t_0<\cdots<t_d\}\subset\R$ and $\lambda>0$.  If $\sgn T(t_k)=\sigma_k$ and
$\lambda|T(t_k)|\ge1$ for all $0\le k\le d$, then $\lambda T(x)\ge D_P(x)$ for all $x\ge t_d$.
In particular, $\hat B\le\lambda a$ whenever $\hat P$ satisfies these hypotheses.
\end{lemma}

\begin{proof}
For any $\lambda'>\lambda$, $p=\lambda' T-D_P$ has degree at most $d$ and takes nonzero values
$p(t_k)=\sigma_k(\lambda'|T(t_k)|-1)$ of alternating sign $\sigma_k$ along $t_0<\cdots<t_d$.
Thus $p$ has all $d$ of its roots in $(t_0,t_d)$ and none on $[t_d,\infty)$; since
$p(t_d)>0$, we have $\lambda' T(x)>D_P(x)$ for all $x\ge t_d$, and letting
$\lambda'\downarrow\lambda$ concludes.
\end{proof}

\begin{lemma}\label{lem:markov}
If $d^2<n-1$, then $\hat P$ satisfies the hypotheses of \cref{lem:compare} with
$\lambda=\dfrac{N}{N-d^2}$.
\end{lemma}

\begin{proof}
By the Markov brothers' inequality $|T_d'|\le d^2$ on $[-1,1]$~\cite{Riv90} and the chain rule,
$|T'|\le 2d^2/N$ on $[0,N]$.  Since $|\hat t_k-s_k|\le\frac12$, we obtain
$|T(\hat t_k)-\sigma_k|=|T(\hat t_k)-T(s_k)|\le\frac12\cdot\frac{2d^2}{N}=\frac{d^2}{N}<1$, so
$\sgn T(\hat t_k)=\sigma_k$ and $|T(\hat t_k)|\ge 1-d^2/N=\lambda^{-1}$.
\end{proof}

\begin{lemma}\label{lem:aformula}
With $\rho=\dfrac{\sqrt n+1}{\sqrt n-1}$, we have $a=\cosh(d\ln\rho)$ and
\[
\cosh\Bigl(\frac{2d}{\sqrt n}\Bigr)\;\le\;a\;\le\;\cosh\Bigl(\frac{2d\sqrt n}{n-1}\Bigr).
\]
\end{lemma}

\begin{proof}
Evaluating $T_d(x)=\frac12(w^d+w^{-d})$ at $x=\frac{n+1}{n-1}$ gives
$w=x+\sqrt{x^2-1}=\frac{n+1+2\sqrt n}{n-1}=\rho$, so $a=\cosh(d\ln\rho)$.  Writing
$\ln\rho=2\artanh(1/\sqrt n)$ and bounding $x\le\artanh(x)=\sum_{k\ge 0}\frac{x^{2k+1}}{2k+1}
\le\frac{x}{1-x^2}$ at $x=1/\sqrt n$ gives $\frac{2}{\sqrt n}\le\ln\rho\le\frac{2\sqrt n}{n-1}$;
monotonicity of $\cosh$ completes the proof.
\end{proof}

\begin{theorem}[Linial and Nisan~{\cite[Lemma~7]{LN90}}]\label{thm:sandwich}
For all $d\ge 1$ with $d^2<n-1$, with $a=\cosh\bigl(d\ln\frac{\sqrt n+1}{\sqrt n-1}\bigr)$ and
$\lambda=\frac{n-1}{n-1-d^2}$,
\[
\frac{2}{1+\lambda a}\;\le\;\alpha_d(\OR_n)\;\le\;\frac{2}{1+a}.
\]
\end{theorem}

\begin{proof}
Combine \cref{thm:upper,cor:main_lb,lem:compare,lem:markov,lem:aformula}.
\end{proof}

\subsection{The exact rounding identity and second-order amplitude losses}

To eliminate the blow-up of $\lambda$ in \cref{thm:sandwich}, we express $B_P-a$ exactly via
the amplitude losses $\eta_k=1-\sigma_k T(t_k)$ and bound $\eta_k$ to second order around each
Chebyshev extremum.

\begin{lemma}[Rounding identity]\label{lem:identity}
For every set $P=\{t_0<\cdots<t_d\}\subseteq[0,N]$ of reals,
\[
B_P\;=\;a+\sum_{k=0}^d\eta_k\,|\ell_k(n)|,
\qquad
\eta_k:=1-\sigma_k\,T(t_k)\;\in\;[0,2],
\]
where $\ell_k$ is the Lagrange basis on $P$.  In particular $B_P\ge a$ for every $P$.  If
$d^2<n-1$, then $\hat B\ge a$, with equality if and only if every $s_k$ is an integer.
\end{lemma}

\begin{proof}
Since $\deg(D_P-T)\le d$ and $(D_P-T)(t_k)=\sigma_k-T(t_k)=\sigma_k\eta_k$, Lagrange
interpolation gives $D_P-T=\sum_{k=0}^d\sigma_k\eta_k\ell_k$.  Evaluating at $n$ and using
$\sigma_k\ell_k(n)=|\ell_k(n)|$ (\cref{lem:bpos}) yields the identity, with $\eta_k\in[0,2]$
since $|T|\le 1$ on $[0,N]$.  For $P=\hat P$ ($d^2<n-1$), $|\ell_k(n)|>0$ implies that
$\hat B=a$ holds if and only if $\eta_k=0$ for all $k$, i.e., $T(\hat t_k)=\sigma_k$.  Because
$|T|=1$ on $[0,N]$ only at $s_0,\ldots,s_d$ and consecutive extrema are separated by $>1$ while
$|\hat t_k-s_k|\le\frac12$, this holds if and only if $\hat t_k=s_k\in\Z$ for all $k$.
\end{proof}

Notice that \cref{lem:identity} together with \cref{prop:exact} gives a purely dual proof of
the upper bound $\alpha_d(\OR_n)\le 2/(1+a)$, and plugging $\eta_k\le 1-\lambda^{-1}$
(\cref{lem:markov}) directly into \cref{lem:identity} also yields $\hat B-a\le(1-\lambda^{-1})\hat
B$, i.e., $\hat B\le\lambda a$, without \cref{lem:compare}.  Now we exploit $T'(s_k)=0$:

\begin{lemma}[Second-order amplitude losses]\label{lem:phase}
Let $d\ge2$ and $d^2<n-1$.  Set $\delta_k=\hat t_k-s_k$, $\eta_k=1-\sigma_k T(\hat t_k)$, and
$\Gamma_k=\frac N2\sin\frac{k\pi}{d}$, and suppose $\Gamma_1^2>n/2$.  Then $\eta_0=\eta_d=0$,
and for $1\le k\le d-1$,
\[
\eta_k\;\le\;\frac{d^2\delta_k^2/2}{\,\Gamma_k^2-n/2\,}
\;\le\;\eta^*:=\frac{d^2/8}{\,\Gamma_1^2-n/2\,}.
\]
Moreover, if $d^2\le\frac{n-1}{2}$, then $\eta^*\le\frac{d^4}{2(n-1)(3n-4)}$, which is at most
$\frac{1}{23}$ for $n\ge 9$.
\end{lemma}

\begin{proof}
The substitution $z=N\sin^2(\varphi/2)$, i.e., $\varphi(z)=2\arcsin\sqrt{z/N}$, maps $[0,N]$
onto $[0,\pi]$ with $\varphi(s_k)=k\pi/d$ and $T(z)=T_d(-\cos\varphi)=(-1)^d\cos(d\varphi(z))$.
Putting $\xi_k=\varphi(\hat t_k)-k\pi/d$ and using $|\sin(dx)|\le d|\sin x|$ gives
\[
\sigma_k T(\hat t_k)=(-1)^k\cos(k\pi+d\xi_k)=\cos(d\xi_k),
\qquad
\eta_k=2\sin^2\tfrac{d\xi_k}{2}\;\le\; 2d^2\sin^2\tfrac{\xi_k}{2}.
\]
With midpoint angle $\vartheta_k=\frac12(\varphi(\hat t_k)+k\pi/d)$ and
$z^*=N\sin^2(\vartheta_k/2)$, the product-to-sum identity gives, without any mean-value
approximation,
\[
\delta_k=N\sin\vartheta_k\,\sin\tfrac{\xi_k}{2},
\qquad
\bigl(\tfrac N2\sin\vartheta_k\bigr)^2=z^*(N-z^*).
\]
Because $z^*$ lies between $s_k$ and $\hat t_k$, we have $z^*=s_k+y$ with $|y|\le\frac12$, and
$s_k(N-s_k)=\Gamma_k^2$ implies
\[
z^*(N-z^*)=s_k(N-s_k)+y(N-2s_k)-y^2\;\ge\;\Gamma_k^2-\tfrac N2-\tfrac14\;\ge\;\Gamma_k^2-\tfrac n2.
\]
Hence $\eta_k\le\frac{d^2\delta_k^2/2}{z^*(N-z^*)}\le\frac{d^2\delta_k^2/2}{\Gamma_k^2-n/2}\le\eta^*$
(as $\Gamma_k\ge\Gamma_1$ and $\delta_k^2\le\frac14$).  Finally, when $d^2\le N/2$,
$\sin(\pi/d)\ge 2/d$ gives $\Gamma_1^2\ge N^2/d^2\ge 2N$, so
$\Gamma_1^2-\frac n2\ge\frac{N^2}{d^2}\bigl(1-\frac{d^2 n}{2N^2}\bigr)
\ge\frac{N^2}{d^2}\cdot\frac{3N-1}{4N}=\frac{N(3N-1)}{4d^2}$ and
$\eta^*\le\frac{d^4}{2N(3N-1)}=\frac{d^4}{2(n-1)(3n-4)}\le\frac{N}{8(3N-1)}\le\frac{1}{23}$ for
$N\ge 8$.
\end{proof}

\begin{theorem}\label{thm:sharp}
Let $d\ge2$, $d^2<n-1$, and $\Gamma_1^2>n/2$, and suppose $\eta^*<1$ in \cref{lem:phase}.  Then
\[
a\;\le\;\hat B\;\le\;1+\frac{a-1}{1-\eta^*},
\qquad\text{and consequently}\qquad
\frac{2}{1+a}\;\ge\;\alpha_d(\OR_n)\;\ge\;\frac{2\,(1-\eta^*)}{1+a-2\eta^*}.
\]
(Note that $\Gamma_1^2>n/2$ and $\eta^*<1$ hold automatically whenever $d\ge 2$ and $d^2<n-1$,
since $\Gamma_1\ge N/d$ gives $\Gamma_1^2>N\ge n/2$ and
$\eta^*<\frac{N/8}{(N-1)/2}=\frac{N}{4(N-1)}<1$; for $d=1$ the formulas hold with $\eta^*:=0$
and $\hat B=a$.)  In particular, for all $d\ge 1$ with $d^2\le\frac{n-1}{2}$,
\[
\alpha_d(\OR_n)\;\ge\;\Bigl(1-\frac{d^6}{4n^3}\Bigr)\frac{2}{1+a}.
\]
\end{theorem}

\begin{proof}
Since $\hat t_d=N$, the last Lagrange weight satisfies
$\ell_d(n)=\prod_{i<d}\frac{n-\hat t_i}{N-\hat t_i}\ge 1$, so \cref{lem:bpos} gives
$\sum_{k<d}|\ell_k(n)|\le\hat B-1$.  Because $\eta_d=0$, \cref{lem:identity,lem:phase} give
$\hat B-a=\sum_{k<d}\eta_k|\ell_k(n)|\le\eta^*(\hat B-1)$, or
$(1-\eta^*)(\hat B-1)\le a-1$, proving the first display; substituting into \cref{cor:main_lb}
proves the second.

For $d^2\le\frac{n-1}{2}$ (taking $d\ge 2$, as $d=1$ has $\hat B=a$), we have $n\ge 9$ and
$\eta^*\le\frac{1}{23}$ by \cref{lem:phase}.  Using $1+a-2\eta^*\ge(1-\eta^*)(1+a)$ (since
$a\ge 1$),
\[
\frac{(1-\eta^*)(1+a)}{1+a-2\eta^*}
=1-\frac{\eta^*(a-1)}{1+a-2\eta^*}
\;\ge\;1-\frac{\eta^*}{1-\eta^*}\cdot\frac{a-1}{a+1}.
\]
Writing $a=\cosh(2dy)$ with $\tanh y=1/\sqrt n$ (\cref{lem:aformula}) and subadditivity of
$\tanh$ on $[0,\infty)$ give $\frac{a-1}{a+1}=\tanh^2(dy)\le d^2\tanh^2 y=\frac{d^2}{n}$, while
$\frac{\eta^*}{1-\eta^*}\le\frac{23}{22}\eta^*\le\frac{23\,d^4}{44(n-1)(3n-4)}\le\frac{d^4}{4n^2}$
for $n\ge 9$.
\end{proof}

\begin{corollary}\label{cor:constant}
For every $n\ge8$ and every degree $d\le\sqrt{n/2}-1$,
\[
\alpha_d(\OR_n)\;\ge\;\frac{44}{21+23\cosh\sqrt2}\;>\;0.61 .
\]
\end{corollary}

\begin{proof}
For $d=0$, $\alpha_0(\OR_n)=1$.  For $d\ge 1$,
$2d\sqrt n\le(\sqrt{2n}-2)\sqrt n=\sqrt 2\,n-2\sqrt n\le\sqrt 2(n-1)$, so $a\le\cosh\sqrt 2$ by
\cref{lem:aformula}.  If $d=1$, $\hat B=a$ gives
$\alpha_1(\OR_n)\ge 2/(1+\cosh\sqrt 2)>44/(21+23\cosh\sqrt 2)$.  If $d\ge 2$, then
$n\ge 2(d+1)^2\ge 18$ and $d^2\le\frac n2-\sqrt{2n}+1\le\frac{n-1}{2}$, so $\eta^*\le\frac{1}{23}$
(\cref{lem:phase}) and \cref{thm:sharp} gives
$\alpha_d(\OR_n)\ge\frac{44}{21+23\cosh\sqrt 2}=0.6188\ldots>0.61$.
\end{proof}

\begin{proof}[Proof of \cref{thm:explicit}]
Combine \cref{thm:upper}, \cref{lem:aformula}, the last statement of \cref{thm:sharp}, and
\cref{cor:constant}.
\end{proof}

\subsection{Asymptotics, quantum query lower bounds, and hypercube dual witnesses}

\begin{remark}[The $\sech^2$ asymptotic law]\label{rem:sech}
Fix $\gamma\in(0,1)$ and let $d_n/\sqrt n\to\gamma$ as $n\to\infty$.  Then
$a\to\cosh(2\gamma)=2\cosh^2\gamma-1$, so $2/(1+a)\to\sech^2\gamma$, while
$\Gamma_1=\frac{n-1}{2}\sin\frac{\pi}{d_n}\sim\frac{\pi\sqrt n}{2\gamma}$ gives
$\eta^*\to\eta:=\frac{\gamma^4}{2\pi^2-4\gamma^2}$.  \Cref{thm:sharp} therefore yields
\[
\Bigl(1-\frac{\eta\,\tanh^2(\gamma)}{1-\eta\sech^2(\gamma)}-o(1)\Bigr)\sech^2(\gamma)
\;\le\;\alpha_{d_n}(\OR_n)\;\le\;\sech^2(\gamma)\,(1+o(1)).
\]
Even at $\gamma=1/\sqrt 2$, the relative correction term is only $\approx 0.005$ (and in fact
conservative: at $(n,d)=(200,10)$, $\alpha_{10}(\OR_{200})=0.628290\ldots$ lies within $10^{-4}$
of $2/(1+a)=0.628385\ldots$, both near $\sech^2(1/\sqrt 2)=0.629290\ldots$).
\end{remark}

\begin{corollary}\label{cor:quantum}
Every quantum algorithm that computes $\OR_n$ with at most
$T\le\frac12\bigl(\sqrt{n/2}-1\bigr)$ queries errs with probability greater than $0.3$ on
some input.
\end{corollary}

\begin{proof}
By the polynomial method~\cite{BBCMW01}, the acceptance probability of a $T$-query quantum
algorithm is a polynomial $p(x)\in[0,1]$ of degree at most $2T$; worst-case failure probability
$\delta$ implies $|(1-2p(x))-\OR_n(x)|\le 2\delta$ on $\{0,1\}^n$, so
$2\delta\ge\alpha_{2T}(\OR_n)$.  Apply \cref{cor:constant} for $n\ge 8$ (giving
$\delta\ge\frac{22}{21+23\cosh\sqrt 2}>0.3$) and $\alpha_0(\OR_n)=1$ for $n<8$.
\end{proof}

While Grover's algorithm~\cite{Gro96} succeeds with bounded error in $\approx\frac\pi 4\sqrt n$
queries and Zalka~\cite{Zal99} gave the exact quantum query tradeoff via quantum-specific state
geometry, \cref{cor:quantum} holds for \emph{all} low-degree polynomials (and sharpens via
\cref{rem:sech} to $\delta\ge\frac12\sech^2(2T/\sqrt n)(1-O(\gamma^6)-o(1))$).  Moreover,
lifting our dual certificate via \cref{prop:cube}(b) furnishes explicit dual witnesses on
$\{0,1\}^n$:

\begin{corollary}[Dual polynomials on the hypercube]\label{cor:cube-dual}
Let $n\ge1$ and $0<\eps<1$.
\begin{enumerate}[label=(\alph*),nosep]
\item If $d\ge1$, $d^2\le(n-1)/2$, and $\eps<(1-d^6/(4n^3))\,2/(1+a)$, with $a$ as in
\cref{thm:explicit}, then some $\psi:\{0,1\}^n\to\R$ orthogonal to every polynomial of degree
at most $d$ satisfies $\braket{\OR_n}{\psi}>\eps\normone{\psi}$.
\item In particular, such a dual witness exists at degree
$d=\bigl\lfloor\sqrt{(1-\eps)n/2}\bigr\rfloor$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Combine \cref{thm:explicit}, \cref{prop:exact}, and the lifted certificate $\psi_P$ of
\cref{prop:cube}(b).

(b) For $d=0$, $\psi(0^n)=1$, $\psi(1^n)=-1$, and $\psi=0$ elsewhere satisfies
$\sum_x\psi(x)=0$ and $\braket{\OR_n}{\psi}=2=\normone{\psi}$.  For $d\ge 1$, put
$u=d^2/n\le(1-\eps)/2<\frac12$, so $2d^2\le n-1$.  By the proof of \cref{thm:sharp},
$\frac{2}{1+a}=1-\frac{a-1}{a+1}\ge 1-u$ and $\frac{d^6}{4n^3}=\frac{u^3}{4}\le\frac{u}{16}$,
giving
\[
\Bigl(1-\frac{d^6}{4n^3}\Bigr)\frac{2}{1+a}\;\ge\;\Bigl(1-\frac{u}{16}\Bigr)(1-u)
\;\ge\;1-\frac{17}{16}\,u\;\ge\;1-\frac{17}{32}\,(1-\eps)\;>\;\eps,
\]
so (a) applies (within a factor $\sqrt 2$ of the upper-bound degree $\approx\sqrt{(1-\eps)n}$
as $\eps\to 1$).
\end{proof}

\section{Nearest rounding in degrees one and two}\label{sec:smalld}

For $d\in\{1,2\}$, nearest rounding is certifying for \emph{every} $n>d$ and yields simple
closed forms for $\alpha_d(\OR_n)$.

\begin{proposition}\label{prop:smalld}
Let $d\in\{1,2\}$ and $n>d$.  Nearest rounding, with either choice at a tie, is certifying.
Consequently
\[
\alpha_1(\OR_n)=\frac{n-1}{n},
\qquad
\alpha_2(\OR_n)=
\begin{cases}
\left(\dfrac{n-1}{n+1}\right)^{\!2} & n \text{ odd},\\[1.5ex]
\dfrac{n-2}{n+2} & n \text{ even}.
\end{cases}
\]
\end{proposition}

\begin{proof}
For $d=1$, $s_0=0$ and $s_1=N$ are integers, $\hat D(z)=2z/N-1\in[-1,1]$ on $[0,N]$, and
$\hat B=\frac{n+1}{n-1}$ gives $\alpha_1(\OR_n)=\frac{2}{1+\hat B}=\frac{n-1}{n}$.

For $d=2$, $\hat D(0)=\hat D(N)=1$ and $\hat D(\hat t_1)=-1$.  When $n$ is odd, $s_1=N/2\in\Z$,
so $\hat D=T$, $\hat B=2\bigl(\frac{n+1}{n-1}\bigr)^2-1$, and
$\frac{2}{1+\hat B}=\bigl(\frac{n-1}{n+1}\bigr)^2$.  When $n$ is even, $s_1=N/2$ is a
half-integer and $\hat t_1=\frac{N\mp 1}{2}$.  By symmetry about $N/2$,
$\hat D(z)=A(z-N/2)^2+m$ with $A=8/(N^2-1)>0$ and $m=-1-A/4$.  Every integer $z$ satisfies
$|z-N/2|\ge\frac12$, so $\hat D(z)\ge A/4+m=-1$, while convexity bounds $\hat D(z)\le
\max(\hat D(0),\hat D(N))=1$ across $[0,N]$; thus $\hat P$ is certifying, and
$\hat B=\frac A4(N+1)(N+3)-1$ yields $\alpha_2(\OR_n)=\frac{2}{1+\hat B}=\frac{n-2}{n+2}$ by
\cref{lem:cert}(a).
\end{proof}

\section*{AI use}
\addcontentsline{toc}{section}{AI use}
\Cref{sec:overview-dual,sec:overview-bounds,sec:preliminaries,sec:bounds,sec:smalld} originate
from a manuscript of the author whose core was written in July 2009.  Claude (Fable~5, Opus~4.8,
Opus~5, and Opus~5.5) and ChatGPT (GPT-5.6 Sol and GPT-6.2 Astra) were used to update and extend
that manuscript: GPT and Claude models were used to develop the existence proof in
\cref{sec:construction,sec:moments,sec:high,sec:low}, the rounding algorithm in
\cref{sec:algorithm}, and the sharper error bounds in \cref{sec:bounds}, and Claude models to
formalize the results in Lean~4.  Claude Opus~5.5 was used to assemble an initial draft of the
paper, which was then reorganized and edited for clarity using Gemini~4 Carbon.  We thank OpenAI
for sponsoring our access to GPT models via the ChatGPT for Academic Researchers program.

\bibliographystyle{alphaurl}
\bibliography{references}

\clearpage
\appendix
\section{Correspondence with the Lean formalization}\label{app:lean}

The development is a Lean~4 project with Lean and Mathlib at version \lean{v4.32.0}.
Declarations below are in the namespace
\lean{ApproxDegOr}.  The prefixes \lean{F.} and \lean{PM.} abbreviate
\lean{ApproxDegOr.Forced} and \lean{ApproxDegOr.PairedMoments}.
Paths are relative to \lean{ApproxDegOr/}.  Except in \lean{CubeReduction.lean}, Lean works
with the univariate problem: the function $f$ is \lean{ORu}, and a polynomial's error is
measured on $\{0,\ldots,n\}$.  On the hypercube, $\OR_n$ is \lean{ORpm} and a polynomial is a
real \lean{MvPolynomial} in $n$ variables of total degree at most $d$, evaluated at $0/1$
points (\lean{evalB}).

\begin{longtable}{@{}p{0.19\textwidth}p{0.36\textwidth}p{0.39\textwidth}@{}}
\toprule
Paper & Lean & Differences \\
\midrule
\endhead
\Cref{thm:main} & \lean{separated_minimizer} (\lean{Rounding/SeparatedSupports.lean}), which
gives one rounding with $|t_k-s_k|\le0.94$, minimal $B_P$ over the roundings, the univariate
minimax error \lean{orMinimaxError} equal to $2/(1+B_P)$, and the equioscillation;
\lean{separated_support}; \lean{separated_rounding} (\lean{Rounding/SeparatedTheorem.lean});
\lean{gP_eq_of_error_le} (\lean{Rounding/MainTheorem.lean}); \lean{certifying_minimizes_BP}
(\lean{Rounding/SeparatedRounding.lean}) &
Univariate: the value is the univariate minimax error, and uniqueness is among univariate
polynomials.  Uniqueness and minimality over all $(d+1)$-subsets come from the last two
declarations rather than from one packaged statement. \\
Discussion after \cref{thm:main}: $d\le6$ & \lean{small_degrees_full}
(\lean{Rounding/ThreeComplete.lean}) & Not proved in the paper.  For $1\le d\le6$ and every
$n>d$, a strictly increasing floor/ceiling rounding is certifying
(\lean{CertifiedOptimalRounding}). \\
\Cref{thm:algorithm} & \lean{F.solve_correct}, \lean{F.solve_endpoints},
\lean{F.solve_forced}, \lean{F.changed_iff}, \lean{F.solve_zero}
(\lean{Rounding/ForcedAlgorithm.lean}) &
\lean{F.solve} returns the nodes, the successive changed indices, the rational coefficients in
increasing powers of $z$, and the error.  The uniqueness statement quantifies over all
real univariate polynomials of degree at most $d$. \\
\Cref{thm:explicit} & \lean{cheb_upper_bound} (\lean{Upper.lean}), \lean{cheb_lower_bound_tail},
\lean{cheb_lower_bound_constant}, \lean{sharp_constant_gt} (\lean{Univariate/SharpPhase.lean})
& Univariate statements: the upper bound exhibits a polynomial with error at most
$2/(1+a)$, the lower bounds say that every polynomial of degree at most $d$ has error at
least the bound at some point of $\{0,\ldots,n\}$.  On the hypercube:
\lean{cube_upper_bound_pm}, \lean{cube_lower_bound_tail}, \lean{cube_lower_bound_constant}
(\lean{CubeReduction.lean}), and \lean{cube_upper_bound} for the $0/1$-valued OR with error
$1/(1+a)$. \\
\Cref{lem:bpos} & \lean{abs_nodeL}, \lean{neg_one_pow_nodeL_pos}
(\lean{Univariate/RoundedNodes.lean}), \lean{BP_eq_DP_eval} (\lean{Rounding/OneTwoCase.lean}),
\lean{BP_nonneg} & For integer nodes below $n$.  Lean defines $B_P$ as $\sum_k|\ell_k(n)|$,
proves that it equals $D_P(n)$, and proves $B_P\ge0$ rather than $B_P\ge1$. \\
\Cref{thm:dual}, \cref{fact:findiff} & \lean{dual_certificate_bound}
(\lean{Univariate/Certificate.lean}), with \lean{sum_vFn_mul_eval} for the orthogonality &
The certificate is built as in the proof, but its value is computed from $\sum_z\psi(z)=0$ and
$\normone{\psi}=\psi(n)(1+B_P)$, without the sign count or $g_P$; weak duality is used
inline. \\
\Cref{rem:divdiff} & \lean{vFn_mul_prod}, \lean{prod_erase_range_sub}
(\lean{Univariate/Certificate.lean}) & The displayed identity is formalized and used in the
proof of \cref{thm:dual}.  The lift to the hypercube is \cref{prop:cube}(b); the remarks on
Newton interpolation and on parity are not formalized. \\
\Cref{thm:alternation} & \lean{best_iff_alternation}, \lean{best_approx_unique}
(\lean{Univariate/Alternation.lean}) & Proved in Lean, not assumed. \\
\Cref{prop:exact}, \cref{rem:altexact} & \lean{prop_exact} (\lean{PropExact.lean}) & Lean
follows \cref{rem:altexact}: weak duality and the alternation theorem, no strong duality. \\
\Cref{lem:cert} & \lean{gP_error_le}, \lean{gP_equioscillates}, \lean{gP_eq_of_error_le},
\lean{gP_not_best_of_violation} (\lean{Rounding/MainTheorem.lean}),
\lean{value_halves_of_certified}, \lean{certifying_minimizes_BP}; packaged for roundings in
\lean{full_of_certifying_rounding} & Univariate.  The lower bounds come from
\lean{dual_certificate_bound}; uniqueness is \lean{best_approx_unique}. \\
\Cref{prop:cube} & \lean{cubeMinimaxError_eq}, \lean{exists_univariate_of_cube},
\lean{exists_cube_of_univariate}, \lean{sum_weight_mul_evalB}, \lean{cubeCert_orth},
\lean{cubeCert_corr}, \lean{cube_lower_of_univariate} (\lean{CubeReduction.lean}) & (a) is the
equality of the infima \lean{cubeMinimaxError} and \lean{orMinimaxError}, with the two
directions for a fixed error as separate statements.  The averaged polynomial $\bar p$ is
\lean{symmPoly}, and \lean{sum_weight_mul_evalB} groups a sum by weight for an arbitrary
weight function.  \lean{cube_lower_of_univariate} transfers a lower bound stated at some point
of $\{0,\ldots,n\}$ to some point of the hypercube.  (b) is stated for the unnormalized
certificate \lean{vFn} ($c=1$), lifted as \lean{cubeCert}. \\
\Cref{lem:geometry} & \lean{PM.sNode_step}, \lean{PM.first_le_step},
\lean{PM.two_first_le_interior_step}, \lean{first_gap_iff_cos},
\lean{card_floorCeilSupports}; \lean{sNode_gap} (\lean{Univariate/Chebyshev.lean}) for
$L\ge N/d^2$ & Lean proves that interior gaps are at least $2L$, not the exact least gap
$L(1+2\cos(\pi/d))$; \lean{sNode_gap} states the consequence $s_{k+1}-s_k>1$ of $L\ge N/d^2$
under $d^2<n-1$. \\
\Cref{def:box}, \cref{lem:pairs} & \lean{PM.radius}, \lean{PM.halfWidth}, \lean{PM.left},
\lean{PM.right}, \lean{PM.round_eq_endpoint}, \lean{PM.grid_factor_nonneg},
\lean{PM.round_close}; the box is built from \lean{PM.targets} and \lean{PM.radii}
(\lean{Rounding/SeparatedRounding.lean}) & Lean does not prove $0<c_1^-$ or $c_j^+<c_{j+1}^-$; inside
\lean{PM.closeCertificate_of_moment_zero} it proves $t_k<t_{k+1}$ directly from the bound
$0.94$ and the gaps, and $c_j^-,c_j^+<N$. \\
\Cref{def:moments} & \lean{PM.moments}, \lean{PM.change}, \lean{PM.continuous_moments} &
$q_k$ is Mathlib's \lean{Lagrange.basis}. \\
\Cref{lem:moment-identity} & \lean{PM.signed_change_eq_zero} (\lean{Rounding/PairedMoments.lean}) &
--- \\
\Cref{lem:cheb-levels} & \lean{PM.ideal_delta} (\lean{Rounding/PairedChebyshev.lean}) & Only the
power-sum clause is formalized, proved directly in the Chebyshev basis by a trigonometric
telescoping; the factorization $T\mp1=\kappa A_\pm^\circ$ is not. \\
\Cref{lem:zero-certifies} & \lean{PM.closeCertificate_of_moment_zero},
\lean{PM.power_sums_of_change}, \lean{PM.rootProduct_sub_eq_C}, \lean{PM.lower_nonneg},
\lean{PM.upper_nonpos} & Lean fixes the node $t_j$ as the integer nearest to $c_j$; the
paper allows either integer endpoint of the pair. \\
\Cref{lem:brouwer} & \lean{PM.exists_zero_of_face_signs} & Assumes $F$ continuous on all of
$\R^{d-1}$, which \lean{PM.continuous_moments} provides; Brouwer's theorem is
\lean{brouwer_fixed_point} from the package \lean{fixed-point-theorems}. \\
\Cref{prop:reduction} & \lean{PM.closeCertificate_of_faceSigns} & --- \\
\Cref{lem:cross-sign} & \lean{PM.basis_cross}; the sign conclusions of
\lean{PM.cross_contribution} ($d\ge7$) and \lean{PM.cross_contribution_table} ($d\ge3$) &
\lean{PM.basis_cross} is the general identity.  The sign is proved from the Chebyshev closed
form of $Q'(s_j)/Q'(s_k)$ (\lean{PM.signed_derivative_ratio}) rather than from the
alternation of $Q'$ at simple roots. \\
\Cref{lem:end-diagonal} & \lean{PM.endpoint_diagonal} ($d\ge7$),
\lean{PM.endpoint_diagonal_table} ($d\ge3$) & The Lean statements hold on the whole box,
not only on the face. \\
\Cref{lem:logs} & \lean{PM.chebyshev_reciprocal_geometry}, \lean{PM.nodal_derivatives_at_root}
& Lean exports the formula for $u_j$, the inequality $3v_jV_j\le d^2$ used for $d\ge7$, and
the identity $9v_jV_j=3(d^2-4)-11v_ju_j^2$, which is equivalent to the formula for $V_j$ and
is used for $d\le6$. \\
\Cref{lem:geometry-bounds} & \lean{PM.row_geometry}, \lean{PM.reciprocal_size},
\lean{PM.interior_distance}, \lean{PM.sin_sq_ge_sq_mul_cos} & Lean states
$|u_j|\le\bar u_m$, without the intermediate factor $1/L$, and proves the gap bound for $m\ge3$
by a different estimate (a private lemma of \lean{Rounding/SeparatedSpacings.lean}). \\
\Cref{lem:cross-bound} & \lean{PM.cross_contribution}, \lean{PM.cross_change_bound},
\lean{PM.pair_average_max} & Proved together with the table of \cref{lem:constants}, with
$m_j$ replaced by $\min(m_j,4)$ (\lean{PM.row}). \\
\Cref{lem:diag-bound} & \lean{PM.diagonal_contribution}, \lean{PM.diagonal_change_bound},
\lean{PM.diagonal_enclosure} & Proved together with the table, capped at $m=4$; the Lean
statement holds on the whole box and is strict. \\
\Cref{lem:constants} & \lean{PM.moment_constants} (\lean{Rounding/MomentBounds.lean}) & Covers
$1\le m\le4$; rows with $m\ge4$ are handled by capping the geometric parameters
(\lean{PM.row_geometry}) rather than by monotonicity in $m$.  Lean uses the exponential bound
$1+x+x^2/2+x^3/6+5x^4/96$ instead of the degree-nine polynomial. \\
\Cref{lem:one-sided} & \lean{PM.right_weight_sum}, \lean{PM.left_weight_le},
\lean{PM.right_comparison}, \lean{PM.left_comparison} (\lean{Rounding/SeparatedWeights.lean});
\lean{PM.sum_leftWeight} (\lean{Rounding/MomentBounds.lean}) & The right gap sum is bounded by a cotangent telescope.
The left sum is bounded for every $k\ge4$ by one finite estimate (\lean{PM.sum_leftWeight}),
and its gap term through $(2/\pi)ab\le\sin a\sin b$ instead of the inequality for $\psi_1$. \\
Reflection, \cref{prop:faces-high} & \lean{PM.separated_faceSigns}, \lean{PM.sum_charges},
\lean{PM.charge_rev}, \lean{PM.row_rev}, \lean{PM.unitWeight_reflect} & For $k>d/2$ Lean
reverses the indices instead of using $F_{d-k}(c')=-F_k(c)$. \\
\Cref{lem:general} & \lean{PM.cross_contribution_table}, \lean{PM.cross_kernel_table},
\lean{PM.diagonal_contribution_table}, \lean{PM.interior_gap} (\lean{Rounding/LowDegreeFaces.lean}) &
The diagonal estimate holds on the whole box.  $E$, $P_\omega$, $M$ and $\Delta$ are \lean{PM.expUpper}, \lean{PM.crossPrimitive},
\lean{PM.crossMean} and \lean{PM.diagError}. \\
\Cref{lem:low-closed} & \lean{PM.weight_le_table}, \lean{PM.crossSum_le_table},
\lean{PM.reciprocalSum_le_table}, \lean{PM.reciprocalSquares_le_table},
\lean{PM.reciprocalSum_cos}, \lean{PM.scale_facts} & Each bound takes as hypothesis a
polynomial inequality between a constant and the cosines, the form used in
\lean{PM.LowTable}. \\
\Cref{prop:faces-low} & \lean{PM.faceSigns_of_table}, \lean{PM.LowTable}
(\lean{Rounding/LowDegreeFaces.lean}); \lean{PM.lowDegree_faceSigns}, \lean{PM.lowTable_deg_three},
\lean{PM.lowTable_deg_four}, \lean{PM.lowTable_deg_five}, \lean{PM.lowTable_deg_six}
(\lean{Rounding/LowDegreeTables.lean}) & The constants are those of the script
\texttt{face\_signs\_small\_degree.py}, which also writes \lean{Rounding/LowDegreeTables.lean}.  Each
inequality between a constant and the cosines is proved by \lean{linarith} from rational
enclosures of $\sqrt2,\sqrt3,\sqrt5$ of width $10^{-9}$, and each margin by
\lean{norm_num}.  All rows $k$ are checked directly. \\
\Cref{sec:proof}, cases $d=1,2$ & \lean{PM.closeCertificate_one}, \lean{PM.faceSigns_one},
\lean{separated_rounding_of_faceSigns} (\lean{Rounding/SeparatedRounding.lean}) & --- \\
Example $(n,d)=(30,7)$ & \lean{PM.degree_seven_thirty} & --- \\
\Cref{rem:counterexample} & \lean{nearest_rounding_fails}, \lean{alpha_five_or_ninety},
\lean{repaired_beats_nearest} (\lean{Example90.lean}), \lean{F.example_ninety} &
Lean checks that the algorithm changes indices $1,4$ in that order, returns
$(0,9,31,58,80,89)$, and gives $\alpha_5(\OR_{90})=2015761/2635825$. \\
\Cref{lem:round-interaction}, \cref{eq:round-score,eq:round-update} &
\lean{F.one_side}, \lean{F.score_eq_bary}, \lean{F.score_update}, \lean{F.decision} &
The one-sided sums are strictly below $1/2$.  Every positive maximum forces an exchange,
including when several indices tie. \\
Exact initialization in \cref{sec:algorithm} &
\lean{F.halfCompare_correct}, \lean{F.integerCells_valid},
\lean{F.roundingInfo_count} & Binary search compares an extremum with $m/2$ by the
integer recurrence.  Each interior index uses at most $\lfloor\log_2 n\rfloor+3$
comparisons, including the checks for an integer or half-integer. \\
Complexity in \cref{thm:algorithm} & \lean{F.rationalWork_le},
\lean{F.arithmeticWork_le}, \lean{F.recurrence_bits}, \lean{F.score_bits},
\lean{F.output_bits} & The counts are in iterations of loops that perform a bounded
number of arithmetic operations per term. The bit bounds apply to the integers in the
recurrence and the reduced rational scores, coefficients and error. \\
\Cref{thm:upper} & \lean{cheb_upper_bound}, \lean{cheb_upper_bound'} (\lean{Upper.lean}) &
--- \\
\Cref{lem:distinct} & \lean{tNode_adj} (\lean{Univariate/Chebyshev.lean}) & --- \\
\Cref{cor:main_lb} & \lean{cheb_lower_bound_of_BP} (\lean{Univariate/SharpPhase.lean}) &
Stated with the conclusion of \cref{thm:sharp} as hypothesis. \\
\Cref{lem:compare} & --- & Not formalized.  Lean proves $\hat B\le\lambda a$ as
\lean{BP_le_lam_mul} (\lean{Univariate/RoundedNodes.lean}), by the argument in the paragraph
after \cref{lem:identity}. \\
\Cref{lem:markov} & \lean{markov_at_node} (\lean{Univariate/Chebyshev.lean}) & --- \\
\Cref{lem:aformula} & \lean{Tch_eval_n_eq_cosh} (\lean{Univariate/Chebyshev.lean}),
\lean{log_rho_ge} (\lean{ApproxDegree.lean}), \lean{log_rho_le'} (\lean{Univariate/Sharp.lean})
& Lean proves $a=\cosh(d\ln\rho)$ and only the weaker bounds
$2/(\sqrt n+1)\le\ln\rho\le2/(\sqrt n-1)$; the printed $\cosh$ bounds are not formalized.  In
\cref{cor:constant} Lean uses $2d/(\sqrt n-1)\le\sqrt2$ instead. \\
\Cref{thm:sandwich} & \lean{cheb_lower_bound} (\lean{Univariate/Chebyshev.lean}),
\lean{cheb_upper_bound} & --- \\
\Cref{lem:identity} & \lean{rounding_identity}, \lean{BP_ge_Tch}, \lean{b_ge_a}
(\lean{Univariate/SharpPhase.lean}) & Stated for strictly increasing integer nodes below $n$,
not for real nodes; the equality clause for $\hat B=a$ is not formalized. \\
\Cref{lem:phase} & \lean{etaK_le_phase}, \lean{etaK_le_etaPhase}, \lean{etaPhase_le_tail},
\lean{etaPhase_le_one_div_23}, \lean{etaK_zero}, \lean{etaK_last}
(\lean{Univariate/SharpPhase.lean}) & --- \\
\Cref{thm:sharp} & \lean{BP_sub_one_le_phase}, \lean{cheb_lower_bound_phase},
\lean{cheb_lower_bound_one}, \lean{cheb_lower_bound_tail}, \lean{cosh_sub_one_le}
(\lean{Univariate/SharpPhase.lean}) & The last step bounds $a-1$ by \lean{cosh_sub_one_le}
rather than through $\tanh$.  The remark in the statement, that the hypotheses hold for all
$d^2<n-1$, is not formalized. \\
\Cref{cor:constant} & \lean{cheb_lower_bound_constant}, \lean{sharp_constant_gt}
(\lean{Univariate/SharpPhase.lean}) & See \cref{lem:aformula}. \\
\Cref{rem:sech}, \cref{cor:quantum} & --- & Not formalized. \\
\Cref{cor:cube-dual} & \lean{dualWitness_OR_tail}, \lean{exists_dualWitness_OR_sqrt},
\lean{dualWitness_of_lower}, \lean{dualWitness_of_nodes} (\lean{CubeReduction.lean}) & Stated
for the $0/1$-valued OR (\lean{ORf}) as a \lean{DualWitness} (\lean{Cube.lean}) at error
$\eps/2$; the witness is $-\psi_P$.  The degree in (b) is written
$\lfloor\sqrt{(1-\eps)/2}\,\sqrt n\rfloor$.  In (a) the set $P$ comes from \lean{prop_exact}
applied to the univariate lower bound \lean{cheb_lower_bound_tail}. \\
\Cref{prop:smalld} & \lean{one_certifies}, \lean{two_certifies}, \lean{one_closed_form},
\lean{two_closed_form_odd}, \lean{two_closed_form_even} (\lean{Rounding/OneTwoCase.lean}),
\lean{one_conjecture_full}, \lean{two_conjecture_full} (\lean{Rounding/MainTheorem.lean}) &
--- \\
\bottomrule
\end{longtable}

\paragraph{Scope of the formalization.}  For \cref{thm:algorithm}, Lean checks the
construction from integer inputs to the rational coefficients of $g_*$.  To expand $D$ it
maintains the nodal product $A$ and the weighted sum $B$ in \cref{eq:algorithm-output}.
On adding $t_j$ it replaces $(A,B)$ by $((z-t_j)A,(z-t_j)B+w_j A)$.
The arithmetic counts cover both weight tables, the initial score sums, the exchange loop,
and this coefficient expansion.  They use integer and rational arithmetic as primitives.
The Python implementation is a separate implementation of the algorithm.
Every numbered result used in the proofs of
\cref{thm:main,thm:explicit} has a Lean counterpart, with the differences listed above,
except \cref{lem:compare}, whose role Lean fills by the rounding identity.  Not formalized are
\cref{rem:divdiff}, the asymptotics of \cref{rem:sech}, \cref{cor:quantum}, which involves the
quantum query model, and the discussion in the introduction and the overview apart from the
example $(90,5)$, the small degrees $d\le6$, and the existence of a certifying rounding at
$(n,d)=(30,7)$ (\lean{PM.degree_seven_thirty} is an existence statement; the set shown is the
witness in its proof).  Apart from \cref{prop:cube,cor:cube-dual} and the hypercube forms of
\cref{thm:explicit}, the Lean statements are univariate.  \Cref{prop:cube}(a) transfers them to
the hypercube: \lean{cubeMinimaxError_eq} identifies the two optimal errors, which covers the
value in \cref{thm:main}(b); \lean{cube_lower_of_univariate} transfers lower bounds, such as
those of \cref{prop:smalld}; and \lean{exists_cube_of_univariate} transfers upper bounds.  The
de la Vall\'ee Poussin bound
and the alternation theorem with uniqueness are proved in the development.  Brouwer's fixed
point theorem is taken from the Lean~4 package \lean{fixed-point-theorems}~\cite{FPT} (theorem
\lean{brouwer_fixed_point}), which proves it from a cubical Sperner lemma.

\end{document}